\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[mathscr]{euscript}
\usepackage{mathtools,amssymb,amsthm,enumitem}
\setlist[enumerate,1]{leftmargin=*,labelsep=.7em,label=\textup{(\arabic*)},ref=\arabic*}
\usepackage[unicode,colorlinks=false,pdfborder={0 0 1},linkbordercolor={1 0 0},
  citebordercolor={0 1 0},urlbordercolor={0 1 1}]{hyperref}
\usepackage{bookmark}
\DeclareMathAlphabet{\IshikiScript}{U}{eus}{m}{n}
\SetMathAlphabet{\IshikiScript}{bold}{U}{eus}{b}{n}
\newcommand*{\Z}{\mathbb{Z}}
\newcommand*{\Q}{\mathbb{Q}}
\newcommand*{\R}{\mathbb{R}}
\newcommand*{\Nzero}{\Z_{\ge 0}}
\newcommand*{\EmptySet}{\emptyset}
\newcommand*{\ind}{\mathbf{1}}
\DeclareMathOperator{\Card}{Card}
\newcommand*{\yoopenball}[3]{\mathrm{U}(#1,#2;#3)}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\cl}{cl}
\newcommand*{\restr}{\mathord{\upharpoonright}}
\newcommand*{\MetricSpace}[2]{(#1,#2)}
\newcommand*{\GHDistance}{\mathcal{GH}}
\newcommand*{\CompactHyperspace}{\IshikiScript{K}}
\newcommand*{\HausdorffDistance}[1]{\mathcal{H}[#1]}
\newcommand*{\ProbabilityMeasures}{\operatorname{\IshikiScript{P}\!rob}}
\DeclareMathOperator{\supp}{supp}
\newcommand*{\DiracProbability}{\delta}
\newcommand*{\Pushforward}{_{*}}

\newenvironment{useofai}{\par\medskip\noindent\textbf{Use of AI.}\enspace\ignorespaces}{\par}
\newenvironment{acknowledgements}{\par\medskip\noindent\textbf{Acknowledgements.}\enspace\ignorespaces}{\par}

\newcommand*{\boxt}{\boxtimes}
\newcommand*{\dd}{\,\mathrm d}
\newcommand*{\MetricDiameter}[2]{\diam(#1,#2)}
\newcommand*{\ConvexHull}{\operatorname{conv}}

\newcommand*{\MapValue}[3][]{#2\mathopen{#1(}#3\mathclose{#1)}}
\newcommand*{\SingletonImage}[2]{\MapValue{#1}{\{#2\}}}
\newcommand*{\DirectImage}[1]{{#1}_{\to}}
\newcommand*{\InverseImage}[1]{#1^{\leftarrow}}
\newcommand*{\Projection}{\operatorname{pr}}
\newcommand*{\ProjectionImage}[2]{\DirectImage{(\Projection_{#1})}(#2)}
\newcommand*{\ProductMap}[2]{#1^{\times #2}}

\newcommand*{\Kmetric}[2]{\MetricSpace{\CompactHyperspace(#1)}{\HausdorffDistance{#2}}}
\newcommand*{\setopen}[3]{\mathfrak{U}[#1,#2;#3]}
\newcommand*{\HypBall}[3]{\yoopenball{#1}{#2}{\HausdorffDistance{#3}}}
\newcommand*{\KK}{\CompactHyperspace_0}
\newcommand*{\ExtendedHausdorff}[1]{\mathcal H_0[#1]}
\newcommand*{\ExtendedHypBall}[3]{\yoopenball{#1}{#2}{\ExtendedHausdorff{#3}}}
\newcommand*{\ExtendedMap}[1]{\widehat{#1}}

\newcommand*{\TestRadius}[1]{r_{#1}}
\newcommand*{\MaxRadius}{\ell}
\newcommand*{\Js}{\mathscr J}
\newcommand*{\PairOperator}{\operatorname{DCD}}
\newcommand*{\SubspacePairs}[1]{\PairOperator(#1)}
\newcommand*{\PairRel}[2]{R_{#1}(#2)}
\newcommand*{\PairImage}[1]{G_{#1}}
\newcommand*{\InclusionChain}{\mathcal T}
\newcommand*{\Incidence}{\mathscr P}
\newcommand*{\MaxIncidence}{\Incidence_{\ast}}
\newcommand*{\OutsidePoints}{S_0}
\newcommand*{\MaximalPoints}{S_{\ast}}

\newcommand*{\CoverSets}[3]{\mathcal C_{#1}(#2,#3)}
\newcommand*{\CoverHull}[3]{\mathcal F_{#1}(#2,#3)}
\newcommand*{\Info}[4]{H_{#1}(#2,#3;#4)}
\newcommand*{\InfoMaximum}[2]{c_{#2}(#1)}
\newcommand*{\InfoWeight}[2]{a_{#2}(#1)}
\newcommand*{\CoverFunctional}[1]{\Phi_{#1}}
\newcommand*{\CoverMaxMeasure}[1]{\mu_{#1}}

\newcommand*{\HypLaw}[1]{\nu_{#1}}
\newcommand*{\TrialHypLaw}[1]{\widetilde{\nu}_{#1}}

\newcommand*{\TraceMetric}[1]{h_{#1}}
\newcommand*{\TraceMap}[1]{\Pi_{#1}}
\newcommand*{\TraceTuple}[2]{\ProductMap{\TraceMap{#1}}{#2}}
\newcommand*{\TraceProduct}[2]{\KK(#1)\times\KK(#2)}
\newcommand*{\TraceJoint}{\kappa}
\newcommand*{\TraceLaw}[1]{\TraceJoint_{#1}}
\newcommand*{\TraceIndependent}{\TraceJoint_{\otimes}}
\newcommand*{\TracePair}{\Psi}
\newcommand*{\RestrictedEvent}{\mathscr D}
\newcommand*{\TraceProbability}[1]{g_{#1}}

\newcommand*{\OpenFamily}{\mathcal U}
\newcommand*{\OpenPairs}{\OpenFamily_{X,Y}}
\newcommand*{\Coord}[2]{\mathscr{#1}_{#2}}
\newcommand*{\RestrictedMeasure}[2]{#1(\,\cdot\,\cap #2)}
\newcommand*{\PP}[2]{\mathbb P_{#1,#2}}
\newcommand*{\JointContainment}[1]{F_{#1}}
\newcommand*{\IntersectionProduct}[1]{Q_{#1}}
\newcommand*{\OpenIntersection}[2]{#1_{#2}}
\newcommand*{\AvoidanceFamily}[1]{\mathscr H_{#1}}

\newcommand*{\Enlargement}[2]{{#1}^{(#2)}}
\newcommand*{\CoverPiece}[1]{W_{#1}}
\newcommand*{\RemainderOpen}[1]{O_{#1}}

\newcommand*{\FirstLaw}[1]{\tau_{#1}}
\newcommand*{\TailLaw}[1]{\lambda_{#1}}
\newcommand*{\JointLaw}[2]{\varpi_{#1,#2}}
\newcommand*{\ResidualFamily}{\mathscr O}
\newcommand*{\FixedFirstLaw}[3]{\JointLaw{#1}{#2}^{#3}}
\newcommand*{\JointEvent}[1]{E_{#1}}
\newcommand*{\DistanceArray}[1]{\mathfrak D_{#1}}
\newcommand*{\PrescribedPairs}{\mathscr A}
\newcommand*{\FiniteRadii}{\Lambda}
\newcommand*{\LawMesh}[1]{\varepsilon_{#1}}
\newcommand*{\NetCover}[1]{\mathscr C_{#1}}
\newcommand*{\NetEvent}[2]{\mathscr N_{#1,#2}}
\newcommand*{\GoodEvent}[1]{\mathscr E_{#1}}
\newcommand*{\TruthMap}[1]{\theta_{#1}}
\newcommand*{\TruthLaw}{\xi}
\newcommand*{\NetRelation}{\mathscr R}
\newcommand*{\CommonFamily}{\mathscr L}
\newcommand*{\InsertMap}{\psi}
\newcommand*{\AdjoinMap}{\chi}

\newcommand*{\BaseBallClosure}[1]{B_{#1}}
\newcommand*{\BallClosure}[1]{\mathscr B_{#1}}
\newcommand*{\SepNum}[2]{N_{#1}(#2)}
\newcommand*{\PackingNumber}[2]{M_{#1,#2}}
\newcommand*{\HypFamily}{\mathscr B}
\newcommand*{\SeparatedFamily}{\mathscr S}
\newcommand*{\LocalRadius}[1]{\rho_{#1}}
\newcommand*{\PointCount}[1]{m_{#1}}
\newcommand*{\SelectedNet}[1]{\MapValue{\Xi}{#1}}
\newcommand*{\CommonNet}{W_{\ast}}
\newcommand*{\CommonSubfamily}{\SeparatedFamily_{\CommonNet}}
\newcommand*{\FineCover}{\mathcal V}
\newcommand*{\SmallCoverUnion}[1]{Z_{<#1}}
\newcommand*{\InsertedTuple}[2]{#1[#2]}
\newcommand*{\PointMap}[1]{T_{#1}}
\newcommand*{\PointImage}[1]{D_{#1}}
\newcommand*{\NeighborSet}[2]{O_{#2}^{#1}}

\newcommand*{\RationalRadius}[1]{t_{#1}}
\newcommand*{\RadiusStage}[1]{E_{#1}}
\newcommand*{\LeastRadius}[1]{\sigma_{#1}}
\newcommand*{\RationalRadii}[1]{L_{#1}}
\newcommand*{\StageMap}[2]{J_{#1,#2}}
\newcommand*{\StageDistance}[1]{\varphi_{#1}}
\newcommand*{\CompactRelation}[1]{C_{#1}}
\newcommand*{\LastMap}[1]{\StageMap{#1}{\LeastRadius{#1}}}

\AtBeginDocument{\postdisplaypenalty=10000\relax}
\newtheoremstyle{note}{6pt}{6pt}{\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{note}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\makeatletter
\renewenvironment{proof}[1][Proof]{\par\pushQED{\qed}\normalfont
 \topsep6\p@\@plus6\p@\relax\trivlist
 \item[\hskip\labelsep{\normalfont\bfseries #1.}]\ignorespaces}
 {\popQED\endtrivlist\@endpefalse}
\makeatother
\title[Reconstruction from Hyperspaces]{Reconstruction of Compact Metric Spaces\\from Their Hyperspaces}
\author{Yoshito Ishiki}
\address{Department of Mathematical Sciences\\Tokyo Metropolitan University\\Minami-osawa, Hachioji, Tokyo 192-0397, Japan}
\email{ishiki-yoshito@tmu.ac.jp}
\date{}
\hypersetup{pdftitle={Reconstruction of Compact Metric Spaces from Their Hyperspaces},pdfauthor={Yoshito Ishiki}}
\begin{document}
\raggedbottom
\begin{abstract}
We prove that two nonempty compact metric spaces are isometric whenever their Hausdorff hyperspaces are isometric. An isometry between the hyperspaces need not map singletons to singletons. Using probability measures that maximize a weighted sum of covering information, we prove that for each $r>0$ there exists a homeomorphism $J$ between the hyperspaces with the following properties. The map $J$ preserves open balls of radius $r$, and both $J$ and $J^{-1}$ send each singleton to a set at Hausdorff distance less than $r$ from some singleton. For each nonempty finite set of positive rational radii, we choose such homeomorphisms in decreasing order of the radii and construct a correspondence between the underlying spaces. As the finite sets increase to exhaust the positive rationals, a subsequence of the closures of these correspondences converges to the graph of an isometry.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
For a metric space
$\MetricSpace{Z}{h}$,
we put
\[
 \CompactHyperspace(Z)=\{A\subseteq Z\mid A\ne\EmptySet,\ A\text{ is compact}\}.
\]
For
$z\in Z$
and a nonempty subset
$W\subseteq Z$,
we put
$h(z,W)=\inf_{w\in W}h(z,w)$.
For real numbers
$s,t$,
we write
$s\vee t=\max\{s,t\}$.
On
$\CompactHyperspace(Z)$,
we define the \emph{Hausdorff metric} by setting,
for all
$A,B\in\CompactHyperspace(Z)$,
\[
 \HausdorffDistance{h}(A,B)=\max_{z\in A}h(z,B)\vee\max_{w\in B}h(w,A).
\]
We call the metric space
$\Kmetric{Z}{h}$
the \emph{Hausdorff hyperspace} of
$\MetricSpace{Z}{h}$.

In this paper,
we prove that the isometry type of a nonempty compact metric space is uniquely determined by that of its Hausdorff hyperspace.

\begin{theorem}\label{thm:main}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces.
If
$\Kmetric{X}{d}$
and
$\Kmetric{Y}{e}$
are isometric,
then
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
are isometric.
\end{theorem}

Let
$f\colon S\to T$
be a map and let
$A\subseteq S$
and
$B\subseteq T$.
For the map
$f$,
we define the \emph{direct image} of
$A$
and the \emph{inverse image} of
$B$,
respectively,
by
\[
 \DirectImage{f}(A)=\{\MapValue{f}{x}\mid x\in A\},\qquad
 \InverseImage{f}(B)=\{x\in S\mid \MapValue{f}{x}\in B\}.
\]
If
$f$
is bijective,
we define its inverse
$f^{-1}\colon T\to S$
by requiring that for every
$x\in S$
we have
$\MapValue{f^{-1}}{\MapValue{f}{x}}=x$.
In particular,
for a map
$J\colon\CompactHyperspace(X)\to\CompactHyperspace(Y)$
and a point
$A\in\CompactHyperspace(X)$,
we write
$\MapValue{J}{A}$
for the value of
$J$
at that point.
For a family
$\HypFamily\subseteq\CompactHyperspace(X)$,
its direct image is
$\DirectImage{J}(\HypFamily)=\{\MapValue{J}{A}\mid A\in\HypFamily\}$.

\subsection{Isometries of hyperspaces and singletons}
For all
$x,z\in X$,
the Hausdorff distance between the singletons satisfies
\[
 \HausdorffDistance{d}(\{x\},\{z\})=d(x,z).
\]
Thus,
if an isometry
$J\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}$
satisfies
\[
 \{\SingletonImage{J}{x}\mid x\in X\}=\{\{y\}\mid y\in Y\},
\]
then we can define a map
$f\colon X\to Y$
by requiring
$\{\MapValue{f}{x}\}=\SingletonImage{J}{x}$
for each
$x\in X$.
The map
$f$
is surjective,
and for all
$x,z\in X$
we have
\[
 e(\MapValue{f}{x},\MapValue{f}{z})
 =\HausdorffDistance{e}(\SingletonImage{J}{x},\SingletonImage{J}{z})=d(x,z).
\]
We first discuss the relation between Theorem~\ref{thm:main} and earlier results.
We then exhibit an isometry that fails to preserve the family of singletons.

For nonempty compact metric spaces
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$,
we define their \emph{Gromov--Hausdorff distance} by
\[
 \GHDistance\bigl(\MetricSpace{X}{d},\MetricSpace{Y}{e}\bigr)
 =\inf_{\MetricSpace{Z}{h},f,g}\HausdorffDistance{h}\bigl(\DirectImage{f}(X),\DirectImage{g}(Y)\bigr),
\]
where the infimum is taken over all metric spaces
$\MetricSpace{Z}{h}$
and all pairs of isometric embeddings
$f\colon\MetricSpace{X}{d}\to\MetricSpace{Z}{h}$
and
$g\colon\MetricSpace{Y}{e}\to\MetricSpace{Z}{h}$.
Mikhailov
\cite[author version, Theorem~3.7]{Mikhailov2018}
proved that for all nonempty compact metric spaces
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
we have
\[
 \GHDistance\bigl(\Kmetric{X}{d},\Kmetric{Y}{e}\bigr)
 \le \GHDistance\bigl(\MetricSpace{X}{d},\MetricSpace{Y}{e}\bigr).
\]
By Theorem~\ref{thm:main},
if the left-hand side is zero,
then the right-hand side is zero.
The author
\cite[Theorem~3.3]{IshikiFinite}
previously proved this implication under two additional assumptions.
The spaces
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
were finite,
and in each space distinct two-point subsets determined distinct distances.
We remove both assumptions.

Foertsch
\cite[Theorem~2]{Foertsch2005}
proved the following result.
Let
$\MetricSpace{Z}{h}$
be a proper uniquely geodesic space in which each geodesic segment extends indefinitely in both directions and the image of the extension is unique.
Then for every isometry
$F$
of
$\Kmetric{Z}{h}$
onto itself there exists an isometry
$f$
of
$\MetricSpace{Z}{h}$
onto itself such that for every
$A\in\CompactHyperspace(Z)$
we have
\[
                  \MapValue{F}{A}=\DirectImage{f}(A).
\]

For three points
$a<b<c$
on the real line,
put
$Z=\{a,b,c\}$.
Aseev,
Tetenov,
and Maksimova
\cite[Section~1, p.~149]{Aseev2005}
constructed the following isometry
$F$
of the hyperspace onto itself.
For each
$A\in\CompactHyperspace(Z)$,
put
\[
 \MapValue{F}{A}=
 \begin{cases}
 Z & (A=\{a,c\}),\\
 \{a,c\} & (A=Z),\\
 A & (A\notin\{\{a,c\},Z\})
 \end{cases}.
\]
This map fixes every singleton,
but no isometry of the underlying space induces it.

\begin{example}\label{ex:two}
Let
$\MetricSpace{X}{d}$
be a two-point metric space and write
$X=\{x,y\}$.
Define a map
$J\colon\CompactHyperspace(X)\to\CompactHyperspace(X)$
by
\[
                \SingletonImage{J}{x}=\{x\},\qquad \SingletonImage{J}{y}=X,\qquad \MapValue{J}{X}=\{y\}.
\]
Then
$J$
is an isometry of
$\Kmetric{X}{d}$
onto itself and maps the singleton
$\{y\}$
to
$X$.
Moreover,
if we put
$U=\{x\}$,
then
$\DirectImage{J}(\CompactHyperspace(U))=\CompactHyperspace(U)$,
although
$X\cap U\ne\EmptySet$
and
$\MapValue{J}{X}\cap U=\EmptySet$.
\end{example}
\begin{proof}
Any two distinct elements of
$\CompactHyperspace(X)$
are at distance
$d(x,y)$
from each other.
Hence the permutation
$J$
is an isometry.
The only element of
$\CompactHyperspace(U)=\{\{x\}\}$
is a fixed point of
$J$,
and we have
$X\cap U=\{x\}$
and
$\MapValue{J}{X}\cap U=\{y\}\cap\{x\}=\EmptySet$.
\end{proof}

\subsection{Outline of the proof}
Under the hypotheses of Theorem~\ref{thm:main},
an isometry of the hyperspaces need not preserve singletons (Example~\ref{ex:two}).
For any homeomorphism
$J\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}$
and
$r>0$,
put
\[
 \PairRel{r}{J}=\{(x,y)\in X\times Y\mid \HausdorffDistance{e}(\SingletonImage{J}{x},\{y\})<r\}.
\]
Regard
$X,Y$
as disjoint summands of
$X\sqcup Y$.
Define the projections
$\Projection_X\colon X\times Y\to X$
and
$\Projection_Y\colon X\times Y\to Y$
by
$\MapValue{\Projection_X}{x,y}=x$
and
$\MapValue{\Projection_Y}{x,y}=y$
for
$(x,y)\in X\times Y$.
If
$R\subseteq X\times Y$
satisfies
$\ProjectionImage{X}{R}=X$
and
$\ProjectionImage{Y}{R}=Y$,
we call
$R$
a \emph{correspondence} between
$X$
and
$Y$.
For
$Z=X,Y$,
put
$\PairImage{Z}(J,r)=\ProjectionImage{Z}{\PairRel{r}{J}}$.
For each
$r>0$
we seek
$J$
making
$\PairRel{r}{J}$
a correspondence.

We index sequences by
$\Nzero$,
write
$i<k$
for
$0\le i<k$
and put
$\Card(I)=|I|$
for finite
$I$.
For each homeomorphism
$J$,
put
\[
 \SubspacePairs{J}=\{(U,V)\in\CompactHyperspace(X)\times\CompactHyperspace(Y)\mid \DirectImage{J}(\CompactHyperspace(U))=\CompactHyperspace(V)\}.
\]
Fix
$r>0$.
Choose a countable
$L\subseteq(0,\infty)$
and a sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfying \eqref{cond:below} and~\eqref{cond:radii} of Section~\ref{sec:homeo} with
$\max L=r$.
For instance,
take
$L=\{rq\mid q\in\Q,\ 0<q\le 1\}$
and
$\TestRadius{n}=2^{-n}r$.
Let
$\Js(L)$
consist of the homeomorphisms preserving open balls of radii in
$L$.
The assumed isometry shows that
$\Js(L)\ne\EmptySet$.
Proposition~\ref{prop:maxim} yields
$J\in\Js(L)$
with
$\SubspacePairs{J}$
maximal under inclusion in
$\{\SubspacePairs{T}\mid T\in\Js(L)\}$.

In Section~\ref{sec:measure},
for
$Z=X,Y$,
we adjoin the empty set as an isolated point in
$\KK(Z)=\CompactHyperspace(Z)\cup\{\EmptySet\}$.
The probability measure
$\HypLaw{Z}$
maximizing a weighted sum of covering information
\cite[Sections~8 and~9]{IshikiCancellation}
at radii
$\TestRadius{n}$
has full support.
Extend
$J$
to
$\ExtendedMap{J}\colon\KK(X)\to\KK(Y)$
by
$\MapValue{\ExtendedMap{J}}{\EmptySet}=\EmptySet$.
Since
$\ExtendedMap{J}$
preserves open balls of each radius
$\TestRadius{n}$
and hence the sum,
uniqueness of the maximizer yields
$\ExtendedMap{J}\Pushforward\HypLaw{X}=\HypLaw{Y}$
(Propositions~\ref{prop:lift} and~\ref{prop:extended-law}).

Put
$\PairImage{Z}=\PairImage{Z}(J,r)$
and
$\AvoidanceFamily{Z}=\{A\in\KK(Z)\mid A\cap\PairImage{Z}=\EmptySet\}$.
For each positive integer
$m$,
equip
$\KK(Z)^m$
with
$\PP{Z}{m}=\HypLaw{Z}^{\otimes m}$.
Let
$\JointEvent{X},\JointEvent{Y}$
be finite intersections of paired distance,
containment and empty set events on matching coordinates (Subsection~\ref{sub:paired-events}).
We compare distances with
$s\in L$
and test containment in the respective open
$\TestRadius{n}$-neighborhoods
of the sets in
$(U,V)\in\SubspacePairs{J}$.
The map
$\ProductMap{\ExtendedMap{J}}{m}$
carries
$\PP{X}{m}$
to
$\PP{Y}{m}$
and
$\JointEvent{X}$
to
$\JointEvent{Y}$
(Propositions~\ref{prop:neighborhood} and~\ref{prop:extended-law}).
Preserving containment need not preserve avoidance (Example~\ref{ex:two}).

Consider open
$U\subseteq\PairImage{X}$
and
$V\subseteq\PairImage{Y}$
with
$\DirectImage{J}(\CompactHyperspace(U))=\CompactHyperspace(V)$.
By Lemma~\ref{lem:cover} finitely many such pairs
$\{(U_i,V_i)\}_{i<k}$
cover both sides and every pair satisfies
$U\subseteq U_i$
and
$V\subseteq V_i$
for a common
$i<k$.
The probabilities of
$\JointEvent{X},\JointEvent{Y}$
still agree if the zeroth coordinate must be contained in corresponding finite intersections or must be empty.
The product formula of Section~\ref{sec:exchange} (Proposition~\ref{prop:ratio}) uses independence of restrictions to a clopen set and its complement when their distance is at least
$r$.
It yields equal probabilities of
$\JointEvent{Z}$
occurring with the zeroth coordinate in
$\AvoidanceFamily{Z}$
(see \eqref{eq:one}).

With
$m=1$
and no conditions,
$\HypLaw{X}(\AvoidanceFamily{X})=\HypLaw{Y}(\AvoidanceFamily{Y})\ge\HypLaw{X}(\{\EmptySet\})>0$.
Dividing by this common value yields equal probabilities of
$\JointEvent{X},\JointEvent{Y}$
after conditioning only the zeroth coordinate on
$\AvoidanceFamily{Z}$.
Since
$\PairImage{Z}$
is clopen (Proposition~\ref{prop:row}),
so is
$\AvoidanceFamily{Z}$.
Full support of
$\HypLaw{Z}$
implies that the conditional law has support
$\AvoidanceFamily{Z}$.

For each
$x\in X\setminus\PairImage{X}$
this equality allows us to approximate
$\{x\}$
in the zeroth coordinate on the
$X$
side and choose finite nets in the remaining coordinates on both sides.
As the radii tend to zero,
a subsequence of the sets of matched pairs converges to the graph of a homeomorphism
$\ExtendedMap{T}$
(Theorem~\ref{lem:law}).
Thus we obtain
$T\in\Js(L)$
with
\[
 \SubspacePairs{J}\subseteq\SubspacePairs{T},\qquad \SingletonImage{T}{x}\in\AvoidanceFamily{Y}
\]
(Proposition~\ref{prop:outside}).
Maximality implies
$\SubspacePairs{J}=\SubspacePairs{T}$.

In Section~\ref{sec:growth} we argue by contradiction.
Suppose that
$\OutsidePoints=(X\setminus\PairImage{X})\sqcup(Y\setminus\PairImage{Y})$
is nonempty.
For
$p\in\OutsidePoints$,
put
$\Incidence(p)=\{(U,V)\in\SubspacePairs{J}\mid p\in U\sqcup V\}$.
Choose a maximal element
$\MaxIncidence$
of
$\{\Incidence(p)\mid p\in\OutsidePoints\}$
and put
$\MaximalPoints=\{p\in\OutsidePoints\mid\Incidence(p)=\MaxIncidence\}$
(Lemma~\ref{lem:maximal}).
For each
$p\in\MaximalPoints$,
apply Proposition~\ref{prop:outside} to
$J$
or
$J^{-1}$
to choose a homeomorphism
$\PointMap{p}$
from one hyperspace to the other.
Each
$u$
in
$\PointImage{p}=\SingletonImage{\PointMap{p}}{p}$
belongs to
$\OutsidePoints$
and satisfies
$\MaxIncidence\subseteq\Incidence(u)$,
so
$u\in\MaximalPoints$
by maximality.
By Proposition~\ref{prop:inclusion},
$\PointImage{p}$
is at distance at least
$r$
from every singleton.

By Proposition~\ref{prop:anchor} and compactness of
$\MaximalPoints$,
there is a common
$b\in L\cap(0,r)$
such that each
$p\in\MaximalPoints$
has a distinct neighbor at distance less than
$b$.
For sufficiently large
$n$,
choose
$p$
minimizing the
$\TestRadius{n}$-separation
number of the closure of the open hyperspace ball of radius
$b$
centered at
$\{p\}$.
Propositions~\ref{prop:weight} and~\ref{prop:uniform} yield a smaller number at some
$u\in\PointImage{p}$,
a contradiction.
Thus
$\PairRel{r}{J}$
is a correspondence (Theorem~\ref{thm:good}).

In Section~\ref{sec:limit} we treat a nonempty finite set of positive rational radii in decreasing order,
choosing homeomorphisms that retain all matched pairs of subhyperspaces.
Let
$t$
be the minimum.
For any
$(x,y),(z,w)$
in the closure of the last correspondence and each chosen
$s$,
the inequality
$d(x,z)<s$
implies
$e(y,w)<s+2t$,
and likewise with the roles reversed (Proposition~\ref{prop:transfer},
\eqref{eq:bound} and~\eqref{eq:inverse-bound}).
As increasing finite sets exhaust the positive rationals,
$t\to0$.
By Theorem~\ref{cit:hyp} the closures have a convergent subsequence.
By Lemma~\ref{lem:graph} its limit is the graph of a homeomorphism preserving open balls of all positive rational radii.
Density of the rationals implies that this map is an isometry.

\begin{useofai}
The author used OpenAI Codex based on GPT-6 to develop and check the probabilistic proof,
search the literature,
and prepare the Japanese manuscript,
the English translation,
and the \LaTeX{} source.
\end{useofai}

\begin{acknowledgements}
This work was supported by JSPS KAKENHI Grant Number JP24KJ0182.
The author sincerely thanks Takao~Yuyama for providing an environment in which to write this paper.
\end{acknowledgements}
\section{Preliminaries}\label{sec:homeo}
When replacing a homeomorphism between hyperspaces,
we preserve the pairs of subhyperspaces that it already matches.
To this end,
among the homeomorphisms preserving open balls of prescribed radii,
we choose one for which the family of matched pairs is maximal with respect to inclusion (Proposition~\ref{prop:maxim}).
We also use Lemma~\ref{lem:graph},
which underlies this choice,
to construct a homeomorphism between hyperspaces in Section~\ref{sec:rows} and an isometry between the underlying spaces in Section~\ref{sec:limit}.

\subsection{Open balls and subhyperspaces}
We express the closure and the open neighborhoods of a subhyperspace in terms of those of the underlying set.
We then establish a sufficient condition under which adjoining a common compact set to every member of a
$\delta$-separated subset of the hyperspace preserves both its cardinality and its
$\delta$-separation (Lemma~\ref{lem:separation}).
We use this operation to compare the separation numbers of two families in Sections~\ref{sec:rows} and \ref{sec:growth}.

In what follows,
let
$\MetricSpace{X}{d}$,
$\MetricSpace{Y}{e}$,
and
$\MetricSpace{Z}{h}$
be nonempty compact metric spaces.
For
$W\subseteq Z$,
put
$\CompactHyperspace(W)=\{A\in\CompactHyperspace(Z)\mid A\subseteq W\}$
and call it a \emph{subhyperspace} of
$\CompactHyperspace(Z)$.
In particular,
$\CompactHyperspace(\EmptySet)=\EmptySet$.

For each nonempty subset
$W\subseteq Z$,
we call
$\MetricDiameter{W}{h}=\sup_{v,w\in W}h(v,w)$
the \emph{diameter} of
$W$.
By an \emph{isometry} we mean a bijection that preserves distances.

\begin{theorem}[Blaschke, see Burago, Burago, and Ivanov {\cite[Theorem~7.3.8]{BBI}}]\label{cit:hyp}
If
$\MetricSpace{Z}{h}$
is a nonempty compact metric space,
then so is
$\Kmetric{Z}{h}$.
\end{theorem}

For
$r>0$,
$z\in Z$,
and
$W\subseteq Z$,
put
\[
 \yoopenball{z}{r}{h}=\{w\in Z\mid h(z,w)<r\},\qquad
 \setopen{W}{r}{h}=\bigcup_{z\in W}\yoopenball{z}{r}{h}.
\]
We call
$\yoopenball{z}{r}{h}$
the \emph{open ball} centered at
$z$
with radius
$r$,
and
$\setopen{W}{r}{h}$
the \emph{open
$r$-neighborhood} of
$W$.
Let
$W\subseteq V\subseteq Z$.
If
$V\subseteq\setopen{W}{r}{h}$,
we call
$W$
an \emph{$r$-net} in
$V$.
For a topological space
$S$
and a subset
$A$
of this space,
we denote the closure of the subset by
\[
 \cl_S A=\bigcap\{C\subseteq S\mid A\subseteq C,\ C\text{ is closed in }S\}.
\]

\begin{proposition}\label{prop:reach}
Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space.
Let
$A,C\in\CompactHyperspace(Z)$
and
$r>0$.
Then
\begin{equation}\label{eq:reach}
 C\in\HypBall{A}{r}{h}
 \iff C\subseteq\setopen{A}{r}{h}\ \text{and}\ A\subseteq\setopen{C}{r}{h}.
\end{equation}
In particular,
for every
$z\in Z$
we have
$\HypBall{\{z\}}{r}{h}=\CompactHyperspace(\yoopenball{z}{r}{h})$.
\end{proposition}
\begin{proof}
The inclusion
$C\subseteq\setopen{A}{r}{h}$
holds if and only if for every
$w\in C$
we have
$h(w,A)<r$.
Since
$C$
is compact and the distance function
$h(\,\cdot\,,A)$
is continuous,
this condition is equivalent to
$\max_{w\in C}h(w,A)<r$.
Combining this equivalence with the one obtained by interchanging
$A$
and
$C$,
we obtain \eqref{eq:reach}.
When
$A=\{z\}$,
the set
$C$
is nonempty,
so
$C\subseteq\yoopenball{z}{r}{h}$
implies
$z\in\setopen{C}{r}{h}$.
This proves the equality for a ball centered at a singleton.
\end{proof}

\begin{proposition}\leavevmode\label{prop:enlarge}%
Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space.
Let
$W\subseteq Z$
and
$r>0$.
Then
\begin{align}
 \cl_{\CompactHyperspace(Z)}\CompactHyperspace(W)
   &=\CompactHyperspace(\cl_Z W),\label{eq:marktop}\\
 \setopen{\CompactHyperspace(W)}{r}{\HausdorffDistance{h}}
   &=\CompactHyperspace(\setopen{W}{r}{h}).\label{eq:hyp-neighborhood}
\end{align}
\end{proposition}
\begin{proof}
If
$W=\EmptySet$,
both sides of each equality are empty.
Hence we assume that
$W\ne\EmptySet$.

We first prove \eqref{eq:hyp-neighborhood}.
For
$A\in\CompactHyperspace(W)$
and
$C\in\HypBall{A}{r}{h}$,
it follows from \eqref{eq:reach} that
$C\subseteq\setopen{A}{r}{h}\subseteq\setopen{W}{r}{h}$.

Conversely,
let
$C\in\CompactHyperspace(\setopen{W}{r}{h})$.
Among the open balls of radius
$r$
centered at points of
$W$,
those meeting
$C$
cover
$C$.
By the compactness of
$C$,
we can choose a finite set
\[
 A\subseteq\{z\in W\mid C\cap\yoopenball{z}{r}{h}\ne\EmptySet\}
\]
such that
$C\subseteq\bigcup_{z\in A}\yoopenball{z}{r}{h}$.
Thus
$A\in\CompactHyperspace(W)$,
and we have
$C\subseteq\setopen{A}{r}{h}$
and
$A\subseteq\setopen{C}{r}{h}$.
By \eqref{eq:reach} we have
$C\in\HypBall{A}{r}{h}$.

This proves \eqref{eq:hyp-neighborhood}.
Applying it for all
$r>0$,
we obtain
\[
 \begin{aligned}
 \cl_{\CompactHyperspace(Z)}\CompactHyperspace(W)
 &=\bigcap_{r>0}\setopen{\CompactHyperspace(W)}{r}{\HausdorffDistance{h}}\\
 &=\bigcap_{r>0}\CompactHyperspace(\setopen{W}{r}{h})
  =\CompactHyperspace(\cl_Z W).
 \end{aligned}
\]
Indeed,
for each
$C\in\CompactHyperspace(Z)$,
containment in
$\setopen{W}{r}{h}$
for every
$r>0$
is equivalent to
$C\subseteq\cl_Z W$.
\end{proof}

The equality \eqref{eq:marktop} is also a special case of Michael's closure formula
\cite[Lemma~2.3.2, p.~156]{Michael1951}.

We now define separation numbers.
Let
$\delta>0$.
In a metric space
$\MetricSpace{Z}{h}$,
let
$S$
be a subset such that for all distinct
$z,w\in S$
we have
$h(z,w)\ge\delta$.
We call
$S$
a \emph{$\delta$-separated set}.
For a nonempty family
$\HypFamily\subseteq\CompactHyperspace(Z)$,
put
\[
 \SepNum{\delta}{\HypFamily}
 =\sup\{\Card(\SeparatedFamily)\mid \SeparatedFamily\subseteq\HypFamily,
                         \SeparatedFamily\text{ is }\delta\text{-separated}\}
\]
and call this number the \emph{separation number} of
$\HypFamily$.

\begin{lemma}\label{lem:separation}
Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space.
Let
$\EmptySet\ne\HypFamily\subseteq\CompactHyperspace(Z)$
and
$\delta>0$.
Then there exists a finite
$\delta$-separated set
$\SeparatedFamily\subseteq\HypFamily$
such that
$\Card(\SeparatedFamily)=\SepNum{\delta}{\HypFamily}$.
Take any such
$\SeparatedFamily$
and let
$V\in\CompactHyperspace(Z)$.
Assume that for every
$B\in\SeparatedFamily$
and every
$v\in V$
we have
\[
 h(v,B)\ge\delta.
\]
Then
$\{B\cup V\mid B\in\SeparatedFamily\}$
is also a
$\delta$-separated set of cardinality
$\Card(\SeparatedFamily)$.
\end{lemma}
\begin{proof}
By Theorem~\ref{cit:hyp} we can cover
$\CompactHyperspace(Z)$
by finitely many open balls of radius
$\delta/2$.
Any two elements of the same ball are at distance less than
$\delta$.
Thus each ball contains at most one element of any
$\delta$-separated set.
Hence the cardinalities of the
$\delta$-separated subsets of
$\HypFamily$
are bounded above and their maximum is a positive integer.
This maximum equals
$\SepNum{\delta}{\HypFamily}$.

Let
$B,C,V\in\CompactHyperspace(Z)$
and assume that for every
$v\in V$
we have
$h(v,B)\ge\delta$
and
$h(v,C)\ge\delta$.
Then
\begin{equation}\label{eq:adjoin}
 \HausdorffDistance{h}(B\cup V,C\cup V)<\delta
                  \iff\HausdorffDistance{h}(B,C)<\delta.
\end{equation}
First assume the left-hand side.
For each
$z\in B$,
we have
$h(z,C\cup V)<\delta$
and
$h(z,V)\ge\delta$,
so that
$h(z,C)<\delta$.
Similarly,
for every
$w\in C$
we have
$h(w,B)<\delta$.
By \eqref{eq:reach} we obtain
$\HausdorffDistance{h}(B,C)<\delta$.
The converse follows from
$\HausdorffDistance{h}(B\cup V,C\cup V)\le\HausdorffDistance{h}(B,C)$.

Let
$\SeparatedFamily\subseteq\HypFamily$
be any
$\delta$-separated set and assume that
$V$
satisfies
$h(v,B)\ge\delta$
for all
$B\in\SeparatedFamily$
and
$v\in V$.
For distinct
$B,C\in\SeparatedFamily$
we have
$\HausdorffDistance{h}(B,C)\ge\delta$,
and hence \eqref{eq:adjoin} implies
$\HausdorffDistance{h}(B\cup V,C\cup V)\ge\delta$.
Define a map
$\SeparatedFamily\to\CompactHyperspace(Z)$
by
$B\mapsto B\cup V$.
We have shown that this map is injective and that its image is
$\delta$-separated.
\end{proof}

\subsection{Maps preserving open balls and limits of graphs}
We consider a convergent sequence of nonempty compact subsets of a product space.
Assume that the images of these sets under the two coordinate projections converge in Hausdorff distance to the respective factors.
Lemma~\ref{lem:graph} provides a sufficient condition for the limit of the original sequence to be the graph of a homeomorphism.
We allow an error tending to zero in comparing distances in the two coordinates.
In the limit,
we remove this error by approximating each radius from below.

Let
$L\subseteq(0,\infty)$
be a countable set.
We assume that for every
$r\in L$
we have
\begin{equation*}
 r=\sup\bigl(L\cap(0,r)\bigr).\tag{D}\label{cond:below}
\end{equation*}
By condition~\eqref{cond:below},
for every
$r\in L$
and every
$a\in[0,r)$
there exists
$s\in L$
such that
$a<s<r$.

We also take a sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
of positive numbers.
We assume that for every
$n\in\Nzero$
we have
\begin{equation*}
 \TestRadius{n}\in L,\qquad 0<\TestRadius{n+1}<\TestRadius{n},\qquad
 \lim_{j\to\infty}\TestRadius{j}=0.\tag{R}\label{cond:radii}
\end{equation*}

Letting
$J$
range over all homeomorphisms from
$\Kmetric{X}{d}$
onto
$\Kmetric{Y}{e}$,
put
\[
 \Js(L)=\bigcap_{r\in L}\ \bigcap_{A\in\CompactHyperspace(X)}
 \{J\mid \DirectImage{J}(\HypBall{A}{r}{d})=\HypBall{\MapValue{J}{A}}{r}{e}\}.
\]
If
$J\in\Js(L)$,
we say that
$J$
\emph{preserves open balls of all radii in
$L$}.

For any such homeomorphism
$J$,
bijectivity implies that for every
$r\in L$
and all
$A,B\in\CompactHyperspace(X)$
we have
\[
 \MapValue{J}{B}\in\DirectImage{J}(\HypBall{A}{r}{d})
 \iff B\in\HypBall{A}{r}{d}.
\]
Thus
$J\in\Js(L)$
if and only if for every
$r\in L$
and all
$A,B\in\CompactHyperspace(X)$
we have
\begin{equation}\label{eq:tests}
        \HausdorffDistance{d}(A,B)<r\iff\HausdorffDistance{e}(\MapValue{J}{A},\MapValue{J}{B})<r.
\end{equation}
Let
$J\in\Js(L)$.
For every
$r\in L$
and all
$C,D\in\CompactHyperspace(Y)$,
taking
$A=\MapValue{J^{-1}}{C}$
and
$B=\MapValue{J^{-1}}{D}$
in \eqref{eq:tests},
we obtain
\[
 \HausdorffDistance{e}(C,D)<r
 \iff \HausdorffDistance{d}(\MapValue{J^{-1}}{C},\MapValue{J^{-1}}{D})<r.
\]

Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be metric spaces.
On
$X\times Y$
we define a metric
$d\boxt e$
by setting,
for all
$(x,y),(z,w)\in X\times Y$,
\[
 (d\boxt e)((x,y),(z,w))=d(x,z)\vee e(y,w).
\]
We define the \emph{maximum product} of these spaces by
\[
 \MetricSpace{X}{d}\boxt\MetricSpace{Y}{e}=\MetricSpace{X\times Y}{d\boxt e}.
\]
Whenever we equip a product with a metric below,
we use the maximum product.

\begin{lemma}\label{lem:graph}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces.
Let
$L\subseteq(0,\infty)$
be countable and assume that this set and the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy conditions~\eqref{cond:below} and \eqref{cond:radii}.
Take
$C\in\CompactHyperspace(X\times Y)$
and a sequence
$\{\CompactRelation{j}\}_{j\in\Nzero}$
in
$\CompactHyperspace(X\times Y)$.
Assume that
$\HausdorffDistance{d\boxt e}(\CompactRelation{j},C)\to0$
and that the images under the two coordinate projections satisfy
\[
 \HausdorffDistance{d}(\ProjectionImage{X}{\CompactRelation{j}},X)\to0,\qquad
 \HausdorffDistance{e}(\ProjectionImage{Y}{\CompactRelation{j}},Y)\to0.
\]
Let
$\{\gamma_j\}_{j\in\Nzero}$
be a sequence of nonnegative real numbers converging to zero.
Assume that for every
$s\in L$
there exists
$j_0\in\Nzero$
such that for every
$j\ge j_0$
and all
$(x,y),(z,w)\in\CompactRelation{j}$
we have
\begin{align}
 d(x,z)<s&\ \Longrightarrow\ e(y,w)<s+\gamma_j,\label{eq:graph-forward}\\
 e(y,w)<s&\ \Longrightarrow\ d(x,z)<s+\gamma_j.\label{eq:graph-backward}
\end{align}
Then
$C$
is the graph of a homeomorphism
$T\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{e}$,
and for every
$r\in L$
and all
$x,z\in X$
we have
\[
                   d(x,z)<r\iff e(\MapValue{T}{x},\MapValue{T}{z})<r.
\]
Moreover,
if for each
$j\in\Nzero$
we choose
$(x_j,y_j)\in \CompactRelation{j}$,
then for every
$x\in X$
and every
$y\in Y$
we have
\begin{align}
 x_j\to x&\ \Longrightarrow\ y_j\to \MapValue{T}{x},\label{eq:graph-limit}\\
 y_j\to y&\ \Longrightarrow\ x_j\to \MapValue{T^{-1}}{y}.\label{eq:inverse-graph-limit}
\end{align}
\end{lemma}
\begin{proof}
Since
$\Projection_X$
is
$1$-Lipschitz,
we have
\[
 \HausdorffDistance{d}(\ProjectionImage{X}{\CompactRelation{j}},\ProjectionImage{X}{C})
 \le \HausdorffDistance{d\boxt e}(\CompactRelation{j},C)\longrightarrow0.
\]
By assumption,
$\ProjectionImage{X}{\CompactRelation{j}}$
also converges to
$X$.
By the uniqueness of the limit,
$\ProjectionImage{X}{C}=X$.
Arguing in the same way for
$\Projection_Y$,
we obtain
$\ProjectionImage{Y}{C}=Y$.

Take
$(x,y),(z,w)\in C$.
By Hausdorff convergence,
we can choose
$(x_j,y_j),(z_j,w_j)\in \CompactRelation{j}$
converging to these two points,
respectively.
Let
$r\in L$
and assume that
$d(x,z)<r$.
By condition~\eqref{cond:below} we can take
$s\in L$
such that
$d(x,z)<s<r$.
For all sufficiently large
$j$
we have
$d(x_j,z_j)<s$.
Hence \eqref{eq:graph-forward} and
$\gamma_j\to0$
imply
\[
       e(y,w)=\lim_{j\to\infty}e(y_j,w_j)\le s<r.
\]
Similarly,
by \eqref{eq:graph-backward},
if
$e(y,w)<r$,
then
$d(x,z)<r$.

If
$x=z$,
then for every
$n$
we have
$e(y,w)<\TestRadius{n}$.
Since the radii tend to zero by condition~\eqref{cond:radii},
we obtain
$y=w$.
Conversely,
if
$y=w$,
then
$x=z$
by the same argument.
Both projections restricted to
$C$
are therefore continuous bijections and hence homeomorphisms by compactness.
Define a map
$T\colon X\to Y$
by
$T=(\Projection_Y\restr_C)\circ(\Projection_X\restr_C)^{-1}$.
Then
$T$
is a homeomorphism and
$C=\{(x,\MapValue{T}{x})\mid x\in X\}$.
For all
$x,z\in X$,
substituting
$y=\MapValue{T}{x}$
and
$w=\MapValue{T}{z}$
in the equivalence proved above,
we see that
$T$
preserves open balls of all radii in
$L$.

Finally,
for each
$j$
let
$(x_j,y_j)\in\CompactRelation{j}$
and assume that
$x_j\to x$.
Take any convergent subsequence
$\{y_{j_k}\}_{k\in\Nzero}$
of
$\{y_j\}_{j\in\Nzero}$
and let
$v$
be its limit.
Then
$(x_{j_k},y_{j_k})\to(x,v)$
and
\[
 (d\boxt e)((x_{j_k},y_{j_k}),C)\le \HausdorffDistance{d\boxt e}(\CompactRelation{j_k},C)\longrightarrow0.
\]
Since
$C$
is closed,
we have
$(x,v)\in C$,
that is,
$v=\MapValue{T}{x}$.
Since
$Y$
is compact and all convergent subsequences have this same limit,
we obtain
$y_j\to\MapValue{T}{x}$.
Interchanging the two coordinates,
we also see that if
$y_j\to y$,
then
$x_j\to\MapValue{T^{-1}}{y}$.
\end{proof}

\subsection{Maximal families of pairs of subhyperspaces}
We record the pairs of subhyperspaces matched by a homeomorphism and examine how they correspond after taking open neighborhoods on both sides (Proposition~\ref{prop:neighborhood}).
We then identify each member of
$\Js(L)$
with its graph.
Using Lemma~\ref{lem:graph},
we prove that
$\Js(L)$
is compact and choose a maximal family of pairs subject to preserving prescribed pairs (Proposition~\ref{prop:maxim}).
For each homeomorphism
$J\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}$,
put
\[
 \SubspacePairs{J}=\{(U,V)\in\CompactHyperspace(X)\times\CompactHyperspace(Y)\mid \DirectImage{J}(\CompactHyperspace(U))=\CompactHyperspace(V)\}.
\]
Here
$\PairOperator$
stands for domains and codomains.
Since
$J$
is bijective,
we have
\[
 \SubspacePairs{J^{-1}}=\{(V,U)\mid(U,V)\in\SubspacePairs{J}\}.
\]
Thus for homeomorphisms
$J,T\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}$
we have
\[
 \SubspacePairs{J}\subseteq\SubspacePairs{T}
 \quad\Longrightarrow\quad
 \SubspacePairs{J^{-1}}\subseteq\SubspacePairs{T^{-1}}.
\]

\begin{proposition}\label{prop:neighborhood}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces.
Let
$L\subseteq(0,\infty)$
be countable and assume that this set and the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy conditions~\eqref{cond:below} and \eqref{cond:radii}.
Let
$J\in\Js(L)$
and
$r\in L$.
If
$U\subseteq X$
and
$V\subseteq Y$
satisfy
$\DirectImage{J}(\CompactHyperspace(U))=\CompactHyperspace(V)$,
then
\begin{equation}\label{eq:stable}
             \DirectImage{J}(\CompactHyperspace(\setopen{U}{r}{d}))=\CompactHyperspace(\setopen{V}{r}{e}).
\end{equation}
\end{proposition}
\begin{proof}
By \eqref{eq:tests} and the surjectivity of
$J$,
for every
$A\in\CompactHyperspace(X)$
we have
\[
 \DirectImage{J}\bigl(\HypBall{A}{r}{d}\bigr)
   =\HypBall{\MapValue{J}{A}}{r}{e}.
\]
Taking the union over
$A\in\CompactHyperspace(U)$
and applying \eqref{eq:hyp-neighborhood} of Proposition~\ref{prop:enlarge} on both sides,
we obtain
\[
 \begin{aligned}
 \DirectImage{J}(\CompactHyperspace(\setopen{U}{r}{d}))
 &= \DirectImage{J}(\setopen{\CompactHyperspace(U)}{r}{\HausdorffDistance{d}})\\
 &= \setopen{\DirectImage{J}(\CompactHyperspace(U))}{r}{\HausdorffDistance{e}}\\
 &= \setopen{\CompactHyperspace(V)}{r}{\HausdorffDistance{e}}
  = \CompactHyperspace(\setopen{V}{r}{e}).
 \end{aligned}
\]
\end{proof}

\begin{lemma}\label{lem:maximal}
Let
$B$
be a nonempty compact space and assign to each
$p\in B$
a set
$\Incidence(p)$.
For each
$a\in\bigcup_{p\in B}\Incidence(p)$,
put
$B_a=\{p\in B\mid a\in \Incidence(p)\}$.
If every
$B_a$
is closed in
$B$,
then for each
$p_0\in B$
there exists a maximal element
$D$
of
$\{\Incidence(p)\mid p\in B\}$
containing
$\Incidence(p_0)$,
where maximality is with respect to inclusion.
\end{lemma}
\begin{proof}
Fix
$p_0\in B$.
Take a nonempty chain
$\InclusionChain$
in
$\{\Incidence(p)\mid p\in B,\ \Incidence(p_0)\subseteq \Incidence(p)\}$.
Let
$F\subseteq\bigcup\InclusionChain$
be a finite set.
Since
$\InclusionChain$
is a nonempty chain,
there exists
$\Incidence(p)\in\InclusionChain$
such that
$F\subseteq\Incidence(p)$.
Thus
$p\in\bigcap_{a\in F}B_a$,
and the family
$\{B_a\mid a\in\bigcup\InclusionChain\}$
of closed sets has the finite intersection property.
By compactness of
$B$,
we have
\[
 \bigcap_{a\in\bigcup\InclusionChain}B_a\ne\EmptySet.
\]
Take
$q$
in this intersection.
Since
$\InclusionChain$
is nonempty,
we have
\[
   \Incidence(p_0)\subseteq\bigcup\InclusionChain\subseteq\Incidence(q).
\]
Hence
$\Incidence(q)$
contains
$\Incidence(p_0)$
and is an upper bound for
$\InclusionChain$.
By Zorn's lemma,
the subfamily of members containing
$\Incidence(p_0)$
has a maximal element
$D$.
Since every
$\Incidence(p)$
containing
$D$
also contains
$\Incidence(p_0)$,
the set
$D$
is maximal in the original family as well.
\end{proof}

\begin{proposition}\label{prop:maxim}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces.
Let
$L\subseteq(0,\infty)$
be countable and assume that this set and the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy conditions~\eqref{cond:below} and \eqref{cond:radii}.
Let
$J_0\in\Js(L)$.
Then there exists
$J\in\Js(L)$
such that
$\SubspacePairs{J_0}\subseteq\SubspacePairs{J}$
and
$\SubspacePairs{J}$
is a maximal element of
$\{\SubspacePairs{T}\mid T\in\Js(L)\}$
with respect to inclusion.
\end{proposition}
\begin{proof}
Identify each
$J\in\Js(L)$
with its graph
$\{(A,\MapValue{J}{A})\mid A\in\CompactHyperspace(X)\}$.
Each graph is a compact subset of the maximum product
$\Kmetric{X}{d}\boxt\Kmetric{Y}{e}$.
We use the induced Hausdorff metric
$\HausdorffDistance{\HausdorffDistance{d}\boxt\HausdorffDistance{e}}$
to measure distances between graphs.
By Blaschke's theorem (Theorem~\ref{cit:hyp}),
$\CompactHyperspace(\CompactHyperspace(X)\times\CompactHyperspace(Y))$
is compact.
Assume that a sequence of members of
$\Js(L)$
converges to
$C$
in this space.
Both projections of each graph are surjective,
and \eqref{eq:tests} holds.
Applying Lemma~\ref{lem:graph} to
$\Kmetric{X}{d}$
and
$\Kmetric{Y}{e}$
with
$\gamma_j=0$,
we see that
$C$
is also the graph of a member of
$\Js(L)$.
Thus
$\Js(L)$
is a closed subspace and hence compact.

Fix
$(U,V)\in\CompactHyperspace(X)\times\CompactHyperspace(Y)$.
Assume that
$J_j\to J$
in
$\Js(L)$
and that for every
$j$
we have
$(U,V)\in\SubspacePairs{J_j}$.
If
$A\in\CompactHyperspace(U)$,
then applying \eqref{eq:graph-limit} of Lemma~\ref{lem:graph} to the points
$(A,\MapValue{J_j}{A})$
on the graphs,
we obtain
$\MapValue{J_j}{A}\to \MapValue{J}{A}$.
Since
$V$
is closed,
so is
$\CompactHyperspace(V)$
by \eqref{eq:marktop}.
Thus
$\MapValue{J}{A}\in\CompactHyperspace(V)$.
Similarly,
if
$B\in\CompactHyperspace(V)$,
then \eqref{eq:inverse-graph-limit} implies
$\MapValue{J_j^{-1}}{B}\to \MapValue{J^{-1}}{B}$,
and hence
$\MapValue{J^{-1}}{B}\in\CompactHyperspace(U)$.
Consequently,
\begin{align}
 \DirectImage{J}(\CompactHyperspace(U))&\subseteq\CompactHyperspace(V),\label{eq:pair-forward}\\
 \InverseImage{J}(\CompactHyperspace(V))&\subseteq\CompactHyperspace(U).\label{eq:pair-backward}
\end{align}
Taking the direct images under
$J$
of both sides of \eqref{eq:pair-backward} and using surjectivity,
we obtain
\[
 \CompactHyperspace(V)
 =\DirectImage{J}\bigl(\InverseImage{J}(\CompactHyperspace(V))\bigr)
 \subseteq\DirectImage{J}(\CompactHyperspace(U)).
\]
Together with \eqref{eq:pair-forward} this implies
$(U,V)\in\SubspacePairs{J}$.
Hence
$\{J\in\Js(L)\mid(U,V)\in\SubspacePairs{J}\}$
is closed.
We can now apply Lemma~\ref{lem:maximal} with
$B=\Js(L)$,
$p_0=J_0$,
and
$\Incidence(J)=\SubspacePairs{J}$.
\end{proof}
\section{Selecting probability measures on hyperspaces by covering information}\label{sec:measure}
In Section~\ref{sec:rows} we choose a homeomorphism between hyperspaces by comparing joint probabilities.
On each side we compute the probability that all the prescribed conditions hold.
We therefore select probability measures of full support such that every homeomorphism preserving open balls of the prescribed radii takes one measure to the other.
We make this selection on nonempty compact metric spaces and apply it to hyperspaces with the empty set adjoined (Propositions~\ref{prop:lift} and \ref{prop:extended-law}).

\subsection{Weighted sums of covering information and maximizing measures}
We maximize a weighted sum of covering information over all probability measures and obtain a unique maximizer with full support (Proposition~\ref{prop:choose}).
Using this uniqueness,
we prove that a homeomorphism preserving open balls of the prescribed radii takes one maximizing measure to the other (Proposition~\ref{prop:prob}).
We use full support to prove positivity of joint probabilities in Section~\ref{sec:exchange} and to choose finite nets on both sides in Section~\ref{sec:rows}.
For a nonempty compact metric space
$\MetricSpace{Z}{h}$,
put
\[
 \ProbabilityMeasures(Z)=\{\lambda\mid \lambda\text{ is a Borel measure on }Z,\ \lambda(Z)=1\}.
\]
For each continuous function
$f\colon Z\to\R$,
consider the real-valued function
$\lambda\mapsto\int_Z f\dd\lambda$
on
$\ProbabilityMeasures(Z)$.
We equip
$\ProbabilityMeasures(Z)$
with the \emph{weak topology},
the weakest topology making all these functions continuous.
Let
$\lambda\in\ProbabilityMeasures(Z)$.
Define the \emph{support} of
$\lambda$
by
\[
 \supp\lambda=\{z\in Z\mid
      \text{for all } r>0 \text{ we have }\lambda(\yoopenball{z}{r}{h})>0\}.
\]
If
$\supp\lambda=Z$,
we say that
$\lambda$
has \emph{full support}.
For a measurable map
$T\colon Z\to Y$,
the \emph{pushforward} of
$\lambda$
is the measure
$T\Pushforward\lambda$
defined on every Borel set
$B\subseteq Y$
by
$(T\Pushforward\lambda)(B)=\lambda(\InverseImage{T}(B))$.
This defines a map
$T\Pushforward\colon\ProbabilityMeasures(Z)\to\ProbabilityMeasures(Y)$,
$\lambda\mapsto T\Pushforward\lambda$.

\begin{theorem}[Parthasarathy {\cite[Chapter~II, Theorem~6.4, p.~45]{Parthasarathy2005}} and Shioya {\cite[Lemma~1.15 (1), (3), p.~14]{ShioyaEnglish}}]\label{cit:prob-compact}
If
$\MetricSpace{Z}{h}$
is a nonempty compact metric space,
then
$\ProbabilityMeasures(Z)$
is compact in the weak topology.
\end{theorem}

For
$U\subseteq Z$,
define the \emph{characteristic function} (or \emph{indicator function}) of
$U$,
denoted by
$\ind_U\colon Z\to\{0,1\}$,
by setting,
for every
$z\in Z$,
\[
 \MapValue{\ind_U}{z}=
 \begin{cases}
  1 & (z\in U),\\
  0 & (z\in Z\setminus U)
 \end{cases}.
\]
For a condition
$P(z)$
on
$z\in Z$,
put
$U=\{w\in Z\mid P(w)\}$
and write
$\ind_{\{P(z)\}}=\MapValue{\ind_U}{z}$.
For a point
$z\in Z$,
define the \emph{Dirac measure}
$\DiracProbability_z$
by setting,
for every Borel set
$B\subseteq Z$,
\[
 \DiracProbability_z(B)=\MapValue{\ind_B}{z}.
\]

For
$r>0$,
put
\[
 \CoverSets{r}{Z}{h}
 =\{U\subseteq Z\mid U\text{ is nonempty and open},\ \MetricDiameter{U}{h}<r\}.
\]
We denote the \emph{convex hull} of the indicator functions of these open sets by
\[
 \begin{aligned}
 \CoverHull{r}{Z}{h}
    &=\ConvexHull\{\ind_U\mid U\in\CoverSets{r}{Z}{h}\}\\
    &=\bigcup_{m>0}
      \left\{\sum_{i<m}p_i\ind_{U_i}\ \middle|\,
       U_i\in\CoverSets{r}{Z}{h},\ p_i\ge 0,\ \sum_{i<m}p_i=1\right\}.
 \end{aligned}
\]
Here
$m$
ranges over the positive integers,
and we require
$U_i\in\CoverSets{r}{Z}{h}$
and
$p_i\ge0$
for every
$i<m$.
In the notation of Harangi,
Niu,
and Bai
\cite[author version, Definition~2.8, p.~8]{HarangiNiuBai2023GraphonEntropy},
we have
$\CoverHull{r}{Z}{h}=\operatorname{VP}(\CoverSets{r}{Z}{h})$.
For
$\lambda\in\ProbabilityMeasures(Z)$,
we use the following expression for the \emph{covering information} obtained by the author
\cite[Proposition~8.21]{IshikiCancellation}
\begin{equation}\label{eq:info}
 \Info{r}{Z}{h}{\lambda}=\inf_{v\in\CoverHull{r}{Z}{h}}\int_Z-\log v\dd\lambda.
\end{equation}
Here
$\log$
denotes the natural logarithm,
and we put
$\log 0=-\infty$.
Let
$v$
be an element of
$\CoverHull{r}{Z}{h}$
and write it as a finite convex combination
$v=\sum_{i<m}p_i\ind_{U_i}$
as above.
For every
$z\in Z$
we have
\[
 \MapValue{v}{z}=\sum_{i<m}p_i\MapValue{\ind_{U_i}}{z}
               =\sum_{i<m,\,z\in U_i}p_i.
\]
Thus if we choose the index
$i$
with probability
$p_i$,
then
$\MapValue{v}{z}$
is the probability that the chosen open set contains
$z$.

\begin{theorem}[The author {\cite[Corollary~8.16]{IshikiCancellation}}]\label{cit:usc}
Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space and let
$r>0$.
Then
$\lambda\mapsto\Info{r}{Z}{h}{\lambda}$
is upper semicontinuous on
$\ProbabilityMeasures(Z)$.
\end{theorem}

\begin{theorem}[The author {\cite[Corollary~9.3 and Proposition~9.4]{IshikiCancellation}}]\label{cit:cover}
Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space.
Let
$\{u_n\}_{n\in\Nzero}$
be a sequence of positive numbers tending to zero and let
$\{\beta_n\}_{n\in\Nzero}$
be a sequence of positive numbers.
If the series
$\sum_{n\in\Nzero}\beta_n\Info{u_n}{Z}{h}{\lambda}$
converges uniformly on
$\ProbabilityMeasures(Z)$
to a finite-valued function,
then there exists a unique probability measure maximizing this function,
and it has full support.
\end{theorem}

Fix a sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfying condition~\eqref{cond:radii} of Section~\ref{sec:homeo}.
Thus for every
$n\in\Nzero$
we have
\[
 \TestRadius{n}\in L,\qquad 0<\TestRadius{n+1}<\TestRadius{n},\qquad
 \lim_{j\to\infty}\TestRadius{j}=0.
\]
We use the same sequence when comparing measures on two spaces.

\begin{proposition}\label{prop:choose}
Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space and let
$\{\TestRadius{n}\}_{n\in\Nzero}$
be a strictly decreasing sequence of positive numbers tending to zero.
For each
$n\in\Nzero$,
put
\[
 \InfoMaximum{h}{n}=\max_{\lambda\in\ProbabilityMeasures(Z)}\Info{\TestRadius{n}}{Z}{h}{\lambda},\qquad
 \InfoWeight{h}{n}=\frac{2^{-n-1}}{1+\InfoMaximum{h}{n+1}}.
\]
Then for every
$n\in\Nzero$
the maximum
$\InfoMaximum{h}{n}$
exists and is finite.
For each
$\lambda\in\ProbabilityMeasures(Z)$,
put
\[
 \CoverFunctional{h}(\lambda)=\sum_{n\in\Nzero}\InfoWeight{h}{n}\Info{\TestRadius{n}}{Z}{h}{\lambda}.
\]
The series on the right converges uniformly on
$\ProbabilityMeasures(Z)$.
Moreover,
the equality
\[
 \CoverFunctional{h}(\CoverMaxMeasure{h})
 =\max_{\lambda\in\ProbabilityMeasures(Z)}\CoverFunctional{h}(\lambda)
\]
holds for a unique
$\CoverMaxMeasure{h}\in\ProbabilityMeasures(Z)$,
and this measure has full support.
\end{proposition}
\begin{proof}
Take
$r>0$
and
$\lambda\in\ProbabilityMeasures(Z)$.
Since
$Z$
is nonempty and compact,
there exist a positive integer
$m$
and a family
$\{U_i\}_{i<m}$
of open balls of radius
$r/3$
such that
$Z=\bigcup_{i<m}U_i$.
Since
$\MetricDiameter{U_i}{h}\le 2r/3<r$
for each
$i<m$,
the function
$v=m^{-1}\sum_{i<m}\ind_{U_i}$
belongs to
$\CoverHull{r}{Z}{h}$.
Each
$z\in Z$
belongs to at least one
$U_i$,
so that
$\MapValue{v}{z}\ge 1/m$.
Every element of
$\CoverHull{r}{Z}{h}$
takes values at most
$1$.
Hence by \eqref{eq:info} we have
\[
 0\le\Info{r}{Z}{h}{\lambda}\le\int_Z-\log v\dd\lambda\le\log m.
\]
For every
$n\in\Nzero$,
upper semicontinuity (Theorem~\ref{cit:usc}) and compactness (Theorem~\ref{cit:prob-compact}) imply that the finite maximum
$\InfoMaximum{h}{n}$
is attained.

For each
$n\in\Nzero$
we have
$\CoverHull{\TestRadius{n+1}}{Z}{h}\subseteq\CoverHull{\TestRadius{n}}{Z}{h}$.
Thus by \eqref{eq:info},
for every
$\lambda\in\ProbabilityMeasures(Z)$
we have
\[
 \Info{\TestRadius{n}}{Z}{h}{\lambda}
 \le \Info{\TestRadius{n+1}}{Z}{h}{\lambda}.
\]
Taking the maximum over
$\lambda$,
we obtain
$\InfoMaximum{h}{n}\le \InfoMaximum{h}{n+1}$.
Hence for every
$\lambda\in\ProbabilityMeasures(Z)$
and every
$n\in\Nzero$
we have
\[
 0\le \InfoWeight{h}{n}\Info{\TestRadius{n}}{Z}{h}{\lambda}
    \le \InfoWeight{h}{n}\InfoMaximum{h}{n+1}\le 2^{-n-1},
\]
so the series converges uniformly.
Since
$\TestRadius{n}\to0$
and
$\InfoWeight{h}{n}>0$,
we can apply Theorem~\ref{cit:cover} with
$u_n=\TestRadius{n}$
and
$\beta_n=\InfoWeight{h}{n}$.
\end{proof}

In Section~\ref{sec:exchange} we take the joint law of two restriction maps on the hyperspace with the empty set adjoined.
This law is a measure on a maximum product.
To compare the covering information on these spaces,
we first prove an equality for a single radius.

\begin{lemma}\label{lem:one-radius}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces and let
$r>0$.
Let
$T\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{e}$
be a homeomorphism.
Assume that for all
$x,z\in X$
we have
\[
 d(x,z)<r\iff e(\MapValue{T}{x},\MapValue{T}{z})<r.
\]
Then for every
$\lambda\in\ProbabilityMeasures(X)$
we have
\begin{equation}\label{eq:one-radius}
 \Info{r}{Y}{e}{T\Pushforward\lambda}=\Info{r}{X}{d}{\lambda}.
\end{equation}
\end{lemma}
\begin{proof}
If
$U\in\CoverSets{r}{X}{d}$,
then
$\MetricDiameter{\cl_X U}{d}=\MetricDiameter{U}{d}<r$.
Thus any two points of
$\DirectImage{T}(\cl_X U)$
are at distance less than
$r$,
and compactness implies
$\MetricDiameter{\DirectImage{T}(\cl_X U)}{e}<r$.
Since
$\DirectImage{T}(U)$
is open,
we have
$\DirectImage{T}(U)\in\CoverSets{r}{Y}{e}$.
Applying the same argument to the inverse map,
we obtain
\[
 \{\DirectImage{T}(U)\mid U\in\CoverSets{r}{X}{d}\}=\CoverSets{r}{Y}{e}.
\]
Since
$\ind_U\circ T^{-1}=\ind_{\DirectImage{T}(U)}$,
it follows that
\[
 \{v\circ T^{-1}\mid v\in\CoverHull{r}{X}{d}\}=\CoverHull{r}{Y}{e}.
\]
For every
$v\in\CoverHull{r}{X}{d}$
and every
$\lambda\in\ProbabilityMeasures(X)$
we have
\[
 \int_Y-\log(v\circ T^{-1})\dd(T\Pushforward\lambda)=\int_X-\log v\dd\lambda.
\]
Taking the infimum over
$v\in\CoverHull{r}{X}{d}$
on both sides and using \eqref{eq:info},
we obtain \eqref{eq:one-radius}.
\end{proof}

\begin{proposition}\label{prop:prob}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces and let
$\{\TestRadius{n}\}_{n\in\Nzero}$
be a strictly decreasing sequence of positive numbers tending to zero.
Using this sequence on both spaces,
take the maximizing measures
$\CoverMaxMeasure{d},\CoverMaxMeasure{e}$
of Proposition~\ref{prop:choose}.
Let
$T\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{e}$
be a homeomorphism.
Assume that for every
$n\in\Nzero$
and all
$x,z\in X$
we have
\[
           d(x,z)<\TestRadius{n}\iff e(\MapValue{T}{x},\MapValue{T}{z})<\TestRadius{n}.
\]
Then
$T\Pushforward\CoverMaxMeasure{d}=\CoverMaxMeasure{e}$.
\end{proposition}
\begin{proof}
The pushforward map
$T\Pushforward\colon\ProbabilityMeasures(X)\to\ProbabilityMeasures(Y)$
is a bijection with inverse
$(T^{-1})\Pushforward$.
For each
$n\in\Nzero$,
set
$r=\TestRadius{n}$
in \eqref{eq:one-radius} of Lemma~\ref{lem:one-radius} and take the maximum over
$\lambda\in\ProbabilityMeasures(X)$
on both sides.
We obtain
$\InfoMaximum{d}{n}=\InfoMaximum{e}{n}$
and hence
$\InfoWeight{d}{n}=\InfoWeight{e}{n}$.
Thus for every
$\lambda\in\ProbabilityMeasures(X)$
we have
\[
  \CoverFunctional{e}(T\Pushforward\lambda)=\CoverFunctional{d}(\lambda).
\]
Since
$T\Pushforward$
is surjective,
we have
\[
 \CoverFunctional{e}(T\Pushforward\CoverMaxMeasure{d})
  =\max_{\lambda\in\ProbabilityMeasures(X)}\CoverFunctional{d}(\lambda)
  =\max_{\eta\in\ProbabilityMeasures(Y)}\CoverFunctional{e}(\eta).
\]
Uniqueness in Proposition~\ref{prop:choose} implies
$T\Pushforward\CoverMaxMeasure{d}=\CoverMaxMeasure{e}$.
\end{proof}

\subsection{Application to the hyperspace with the empty set adjoined}\label{sub:empty}
In Section~\ref{sec:exchange} we put
$\MaxRadius=\max L$
and use three types of conditions.
We compare the distance between the values of two coordinates with a prescribed upper bound
$r\in(0,\MaxRadius]$
using a strict inequality.
We also test whether a coordinate is contained in a prescribed open set or equals the empty set (see \eqref{eq:obs}--\eqref{eq:obs-empty}).
The tuple whose coordinates are all empty satisfies any collection of these conditions.
Thus we adjoin the empty set to the hyperspace and choose a probability measure assigning positive mass to the empty set.
The joint probability in \eqref{eq:contain-prob} is then always positive,
so that we can form the finite product in \eqref{eq:intersection-product} containing reciprocals of such probabilities (Lemma~\ref{lem:positive}).

From here through Section~\ref{sec:growth},
we impose conditions~\eqref{cond:below} and \eqref{cond:radii},
assume that
$L$
has a largest element,
and put
$\MaxRadius=\max L$.
In particular,
for every
$n\in\Nzero$
we have
$0<\TestRadius{n}\le \MaxRadius$.

For
$U\subseteq Z$,
put
$\KK(U)=\CompactHyperspace(U)\cup\{\EmptySet\}$.
On
$\KK(Z)$
we define a metric
$\ExtendedHausdorff{h}$
by setting,
for all
$A,B\in\CompactHyperspace(Z)$,
\[
 \begin{aligned}
 \ExtendedHausdorff{h}(A,B)&=\HausdorffDistance{h}(A,B),\qquad
 \ExtendedHausdorff{h}(\EmptySet,\EmptySet)=0,\\
 \ExtendedHausdorff{h}(A,\EmptySet)&=\ExtendedHausdorff{h}(\EmptySet,A)=1+\MaxRadius+\MetricDiameter{Z}{h}.
 \end{aligned}
\]
On subsets of
$\KK(Z)$
we use the restriction of
$\ExtendedHausdorff{h}$.

From a Borel probability measure
$\mu$
on
$\MetricSpace{Z}{h}$,
Charatonik and Insall
\cite[Definition~2.1 and Theorem~3.1]{CharatonikInsall2016}
constructed a measure
$\eta$
on
$\CompactHyperspace(Z)$
such that for every
$C\in\CompactHyperspace(Z)$
we have
$\eta(\CompactHyperspace(C))=2^{\mu(C)}-1$.
Here,
before constructing an isometry between
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$,
we need to select probability measures such that the extension of any
$J\in\Js(L)$
takes one to the other.
We therefore apply Proposition~\ref{prop:choose} to the hyperspace
$\MetricSpace{\KK(Z)}{\ExtendedHausdorff{h}}$
with the empty set adjoined.

\begin{proposition}\label{prop:lift}
Let
$L\subseteq(0,\infty)$
be countable and assume that this set and the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy conditions~\eqref{cond:below} and \eqref{cond:radii}.
Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space.
If
$L$
has a largest element
$\MaxRadius$,
then
$\MetricSpace{\KK(Z)}{\ExtendedHausdorff{h}}$
is compact and
$\CoverFunctional{\ExtendedHausdorff{h}}$
has a unique maximizing measure
$\HypLaw{Z}=\CoverMaxMeasure{\ExtendedHausdorff{h}}$.
This measure has full support.
In particular,
$\HypLaw{Z}(\{\EmptySet\})>0$.
\end{proposition}
\begin{proof}
For
$A,B\in\CompactHyperspace(Z)$
we have
$\HausdorffDistance{h}(A,B)\le\MetricDiameter{Z}{h}$,
so the triangle inequality also holds for any triple containing
$\EmptySet$.
By Theorem~\ref{cit:hyp} the space
$\CompactHyperspace(Z)$
is compact.
Adjoining the isolated point
$\EmptySet$
to it,
we obtain the compact metric space
$\KK(Z)$.
Proposition~\ref{prop:choose} yields the existence and uniqueness of the maximizing measure
$\HypLaw{Z}$
and shows that it has full support.
Since
$\{\EmptySet\}$
is open,
we have
$\HypLaw{Z}(\{\EmptySet\})>0$.
\end{proof}

\begin{proposition}\label{prop:extended-law}
Fix
$L$
and the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
of Proposition~\ref{prop:lift} and put
$\MaxRadius=\max L$.
For nonempty compact metric spaces
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$,
use this sequence to choose the measures
$\HypLaw{X},\HypLaw{Y}$
of Proposition~\ref{prop:lift}.
Let
$J\in\Js(L)$.
Define a map
$\ExtendedMap{J}\colon\KK(X)\to\KK(Y)$
by setting,
for every
$A\in\KK(X)$,
\[
 \MapValue{\ExtendedMap{J}}{A}=
 \begin{cases}
   \MapValue{J}{A} & (A\in\CompactHyperspace(X)),\\
   \EmptySet & (A=\EmptySet)
 \end{cases}.
\]
Then
$\ExtendedMap{J}$
is a homeomorphism,
and for all
$A,B\in\KK(X)$
and every
$r\in L$
we have
\begin{equation}\label{eq:extended-tests}
 \ExtendedHausdorff{d}(A,B)<r\iff\ExtendedHausdorff{e}(\MapValue{\ExtendedMap{J}}{A},\MapValue{\ExtendedMap{J}}{B})<r.
\end{equation}
Moreover,
\[
              \ExtendedMap{J}\Pushforward\HypLaw{X}=\HypLaw{Y}.
\]
\end{proposition}
\begin{proof}
The extension
$\ExtendedMap{J}$
is a homeomorphism since it extends a homeomorphism by fixing the point
$\EmptySet$,
which is isolated on both sides.
On both sides the distance from the empty set to any nonempty set is greater than
$\MaxRadius$.
Thus \eqref{eq:extended-tests} holds when one or both of
$A,B$
are empty.
When both are nonempty,
this is \eqref{eq:tests}.
In particular,
the equivalence holds for
$r=\TestRadius{n}$,
and Proposition~\ref{prop:prob} implies
$\ExtendedMap{J}\Pushforward\HypLaw{X}=\HypLaw{Y}$.
\end{proof}
\section{Independence and the probability of avoiding a union of open sets}\label{sec:exchange}
Let
$m$
be a positive integer.
For the measure
$\HypLaw{Z}$
of Subsection~\ref{sub:empty},
equip
$\KK(Z)^m$
with the product probability measure
$\PP{Z}{m}=\HypLaw{Z}^{\otimes m}$.
Define the projection
$\Coord{Z}{0}\colon\KK(Z)^m\to\KK(Z)$
onto the zeroth coordinate by
$\MapValue{\Coord{Z}{0}}{A_0,\ldots,A_{m-1}}=A_0$.
In this section,
let
$q\in\Nzero$
and for each
$j<q$
take an event
$\JointEvent{Z,j}$
of one of the forms \eqref{eq:obs}--\eqref{eq:obs-empty}.
Put
$E=\bigcap_{j<q}\JointEvent{Z,j}$.
If
$q=0$,
put
$E=\KK(Z)^m$.
We express the probability that
$E$
occurs and the zeroth coordinate misses a union
$G$
of open sets,
namely,
\[
 \PP{Z}{m}\bigl(E\cap\{\Coord{Z}{0}\cap G=\EmptySet\}\bigr),
\]
in terms of the joint probabilities of
$E$
and containment conditions on the zeroth coordinate (Proposition~\ref{prop:ratio}).
In Proposition~\ref{prop:outside},
for any
$J\in\Js(L)$
and
$x\in X\setminus\PairImage{X}(J,\MaxRadius)$,
we use this identity to choose
$T\in\Js(L)$
such that
$\SingletonImage{T}{x}\cap\PairImage{Y}(J,\MaxRadius)=\EmptySet$.

Let
$J\in\Js(L)$,
$U\subseteq X$,
and
$V\subseteq Y$.
If
$\DirectImage{J}(\CompactHyperspace(U))=\CompactHyperspace(V)$,
then for every
$A\in\CompactHyperspace(X)$
the conditions
$A\subseteq U$
and
$\MapValue{J}{A}\subseteq V$
are equivalent.
However,
as in Example~\ref{ex:two},
even if
$A$
meets
$U$,
the set
$\MapValue{J}{A}$
may miss
$V$.
We first work in one space
$\MetricSpace{Z}{h}$
and consider restrictions to a subset
$S$
of
$Z$
and to its complement.
If every point in one part is at distance at least
$\MaxRadius$
from every point in the other,
the restrictions are independent.
Using independence,
we factor a joint probability involving a containment condition into probabilities concerning the two restrictions.
We then repeatedly take open
$\MaxRadius$-neighborhoods to cover the union by sets satisfying this separation condition.
We combine the joint probabilities so that the factors for each restriction cancel between the numerator and the denominator.
This yields the joint probability with the condition of avoiding the union.

\subsection{Independence of restrictions to clopen sets}
As in Subsection~\ref{sub:empty},
put
$\MaxRadius=\max L$.
Assume that every point of
$S\subseteq Z$
is at distance at least
$\MaxRadius$
from every point of its complement.
We study the pushforward of
$\HypLaw{Z}$
under the map
$\TraceMap{S,Z\setminus S}$
defined in Lemma~\ref{lem:trace}.
By the following theorem,
replacing a probability measure on a maximum product by the product of its marginals cannot decrease the covering information.
We deduce independence of the two restrictions from this fact and the uniqueness of
$\HypLaw{Z}$
as a maximizing measure (Proposition~\ref{prop:independence}).

\begin{theorem}[The author {\cite[Propositions~8.24 and~8.25, p.~67]{IshikiCancellation}}]\label{cit:entropy-product}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces and let
$\TraceJoint\in\ProbabilityMeasures(X\times Y)$.
Write the two marginals as
$\TraceLaw{X}=(\Projection_X)\Pushforward\TraceJoint$
and
$\TraceLaw{Y}=(\Projection_Y)\Pushforward\TraceJoint$.
Then for every
$r>0$
the covering information of the maximum product
$\MetricSpace{X\times Y}{d\boxt e}$
satisfies
\[
 \begin{aligned}
  \Info{r}{X\times Y}{d\boxt e}{\TraceJoint}
     &\le \Info{r}{X}{d}{\TraceLaw{X}}+\Info{r}{Y}{e}{\TraceLaw{Y}}\\
     &=\Info{r}{X\times Y}{d\boxt e}{\TraceLaw{X}\otimes\TraceLaw{Y}}.
 \end{aligned}
\]
\end{theorem}

Let
$S\subseteq Z$
and
$T=Z\setminus S$.
We have
$\setopen{S}{\MaxRadius}{h}=S$
if and only if for all
$z\in S$
and
$w\in T$
we have
$h(z,w)\ge\MaxRadius$.
In this case
$\setopen{T}{\MaxRadius}{h}=T$
also holds.
Thus both
$S,T$
are clopen.

For such
$S,T$,
take
$R\in\{S,T\}$.
On
$\KK(R)$
define the metric
$\TraceMetric{R}$
by setting,
for all
$C,D\in\KK(R)$,
\[
 \TraceMetric{R}(C,D)=\ExtendedHausdorff{h}(C,D).
\]
Define the map
$\TraceMap{R}$
by
\[
 \TraceMap{R}\colon\KK(Z)\to\KK(R),\quad A\mapsto A\cap R.
\]
Since
$R$
is closed,
for each
$A\in\KK(Z)$
the set
$A\cap R$
is compact.
We call
$\TraceMap{R}$
the \emph{restriction map} to
$R$,
allowing the intersection to be empty.
In particular,
$\KK(\EmptySet)=\{\EmptySet\}$.

\begin{lemma}\label{lem:trace}
Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space and put
$\MaxRadius=\max L$.
Let
$S\subseteq Z$
satisfy
$\setopen{S}{\MaxRadius}{h}=S$
and put
$T=Z\setminus S$.
For
$R=S,T$,
put
$\TraceMetric{R}(C,D)=\ExtendedHausdorff{h}(C,D)$
for all
$C,D\in\KK(R)$.
Define the map
$\TraceMap{S,T}$
by
\[
 \TraceMap{S,T}\colon\MetricSpace{\KK(Z)}{\ExtendedHausdorff{h}}
 \to\MetricSpace{\TraceProduct{S}{T}}{\TraceMetric{S}\boxt\TraceMetric{T}},
 \qquad A\mapsto (A\cap S,A\cap T).
\]
Then
$\TraceMap{S,T}$
is a homeomorphism,
and for all
$A,B\in\KK(Z)$
and every
$r\in(0,\MaxRadius]$
we have
\begin{equation}\label{eq:restrict-tests}
 \ExtendedHausdorff{h}(A,B)<r\iff
 \begin{cases}
  \TraceMetric{S}(A\cap S,B\cap S)<r,\\
  \TraceMetric{T}(A\cap T,B\cap T)<r
 \end{cases}.
\end{equation}
\end{lemma}
\begin{proof}
Since
$S\cap T=\EmptySet$
and
$S\cup T=Z$,
the map
$\TraceMap{S,T}$
is bijective and its inverse satisfies,
for all
$(C,D)\in\TraceProduct{S}{T}$,
\[
 \MapValue{\TraceMap{S,T}^{-1}}{C,D}=C\cup D.
\]
If
$A,B$
are both nonempty,
then by \eqref{eq:reach} the left-hand side of \eqref{eq:restrict-tests} is equivalent to
\[
 A\subseteq\setopen{B}{r}{h},\qquad B\subseteq\setopen{A}{r}{h}.
\]
The distance between the empty set and any nonempty set exceeds
$\MaxRadius$,
and
$\setopen{\EmptySet}{r}{h}=\EmptySet$.
Thus this equivalence also holds if one or both of
$A,B$
are empty.

For
$R=S,T$,
every point of
$R$
is at distance at least
$\MaxRadius$
from every point of
$Z\setminus R$.
Since
$0<r\le\MaxRadius$,
we have
\[
 R\cap\setopen{B}{r}{h}=\setopen{B\cap R}{r}{h}.
\]
The same equality holds for
$A$.
Thus the two inclusions above are equivalent to the following pair of inclusions for both choices
$R=S,T$
\[
 A\cap R\subseteq\setopen{B\cap R}{r}{h},\qquad
 B\cap R\subseteq\setopen{A\cap R}{r}{h}.
\]
Applying the preceding equivalence to
$A\cap R$
and
$B\cap R$,
we obtain \eqref{eq:restrict-tests}.
Its right-hand side is equivalent to
\[
 (\TraceMetric{S}\boxt\TraceMetric{T})(\MapValue{\TraceMap{S,T}}{A},\MapValue{\TraceMap{S,T}}{B})<r.
\]
Thus the bijection
$\TraceMap{S,T}$
takes each open ball of radius
$0<r\le\MaxRadius$
onto the open ball of the same radius centered at the image of its center.
Since these balls form a base in each space,
$\TraceMap{S,T}$
is a homeomorphism.
\end{proof}

When each of
$A,B\in\CompactHyperspace(Z)$
meets both
$S,T$,
the equivalence \eqref{eq:restrict-tests} corresponds to Bandt's product lemma
\cite[Section~2, Product lemma, p.~176]{Bandt1986}.
By that lemma,
if the distance between
$S$
and
$T$
is at least
$\MaxRadius$
and
$\HausdorffDistance{h}(A,B)<\MaxRadius$,
then
\[
 \HausdorffDistance{h}(A,B)
 =\max\{\HausdorffDistance{h}(A\cap S,B\cap S),
          \HausdorffDistance{h}(A\cap T,B\cap T)\}.
\]

\begin{proposition}\label{prop:independence}
In the notation of Proposition~\ref{prop:lift},
let
$\MaxRadius=\max L$
and let
$\HypLaw{Z}$
be the maximizing measure on
$\MetricSpace{\KK(Z)}{\ExtendedHausdorff{h}}$.
Let
$S\subseteq Z$
and
$T=Z\setminus S$.
If
$\setopen{S}{\MaxRadius}{h}=S$,
then on the probability space
$\KK(Z)$
with its Borel
$\sigma$-algebra and probability measure
$\HypLaw{Z}$,
the restriction maps
$\TraceMap{S}\colon\KK(Z)\to\KK(S)$
and
$\TraceMap{T}\colon\KK(Z)\to\KK(T)$
are independent.
Namely,
\[
 (\TraceMap{S,T})\Pushforward\HypLaw{Z}
 =\bigl((\TraceMap{S})\Pushforward\HypLaw{Z}\bigr)
  \otimes\bigl((\TraceMap{T})\Pushforward\HypLaw{Z}\bigr).
\]
\end{proposition}
\begin{proof}
For
$R=S,T$,
define the coordinate projections
$\Projection_{\KK(R)}\colon\TraceProduct{S}{T}\to\KK(R)$
by setting,
for all
$(C,D)\in\TraceProduct{S}{T}$,
\[
 \MapValue{\Projection_{\KK(S)}}{C,D}=C,\qquad
 \MapValue{\Projection_{\KK(T)}}{C,D}=D.
\]
Since
$\TraceMap{R}=\Projection_{\KK(R)}\circ\TraceMap{S,T}$,
Lemma~\ref{lem:trace} implies that
$\TraceMap{R}$
is continuous.
Since
$R$
is closed,
it follows from \eqref{eq:marktop} and the fact that
$\EmptySet$
is isolated that
$\KK(R)$
is closed in
$\KK(Z)$.
Thus
$\MetricSpace{\KK(R)}{\TraceMetric{R}}$
is a nonempty compact metric space containing
$\EmptySet$.
Let
$0<r\le\MaxRadius$.
In view of \eqref{eq:restrict-tests} we can apply Lemma~\ref{lem:one-radius} to
$\TraceMap{S,T}$
to obtain,
for every
$q\in\ProbabilityMeasures(\KK(Z))$,
\begin{equation}\label{eq:transfer-info}
 \Info{r}{\KK(Z)}{\ExtendedHausdorff{h}}{q}
 =\Info{r}{\TraceProduct{S}{T}}{\TraceMetric{S}\boxt\TraceMetric{T}}{(\TraceMap{S,T})\Pushforward q}.
\end{equation}

Put
$\TraceJoint=(\TraceMap{S,T})\Pushforward\HypLaw{Z}$.
For each
$R\in\{S,T\}$,
the marginal on
$\KK(R)$
is
$\TraceLaw{R}=(\TraceMap{R})\Pushforward\HypLaw{Z}$.
Put
\[
 \TraceIndependent=\TraceLaw{S}\otimes\TraceLaw{T},\qquad
 \TrialHypLaw{Z}=(\TraceMap{S,T}^{-1})\Pushforward\TraceIndependent.
\]
Applying \eqref{eq:transfer-info} to
$\HypLaw{Z}$
and
$\TrialHypLaw{Z}$
and Theorem~\ref{cit:entropy-product} to
$\TraceJoint$,
we obtain
\[
 \begin{aligned}
 \Info{r}{\KK(Z)}{\ExtendedHausdorff{h}}{\HypLaw{Z}}
 &=\Info{r}{\TraceProduct{S}{T}}{\TraceMetric{S}\boxt\TraceMetric{T}}{\TraceJoint}\\
 &\le\Info{r}{\TraceProduct{S}{T}}{\TraceMetric{S}\boxt\TraceMetric{T}}{\TraceIndependent}\\
 &=\Info{r}{\KK(Z)}{\ExtendedHausdorff{h}}{\TrialHypLaw{Z}}.
 \end{aligned}
\]
For every
$n\in\Nzero$
we have
$0<\TestRadius{n}\le\MaxRadius$.
Since
$\TrialHypLaw{Z}$
does not depend on the radius
$r$,
we can set
$r=\TestRadius{n}$,
multiply both sides by
$\InfoWeight{\ExtendedHausdorff{h}}{n}$,
and sum to obtain
\[
 \CoverFunctional{\ExtendedHausdorff{h}}(\HypLaw{Z})
 \le\CoverFunctional{\ExtendedHausdorff{h}}(\TrialHypLaw{Z}).
\]
Since
$\HypLaw{Z}$
maximizes
$\CoverFunctional{\ExtendedHausdorff{h}}$,
equality holds.
By uniqueness in Proposition~\ref{prop:lift} we have
$\HypLaw{Z}=\TrialHypLaw{Z}$.
Taking the pushforwards under
$\TraceMap{S,T}$
on both sides,
we obtain
$\TraceJoint=(\TraceMap{S,T})\Pushforward\TrialHypLaw{Z}=\TraceLaw{S}\otimes\TraceLaw{T}$.
\end{proof}

\subsection{Product formulas for joint probabilities with containment conditions}
For an open set
$O\subseteq Z$,
we write the joint probability that the zeroth coordinate is contained in
$O$
and that
$E$
occurs as
\[
 \JointContainment{E}(O)=\PP{Z}{m}\bigl(E\cap\{\Coord{Z}{0}\subseteq O\}\bigr).
\]
Under the hypotheses of Proposition~\ref{prop:independence},
we express
$\JointContainment{E}(O)$
as a product of probabilities involving the restrictions to
$S$
and its complement.
We then compute the ratio of this probability to the joint probability obtained by removing
$S$
from
$O$
(Lemma~\ref{lem:split}).

Fix a positive integer
$m$.
On
$\KK(Z)^m$
define the metric
$\ExtendedHausdorff{h}^{\boxt m}$
by setting,
for all
$(A_i)_{i<m},(B_i)_{i<m}\in\KK(Z)^m$,
\[
  \ExtendedHausdorff{h}^{\boxt m}((A_i)_{i<m},(B_i)_{i<m})
   =\max_{i<m}\ExtendedHausdorff{h}(A_i,B_i).
\]
Equip this maximum product with its Borel
$\sigma$-algebra and the product probability measure
$\PP{Z}{m}=\HypLaw{Z}^{\otimes m}$.
For each
$i<m$,
define the projection
$\Coord{Z}{i}$
onto the
$i$-th coordinate by
\[
 \Coord{Z}{i}\colon\KK(Z)^m\to\KK(Z),\qquad (B_0,\ldots,B_{m-1})\mapsto B_i.
\]
Each
$\Coord{Z}{i}$
is continuous.
Since the map
$(\Coord{Z}{0},\ldots,\Coord{Z}{m-1})$
is the identity,
we have
\[
 (\Coord{Z}{0},\ldots,\Coord{Z}{m-1})\Pushforward\PP{Z}{m}
    =\HypLaw{Z}^{\otimes m}.
\]
Thus the coordinate projections are independent random variables and for every
$i<m$
we have
$(\Coord{Z}{i})\Pushforward\PP{Z}{m}=\HypLaw{Z}$.

The events concerning distances,
containment,
and the empty set used in this section are,
respectively,
\begin{align}
 \{\ExtendedHausdorff{h}(\Coord{Z}{i_0},\Coord{Z}{i_1})<r\}
 &=\{(A_j)_{j<m}\in\KK(Z)^m\mid\ExtendedHausdorff{h}(A_{i_0},A_{i_1})<r\},\label{eq:obs}\\
 \{\Coord{Z}{i}\subseteq D\}
 &=\{(A_j)_{j<m}\in\KK(Z)^m\mid A_i\subseteq D\},\label{eq:obs-contain}\\
 \{\Coord{Z}{i}=\EmptySet\}
 &=\{(A_j)_{j<m}\in\KK(Z)^m\mid A_i=\EmptySet\}.\label{eq:obs-empty}
\end{align}
In \eqref{eq:obs} we take
$i_0,i_1<m$
and
$0<r\le\MaxRadius$,
in \eqref{eq:obs-contain} we take
$i<m$
and an open set
$D\subseteq Z$,
and in \eqref{eq:obs-empty} we take
$i<m$.
Let
$q\in\Nzero$.
For each
$j<q$,
choose an event
$\JointEvent{Z,j}$
of one of these forms.
The event that all the conditions hold simultaneously is
\[
 E=\bigcap_{j<q}\JointEvent{Z,j}.
\]
If
$q=0$,
put
$E=\KK(Z)^m$.
We verify measurability of these events in the proof of Lemma~\ref{lem:positive}.

For an open set
$O\subseteq Z$,
we call
\[
 \PP{Z}{m}(\Coord{Z}{0}\subseteq O),\qquad
 \PP{Z}{m}(\Coord{Z}{0}\cap O=\EmptySet)
\]
the \emph{containment probability} of
$\Coord{Z}{0}$
in
$O$
and the \emph{avoidance probability} for
$O$,
respectively (Molchanov
\cite[Definition~1.1.56 and the discussion following it, pp.~31--32]{Molchanov2017}).
The avoidance condition is equivalent to
$\Coord{Z}{0}\in\KK(Z\setminus O)$.
We consider the joint probability of each of these two conditions with the event
$E$.

For two events
$B,C\subseteq\KK(Z)^m$,
write
$\PP{Z}{m}(B,C)=\PP{Z}{m}(B\cap C)$.
In this notation,
for each open set
$O\subseteq Z$
the joint probability defined at the beginning of this subsection is
\begin{equation}\label{eq:contain-prob}
 \JointContainment{E}(O)=\PP{Z}{m}(E,\ \Coord{Z}{0}\subseteq O).
\end{equation}

\begin{lemma}\label{lem:positive}
Let
$m$
be a positive integer.
For the measure
$\HypLaw{Z}$
of Proposition~\ref{prop:lift},
put
$\PP{Z}{m}=\HypLaw{Z}^{\otimes m}$.
Let
$E\subseteq\KK(Z)^m$
be a finite intersection of events of the forms \eqref{eq:obs}--\eqref{eq:obs-empty}.
Then for every open set
$O\subseteq Z$
the quantity
$\JointContainment{E}(O)$
in \eqref{eq:contain-prob} is well defined and positive.
\end{lemma}
\begin{proof}
First,
the condition in \eqref{eq:obs} defines an open set by continuity of the two coordinate projections and the distance function.
For an open set
$D\subseteq Z$,
we show that
$\KK(D)$
is open in
$\KK(Z)$.
The point
$\EmptySet$
is isolated in
$\KK(Z)$.
If
$A\in\CompactHyperspace(D)$,
then compactness of
$A$
implies that there exists
$0<s\le\MaxRadius$
such that
$\setopen{A}{s}{h}\subseteq D$.
By \eqref{eq:reach} we have
\[
 \ExtendedHypBall{A}{s}{h}\subseteq\KK(D).
\]
For every
$i<m$
we have
\[
 \{\Coord{Z}{i}\subseteq D\}=\InverseImage{\Coord{Z}{i}}(\KK(D)),\qquad
 \{\Coord{Z}{i}=\EmptySet\}=\InverseImage{\Coord{Z}{i}}(\{\EmptySet\}).
\]
Thus the conditions in \eqref{eq:obs-contain} and \eqref{eq:obs-empty} also define open sets.
Hence
$E$
and
$\{\Coord{Z}{0}\subseteq O\}$
are Borel sets.
Moreover,
by \eqref{eq:marktop} the set
$\KK(Z\setminus O)$
is closed,
so
\[
 \{\Coord{Z}{0}\cap O=\EmptySet\}=\InverseImage{\Coord{Z}{0}}(\KK(Z\setminus O))
\]
is also a Borel set.

The tuple with every coordinate empty satisfies all the conditions in \eqref{eq:obs}--\eqref{eq:obs-empty} and the condition
$\Coord{Z}{0}\subseteq O$.
By \eqref{eq:contain-prob} and Proposition~\ref{prop:lift} we have
\[
 \JointContainment{E}(O)\ge\PP{Z}{m}(\Coord{Z}{0}=\cdots=\Coord{Z}{m-1}=\EmptySet)
       =\HypLaw{Z}(\{\EmptySet\})^m>0.
\]
\end{proof}

Take a positive integer
$k$
and open sets
$U_0,\ldots,U_{k-1}\subseteq Z$.
For each
$I\subseteq\{0,\ldots,k-1\}$,
put
\[
 \OpenIntersection{U}{I}=\bigcap_{i\in I}U_i,\qquad \OpenIntersection{U}{\EmptySet}=Z.
\]
Take an open set
$O\subseteq Z$.
For every
$I$
the set
$O\cap\OpenIntersection{U}{I}$
is open,
and thus by Lemma~\ref{lem:positive} we have
$\JointContainment{E}(O\cap\OpenIntersection{U}{I})>0$.
Keeping the sequence of open sets
$U_0,\ldots,U_{k-1}$
fixed,
put
\begin{equation}\label{eq:intersection-product}
 \IntersectionProduct{E}(O)=
 \prod_{I\subseteq\{0,\ldots,k-1\}}
 \JointContainment{E}(O\cap\OpenIntersection{U}{I})^{(-1)^{\Card(I)}}.
\end{equation}
We multiply the terms
$\JointContainment{E}(O\cap\OpenIntersection{U}{I})$
over the indices
$I$
for which
$\Card(I)$
is even and divide by the corresponding product over the indices
$I$
for which
$\Card(I)$
is odd.

\begin{lemma}\label{lem:split}
In the notation and under the hypotheses of Lemma~\ref{lem:positive},
let
$\MaxRadius=\max L$
and take
$S\subseteq Z$.
If
$\setopen{S}{\MaxRadius}{h}=S$,
then for every open set
$O\subseteq Z$
we have
\begin{equation}\label{eq:split}
 \frac{\JointContainment{E}(O)}{\JointContainment{E}(O\setminus S)}
 =\frac{\JointContainment{E}(O\cap S)}{\JointContainment{E}(\EmptySet)}.
\end{equation}
\end{lemma}
\begin{proof}
Put
$T=Z\setminus S$.
Since
$S,T$
are open,
so are
$O\cap S$
and
$O\setminus S$.
For
$R=S,T$,
put
$\TraceLaw{R}=(\TraceMap{R})\Pushforward\HypLaw{Z}$
and define the product map
$\TraceTuple{R}{m}$
by
\[
 \TraceTuple{R}{m}\colon\KK(Z)^m\to\KK(R)^m,\qquad
 (A_a)_{a<m}\mapsto(A_a\cap R)_{a<m}.
\]
Define a map
$\TracePair\colon\KK(Z)^m\to\KK(S)^m\times\KK(T)^m$
by
$\TracePair=(\TraceTuple{S}{m},\TraceTuple{T}{m})$.
Then
\begin{equation}\label{eq:tuple-law}
 \TracePair\Pushforward\PP{Z}{m}
   =\TraceLaw{S}^{\otimes m}\otimes\TraceLaw{T}^{\otimes m}.
\end{equation}
Indeed,
for each
$a<m$
take Borel sets
$\mathscr C_a\subseteq\KK(S)$
and
$\mathscr V_a\subseteq\KK(T)$.
By the definition of the product measure and Proposition~\ref{prop:independence},
we have
\[
 \begin{aligned}
 (\TracePair\Pushforward\PP{Z}{m})
 \left(\left(\prod_{a<m}\mathscr C_a\right)\times
       \left(\prod_{a<m}\mathscr V_a\right)\right)
 &=\prod_{a<m}\HypLaw{Z}\bigl(\InverseImage{\TraceMap{S}}(\mathscr C_a)
                  \cap\InverseImage{\TraceMap{T}}(\mathscr V_a)\bigr)\\
 &=\prod_{a<m}\TraceLaw{S}(\mathscr C_a)
   \prod_{a<m}\TraceLaw{T}(\mathscr V_a).
 \end{aligned}
\]
Since
$\KK(S)$
and
$\KK(T)$
are second countable,
the products of Borel sets of this form generate the Borel
$\sigma$-algebra of
$\KK(S)^m\times\KK(T)^m$.
The family of these products is closed under finite intersections.
Thus uniqueness of probability measures on a generating family closed under finite intersections implies \eqref{eq:tuple-law}.

For
$R=S,T$
and each open set
$C\subseteq R$,
put
\[
 \RestrictedEvent_R(C)=
  \{(A_a)_{a<m}\in E\cap\KK(R)^m\mid A_0\subseteq C\},\qquad
 \TraceProbability{R}(C)=\TraceLaw{R}^{\otimes m}(\RestrictedEvent_R(C)).
\]
The set
$\RestrictedEvent_R(C)$
is the Borel set obtained by imposing the conditions defining
$E$
and the condition
$A_0\subseteq C$
on
$\KK(R)^m$.
For every
$(A_a)_{a<m}\in\KK(Z)^m$,
every open set
$D\subseteq Z$,
and every
$a<m$
we have
\[
 A_a\subseteq D\iff A_a\cap S\subseteq D\cap S\ \text{and}\ A_a\cap T\subseteq D\cap T.
\]
Taking
$D=\EmptySet$,
we see that the condition on the empty set also splits into two conditions.
The radii in \eqref{eq:obs} are at most
$\MaxRadius$,
and
$\TraceMetric{R}$
is the restriction of
$\ExtendedHausdorff{h}$.
We can therefore use \eqref{eq:restrict-tests} for the distance conditions.
Thus
\[
 E\cap\{\Coord{Z}{0}\subseteq O\}
 =\InverseImage{\TracePair}\bigl(\RestrictedEvent_S(O\cap S)\times\RestrictedEvent_T(O\cap T)\bigr).
\]
By \eqref{eq:contain-prob} and \eqref{eq:tuple-law} we obtain
\begin{equation}\label{eq:factor}
 \JointContainment{E}(O)=\TraceProbability{S}(O\cap S)\TraceProbability{T}(O\cap T).
\end{equation}
Replacing
$O$
in \eqref{eq:factor} by
$O\setminus S$,
$O\cap S$,
and
$\EmptySet$,
respectively,
we obtain
\[
 \begin{aligned}
 \JointContainment{E}(O\setminus S)&=\TraceProbability{S}(\EmptySet)\TraceProbability{T}(O\cap T),\\
 \JointContainment{E}(O\cap S)&=\TraceProbability{S}(O\cap S)\TraceProbability{T}(\EmptySet),\\
 \JointContainment{E}(\EmptySet)&=\TraceProbability{S}(\EmptySet)\TraceProbability{T}(\EmptySet).
 \end{aligned}
\]
By Lemma~\ref{lem:positive} these products are positive,
so
\[
 \frac{\JointContainment{E}(O)}{\JointContainment{E}(O\setminus S)}
 =\frac{\TraceProbability{S}(O\cap S)}{\TraceProbability{S}(\EmptySet)}
 =\frac{\JointContainment{E}(O\cap S)}{\JointContainment{E}(\EmptySet)}.
\]
\end{proof}

\subsection{Covers by clopen sets and avoidance probabilities}
Let
$\OpenFamily$
be a family of open subsets of
$Z$
such that for every
$U\in\OpenFamily$
we have
$\setopen{U}{\MaxRadius}{h}\in\OpenFamily$.
Put
$G=\bigcup_{U\in\OpenFamily}U$.
We first cover
$G$
by finitely many members
$S$
of
$\OpenFamily$
satisfying
$\setopen{S}{\MaxRadius}{h}=S$.
We then show that if one of the open sets
$U_0,\ldots,U_{k-1}$
in \eqref{eq:intersection-product} contains
$S$,
then \eqref{eq:split} implies
$\IntersectionProduct{E}(O)=\IntersectionProduct{E}(O\setminus S)$.
We apply this to each member of the cover to compute the joint probability of
$E$
and
$\Coord{Z}{0}\cap G=\EmptySet$.

\begin{lemma}\label{lem:stable-cover}
Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space and let
$\MaxRadius>0$.
Let
$\OpenFamily$
be a family of open subsets of
$Z$
such that for each
$U\in\OpenFamily$
we have
$\setopen{U}{\MaxRadius}{h}\in\OpenFamily$.
Put
$G=\bigcup_{U\in\OpenFamily}U$.
Then there exist
$p\in\Nzero$
and a finite sequence
$\{\CoverPiece{j}\}_{j<p}$
of members of
$\OpenFamily$
such that
$G=\bigcup_{j<p}\CoverPiece{j}$
and for every
$j<p$
we have
\[
 \setopen{\CoverPiece{j}}{\MaxRadius}{h}=\CoverPiece{j}.
\]
\end{lemma}
\begin{proof}
If
$G=\EmptySet$,
take
$p=0$.
Assume that
$G\ne\EmptySet$.
Since for each
$U\in\OpenFamily$
we have
$U\subseteq\setopen{U}{\MaxRadius}{h}$
and
$\setopen{U}{\MaxRadius}{h}\in\OpenFamily$,
we obtain
\[
 \setopen{G}{\MaxRadius}{h}
 =\bigcup_{U\in\OpenFamily}\setopen{U}{\MaxRadius}{h}=G.
\]
Thus
$G$
is clopen and hence compact.

Take
$U\in\OpenFamily$.
Put
$\Enlargement{U}{0}=U$
and for each
$n\in\Nzero$
define
$\Enlargement{U}{n+1}=\setopen{\Enlargement{U}{n}}{\MaxRadius}{h}$
inductively.
Each
$\Enlargement{U}{n}$
belongs to
$\OpenFamily$,
and
$\Enlargement{U}{n}\subseteq\Enlargement{U}{n+1}$.
Thus putting
$\Enlargement{U}{\infty}=\bigcup_{n\in\Nzero}\Enlargement{U}{n}$,
we have
\[
 \setopen{\Enlargement{U}{\infty}}{\MaxRadius}{h}
 =\bigcup_{n\in\Nzero}\Enlargement{U}{n+1}=\Enlargement{U}{\infty}.
\]
Hence
$\Enlargement{U}{\infty}$
is clopen and compact.
Since the increasing open sets
$\Enlargement{U}{n}$
cover
$\Enlargement{U}{\infty}$,
there exists
$n\in\Nzero$
such that
$\Enlargement{U}{\infty}=\Enlargement{U}{n}$.
In particular,
$\Enlargement{U}{\infty}\in\OpenFamily$.
Since
$U\subseteq\Enlargement{U}{\infty}\subseteq G$,
we have
\[
 G=\bigcup_{U\in\OpenFamily}\Enlargement{U}{\infty}.
\]
By compactness of
$G$,
we can choose a finite subcover
$\{\CoverPiece{j}\}_{j<p}$
of this open cover.
\end{proof}

By \eqref{eq:intersection-product},
the product
$\IntersectionProduct{E}(Z)$
is determined by the values
$\JointContainment{E}(\OpenIntersection{U}{I})$
for the finite intersections
$\OpenIntersection{U}{I}$
alone.
In the next proposition we use this product and
$\JointContainment{E}(\EmptySet)$
to compute the joint probability of
$E$
and
$\Coord{Z}{0}\cap G=\EmptySet$.

In Proposition~\ref{prop:outside} we compare the two products as follows.
Let
$J\in\Js(L)$
and
$\PrescribedPairs=\SubspacePairs{J}$.
For a positive integer
$m$,
consider a pair
$(\JointEvent{X},\JointEvent{Y})$
of events as defined in Subsection~\ref{sub:paired-events}.
For distance conditions,
use radii in
$L$.
For containment conditions,
use the open neighborhoods of the two sets in each pair
$(U,V)\in\SubspacePairs{J}$
with the same radius
$\TestRadius{n}$
on both sides.
By Proposition~\ref{prop:extended-law} we have
$(\ProductMap{\ExtendedMap{J}}{m})\Pushforward\PP{X}{m}=\PP{Y}{m}$.
Since
$\ExtendedMap{J}$
is a bijection fixing the empty set,
Proposition~\ref{prop:neighborhood} and \eqref{eq:extended-tests} imply
$\DirectImage{(\ProductMap{\ExtendedMap{J}}{m})}(\JointEvent{X})=\JointEvent{Y}$.
Take a positive integer
$k$
and for each
$i<k$
take a pair
$(U_i,V_i)$
of open sets such that
$\DirectImage{J}(\CompactHyperspace(U_i))=\CompactHyperspace(V_i)$.
For each
$I\subseteq\{0,\ldots,k-1\}$,
put
$\OpenIntersection{U}{I}=\bigcap_{i\in I}U_i$
and
$\OpenIntersection{V}{I}=\bigcap_{i\in I}V_i$,
with
$\OpenIntersection{U}{\EmptySet}=X$
and
$\OpenIntersection{V}{\EmptySet}=Y$.
Adding a containment condition or the condition of being empty on the zeroth coordinate,
we obtain
\[
 \JointContainment{\JointEvent{X}}(\OpenIntersection{U}{I})
 =\JointContainment{\JointEvent{Y}}(\OpenIntersection{V}{I}),\qquad
 \JointContainment{\JointEvent{X}}(\EmptySet)
 =\JointContainment{\JointEvent{Y}}(\EmptySet)
\]
as in \eqref{eq:intersection-law} and \eqref{eq:empty-law}.
Thus,
defining the products in \eqref{eq:intersection-product} with the respective sequences of open sets,
we obtain
$\IntersectionProduct{\JointEvent{X}}(X)=\IntersectionProduct{\JointEvent{Y}}(Y)$.

\begin{proposition}\label{prop:ratio}
Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space.
For
$L$
and the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
of Proposition~\ref{prop:lift},
put
$\MaxRadius=\max L$
and take the maximizing measure
$\HypLaw{Z}$
on
$\KK(Z)$.
Let
$\OpenFamily$
be a family of open subsets of
$Z$
such that for all
$U\in\OpenFamily$
we have
$\setopen{U}{\MaxRadius}{h}\in\OpenFamily$.
Put
$G=\bigcup_{U\in\OpenFamily}U$.
Let
$m,k$
be positive integers and put
$\PP{Z}{m}=\HypLaw{Z}^{\otimes m}$.
Take an event
$E\subseteq\KK(Z)^m$
defined by a finite intersection of conditions of the forms \eqref{eq:obs}--\eqref{eq:obs-empty}.
For each
$i<k$,
take an open set
$U_i\subseteq G$.
Define
$\JointContainment{E},\IntersectionProduct{E}$
by \eqref{eq:contain-prob} and \eqref{eq:intersection-product}.
Assume that for each
$U\in\OpenFamily$
there exists an index
$i<k$
such that
\begin{equation}\label{eq:cover}
 U\subseteq U_i.
\end{equation}
Then
\begin{equation}\label{eq:avoid}
 \PP{Z}{m}(E,\ \Coord{Z}{0}\cap G=\EmptySet)=\JointContainment{E}(\EmptySet)\IntersectionProduct{E}(Z).
\end{equation}
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:stable-cover},
take a finite sequence
$\{\CoverPiece{j}\}_{j<p}$
of members of
$\OpenFamily$
covering
$G$
such that for every
$j<p$
we have
$\setopen{\CoverPiece{j}}{\MaxRadius}{h}=\CoverPiece{j}$.
Every point of
$\CoverPiece{j}$
is at distance at least
$\MaxRadius$
from every point of its complement.
Thus
$\CoverPiece{j}$
is clopen.
Hence
$G$
is also clopen.

Let
$j<p$
and take an open set
$O\subseteq Z$.
Then
$O\setminus\CoverPiece{j}$
is open as well.
Applying \eqref{eq:split} with
$S=\CoverPiece{j}$
to each factor in \eqref{eq:intersection-product},
we obtain
\[
 \begin{aligned}
 \frac{\IntersectionProduct{E}(O)}{\IntersectionProduct{E}(O\setminus\CoverPiece{j})}
 &=\prod_{I\subseteq\{0,\ldots,k-1\}}
 \left(\frac{\JointContainment{E}(O\cap\OpenIntersection{U}{I})}
 {\JointContainment{E}((O\cap\OpenIntersection{U}{I})\setminus\CoverPiece{j})}\right)^{(-1)^{\Card(I)}}\\
 &=\prod_{I\subseteq\{0,\ldots,k-1\}}
 \left(\frac{\JointContainment{E}(O\cap\OpenIntersection{U}{I}\cap\CoverPiece{j})}
 {\JointContainment{E}(\EmptySet)}\right)^{(-1)^{\Card(I)}}.
 \end{aligned}
\]
Since
$\CoverPiece{j}\in\OpenFamily$,
by \eqref{eq:cover} we can choose
$a<k$
such that
$\CoverPiece{j}\subseteq U_a$.
For every
$I\subseteq\{0,\ldots,k-1\}$
with
$a\notin I$
we have
\[
 O\cap\OpenIntersection{U}{I}\cap\CoverPiece{j}
 =O\cap\OpenIntersection{U}{I\cup\{a\}}\cap\CoverPiece{j},\qquad
 \Card(I\cup\{a\})=\Card(I)+1.
\]
Thus the product of the two factors indexed by
$I$
and
$I\cup\{a\}$
equals
$1$.
Since the entire index set splits into such pairs,
we obtain
\[
 \IntersectionProduct{E}(O)=\IntersectionProduct{E}(O\setminus\CoverPiece{j}).
\]

Put
$\RemainderOpen{0}=Z$
and for each
$j<p$
define
$\RemainderOpen{j+1}=\RemainderOpen{j}\setminus\CoverPiece{j}$
inductively.
Keeping the event
$E$
and the product measure
$\PP{Z}{m}$
fixed,
we vary only
$O$
in the containment condition
$\Coord{Z}{0}\subseteq O\cap\OpenIntersection{U}{I}$.
Each
$\RemainderOpen{j}$
is open.
Thus for each
$j<p$
we can substitute
$O=\RemainderOpen{j}$
in the preceding equality to obtain
\[
 \IntersectionProduct{E}(\RemainderOpen{j})
 =\IntersectionProduct{E}(\RemainderOpen{j+1}).
\]
Since
$\RemainderOpen{p}=Z\setminus\bigcup_{j<p}\CoverPiece{j}=Z\setminus G$,
we have
\[
 \IntersectionProduct{E}(Z)=\IntersectionProduct{E}(\RemainderOpen{p})=\IntersectionProduct{E}(Z\setminus G).
\]
The sets
$\CoverPiece{j}$
need not be pairwise disjoint,
and the equality also holds for
$p=0$.

If
$I\ne\EmptySet$,
then
$\OpenIntersection{U}{I}\subseteq G$
and hence
$(Z\setminus G)\cap\OpenIntersection{U}{I}=\EmptySet$.
Since
$k\ge 1$,
we can pair each
$I$
satisfying
$0\notin I$
with
$I\cup\{0\}$.
If
$I\ne\EmptySet$,
the two corresponding factors are
$\JointContainment{E}(\EmptySet)$
and its reciprocal,
and their product is
$1$.
For the remaining pair,
we have
\[
 (Z\setminus G)\cap\OpenIntersection{U}{\EmptySet}=Z\setminus G,\qquad
 (Z\setminus G)\cap\OpenIntersection{U}{\{0\}}=\EmptySet.
\]
Thus by \eqref{eq:intersection-product} we obtain
\[
 \IntersectionProduct{E}(Z\setminus G)=
 \frac{\JointContainment{E}(Z\setminus G)}{\JointContainment{E}(\EmptySet)}.
\]
Since \eqref{eq:contain-prob} implies
$\JointContainment{E}(Z\setminus G)=\PP{Z}{m}(E,\ \Coord{Z}{0}\cap G=\EmptySet)$,
we obtain \eqref{eq:avoid}.
\end{proof}
\section{Choosing homeomorphisms by joint probabilities and controlling the images of singletons}\label{sec:rows}
Let
$J\in\Js(L)$.
In this section we prove that for each
$x\in X\setminus\PairImage{X}(J,\MaxRadius)$
we can choose
$T\in\Js(L)$
such that
\[
 \SubspacePairs{J}\subseteq\SubspacePairs{T},\qquad
 \SingletonImage{T}{x}\cap\PairImage{Y}(J,\MaxRadius)=\EmptySet
\]
(Proposition~\ref{prop:outside}).
We first deduce the existence of a homeomorphism preserving prescribed pairs of subhyperspaces from equality of joint probabilities (Theorem~\ref{lem:law}).
Next let
$z\in X$.
When an open ball centered at
$\SingletonImage{J}{z}$
contains a singleton,
we express the ball as a subhyperspace.
We use the resulting open sets to cover the images of both projections and then apply Proposition~\ref{prop:ratio} to prove the required equalities of joint probabilities.

\subsection{Simultaneous choice of finite nets and construction of a homeomorphism}\label{sub:paired-events}
Using equality of joint probabilities,
we choose finite nets in
$\KK(X)$
and
$\KK(Y)$
with a common index set (Lemma~\ref{lem:nets}).
We let the radii of the nets tend to zero and pair the elements with the same index.
From the resulting sequence of finite subsets of
$\KK(X)\times\KK(Y)$
we take a convergent subsequence.
We prove that its limit is the graph of a homeomorphism (Theorem~\ref{lem:law}).
We first explain the relation of this construction to reconstruction from distance matrices.

On a nonempty compact metric space
$\MetricSpace{Z}{h}$,
take a Borel probability measure
$\mu$
of full support.
For every positive integer
$m$,
define the map
$\DistanceArray{m}\colon Z^m\to\R^{m\times m}$
by
\[
  (z_i)_{i<m}\longmapsto
  \bigl(h(z_i,z_a)\bigr)_{i,a<m}.
\]
Since each component of
$\DistanceArray{m}$
is continuous,
this map is Borel measurable.
When we equip
$Z^m$
with the product probability measure
$\mu^{\otimes m}$,
the law of the distance matrix is the pushforward
$(\DistanceArray{m})\Pushforward\mu^{\otimes m}$.
By Gromov's reconstruction theorem
\cite[Section~$3\frac{1}{2}.5$, p.~120]{Gromov2007},
these pushforwards for all positive integers
$m$
determine
$\MetricSpace{Z}{h}$
and
$\mu$
up to an isometry preserving the measure.
Vershik
\cite[proof of Theorem~6, pp.~282--283]{Vershik2004}
chose dense sequences in the two spaces with the same infinite distance matrix and constructed an isometry by matching points with the same index.

Depperschmidt,
Greven,
and Pfaffelhuber
\cite[author version, Definitions~2.1 and~2.3 and Theorem~1]{DepperschmidtGrevenPfaffelhuber2011}
treated the case of marked points.
Let the mark space be a complete separable metric space
$\MetricSpace{I}{\rho}$.
On
$Z\times I$
take a Borel probability measure
$\gamma$.
Define the map
$\DistanceArray{\infty,I}\colon(Z\times I)^{\Nzero}\to\R^{\Nzero\times\Nzero}\times I^{\Nzero}$
by
\[
 \bigl((z_i,u_i)\bigr)_{i\in\Nzero}
 \longmapsto \bigl((h(z_i,z_a))_{i,a\in\Nzero},(u_i)_{i\in\Nzero}\bigr).
\]
The map
$\DistanceArray{\infty,I}$
is continuous in the product topologies and hence Borel measurable.
The joint law of the distance matrix and the sequence of marks is the pushforward
$(\DistanceArray{\infty,I})\Pushforward\gamma^{\otimes\Nzero}$.
If two spaces have the same joint law,
there exists an isometry
$f$
between the supports of the first marginals such that
$(z,u)\mapsto(\MapValue{f}{z},u)$
takes one probability measure to the other.
Their proof uses two sequences for which both the distance matrices and the sequences of marks agree
\cite[author version, Section~3.1, Eq.~(15)]{DepperschmidtGrevenPfaffelhuber2011}.

In this section we restrict the radii in \eqref{eq:obs} to
$r\in L$.
Since
$\MaxRadius=\max L$,
these conditions cannot distinguish distances greater than or equal to
$\MaxRadius$.
Hence we cannot directly apply a reconstruction theorem requiring equality of the laws of distance matrices.
We instead match the truth values of the conditions on distances,
containment,
and the empty set and apply Lemma~\ref{lem:graph}.
In Propositions~\ref{prop:outside} and \ref{prop:anchor} we use a conditional probability measure and a point mass,
respectively,
for the zeroth coordinate.
We therefore specify its law separately.

Let
$\PrescribedPairs\subseteq\CompactHyperspace(X)\times\CompactHyperspace(Y)$.
For
$Z=X,Y$,
take
$\FirstLaw{Z},\TailLaw{Z}\in\ProbabilityMeasures(\KK(Z))$
with
$\TailLaw{Z}$
of full support.
For every positive integer
$m$,
equip
$\KK(Z)^m$
with its Borel
$\sigma$-algebra and the product probability measure
$\JointLaw{Z}{m}=\FirstLaw{Z}\otimes\TailLaw{Z}^{\otimes(m-1)}$.
If
$m=1$,
put
$\JointLaw{Z}{1}=\FirstLaw{Z}$.
For all
$i<m$,
$(A_j)_{j<m}\in\KK(X)^m$,
and
$(B_j)_{j<m}\in\KK(Y)^m$,
the coordinate projections of Section~\ref{sec:exchange} satisfy
\[
 \MapValue{\Coord{X}{i}}{A_0,\ldots,A_{m-1}}=A_i,\qquad
 \MapValue{\Coord{Y}{i}}{B_0,\ldots,B_{m-1}}=B_i.
\]
Under
$\JointLaw{Z}{m}$
the maps
$\Coord{Z}{0},\ldots,\Coord{Z}{m-1}$
are independent.
The law of the zeroth coordinate is
$(\Coord{Z}{0})\Pushforward\JointLaw{Z}{m}=\FirstLaw{Z}$,
and for every index
$i$
with
$0<i<m$
we have
\[
 (\Coord{Z}{i})\Pushforward\JointLaw{Z}{m}=\TailLaw{Z}.
\]
We pair the events in \eqref{eq:obs}--\eqref{eq:obs-empty} by placing corresponding conditions in the same row of the array
\[
 \begin{array}{c@{\qquad}c}
 X & Y\\[2pt]
 \{\ExtendedHausdorff{d}(\Coord{X}{i_0},\Coord{X}{i_1})<r\}
   &\{\ExtendedHausdorff{e}(\Coord{Y}{i_0},\Coord{Y}{i_1})<r\}\\
 \{\Coord{X}{i}\subseteq\setopen{U}{\TestRadius{n}}{d}\}
   &\{\Coord{Y}{i}\subseteq\setopen{V}{\TestRadius{n}}{e}\}\\
 \{\Coord{X}{i}=\EmptySet\}
   &\{\Coord{Y}{i}=\EmptySet\}
 \end{array}.
\]
For each pair of distance conditions choose
$i_0,i_1<m$
and
$r\in L$.
For each pair of containment conditions choose
$i<m$,
$(U,V)\in\PrescribedPairs$,
and
$n\in\Nzero$.
For each pair of conditions on the empty set choose
$i<m$.
Let
$q\in\Nzero$.
For each
$j<q$
choose such a pair
$(\JointEvent{X,j},\JointEvent{Y,j})$
of events.
For
$Z=X,Y$,
put
\[
 \JointEvent{Z}=\bigcap_{j<q}\JointEvent{Z,j}.
\]
If
$q=0$,
put
$\JointEvent{Z}=\KK(Z)^m$.

\begin{lemma}\label{lem:nets}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces.
Let
$L\subseteq(0,\infty)$
be countable and assume that this set and the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy conditions~\eqref{cond:below} and \eqref{cond:radii}.
Put
$\MaxRadius=\max L$.
Let
$\PrescribedPairs\subseteq\CompactHyperspace(X)\times\CompactHyperspace(Y)$.
For
$Z=X,Y$,
take
$\FirstLaw{Z},\TailLaw{Z}\in\ProbabilityMeasures(\KK(Z))$.
Assume that
$\TailLaw{X},\TailLaw{Y}$
have full support.
For every positive integer
$m$,
put
$\JointLaw{Z}{m}=\FirstLaw{Z}\otimes\TailLaw{Z}^{\otimes(m-1)}$.
When pairing the conditions in \eqref{eq:obs}--\eqref{eq:obs-empty},
use the same coordinate indices on both sides.
For each pair of distance conditions,
use a common radius
$r\in L$.
For each pair of containment conditions,
take open neighborhoods of the two sets in
$(U,V)\in\PrescribedPairs$
with a common radius
$\TestRadius{n}$.
Assume that for every positive integer
$m$
and every pair
$(\JointEvent{X},\JointEvent{Y})$
of events obtained by imposing finitely many such pairs of conditions we have
\begin{equation}\label{eq:first}
                   \JointLaw{X}{m}(\JointEvent{X})=\JointLaw{Y}{m}(\JointEvent{Y}).
\end{equation}
Then for every
$P\in\supp\FirstLaw{X}$,
$\varepsilon>0$,
$n\in\Nzero$,
and any two finite sets
$\FiniteRadii\subseteq L$
and
$\PrescribedPairs_{\mathrm{fin}}\subseteq\PrescribedPairs$,
there exist an integer
$m\ge2$
and two tuples
$(A_i)_{i<m}\in\KK(X)^m$
and
$(B_i)_{i<m}\in\KK(Y)^m$
satisfying the following three conditions.
\begin{enumerate}
\item\label{it:net-first}
We have
$\ExtendedHausdorff{d}(A_0,P)<\varepsilon$
and
$B_0\in\supp\FirstLaw{Y}$.
\item\label{it:net-cover}
The sets
$\{A_i\mid 0<i<m\}$
and
$\{B_i\mid 0<i<m\}$
are
$\varepsilon$-nets in
$\KK(X)$
and
$\KK(Y)$,
respectively.
\item\label{it:net-tests}
Restrict the radii for the distance conditions to
$\FiniteRadii$
and the pairs for the containment conditions to
$\PrescribedPairs_{\mathrm{fin}}$.
Use
$\TestRadius{n}$
as the radius of the open neighborhoods.
Then for every pair of conditions of the forms \eqref{eq:obs}--\eqref{eq:obs-empty},
the tuple
$(A_i)_{i<m}$
satisfies the condition on the
$X$
side if and only if
$(B_i)_{i<m}$
satisfies the condition on the
$Y$
side.
\end{enumerate}
\end{lemma}
\begin{proof}
Since
$P\in\supp\FirstLaw{X}$,
we have
$\alpha=\FirstLaw{X}(\ExtendedHypBall{P}{\varepsilon}{d})>0$.
For
$Z=X,Y$,
cover
$\KK(Z)$
by a finite family
$\NetCover{Z}$
of open balls of radius
$\varepsilon/2$.
For
$m\ge2$,
put
\[
 \NetEvent{Z}{m}=\bigcap_{\HypFamily\in\NetCover{Z}}\bigcup_{0<i<m}\{\Coord{Z}{i}\in\HypFamily\}.
\]
Let
$(A_i)_{i<m}\in\NetEvent{Z}{m}$.
For each
$A\in\KK(Z)$
there exists an index
$0<i<m$
such that
$A$
and
$A_i$
belong to the same open ball of radius
$\varepsilon/2$.
Thus
$\{A_i\mid 0<i<m\}$
is an
$\varepsilon$-net.
The maps
$\Coord{Z}{1},\ldots,\Coord{Z}{m-1}$
are independent with common law
$\TailLaw{Z}$.
For every
$\HypFamily\in\NetCover{Z}$
we have
$\TailLaw{Z}(\HypFamily)>0$,
and
$\NetCover{Z}$
is finite.
Thus as
$m\to\infty$
we have
\[
 \begin{aligned}
 \JointLaw{Z}{m}(\NetEvent{Z}{m}^{\mathrm c})
 &\le\sum_{\HypFamily\in\NetCover{Z}}
 \JointLaw{Z}{m}\left(\bigcap_{0<i<m}\{\Coord{Z}{i}\notin\HypFamily\}\right)\\
 &=\sum_{\HypFamily\in\NetCover{Z}}(1-\TailLaw{Z}(\HypFamily))^{m-1}\longrightarrow0.
 \end{aligned}
\]
Choose
$m\ge2$
large enough that
$\JointLaw{Z}{m}(\NetEvent{Z}{m})>1-\alpha/3$
holds for both choices
$Z=X,Y$.

For the distance conditions use all
$i_0,i_1<m$
and
$r\in\FiniteRadii$.
For the containment conditions use all
$i<m$
and
$(U,V)\in\PrescribedPairs_{\mathrm{fin}}$
with the prescribed
$\TestRadius{n}$.
Add the condition of being empty for each
$i<m$
and list all these conditions in the same order on the two sides.
Let
$a$
be the total number of conditions.
For each
$j<a$,
take the pair
$(\JointEvent{X,j},\JointEvent{Y,j})$
of events corresponding to the condition with index
$j$
in this list.
As shown in the proof of Lemma~\ref{lem:positive},
each
$\JointEvent{Z,j}$
is a Borel set.
Define the map
$\TruthMap{Z}$
by
\[
          \TruthMap{Z}\colon\KK(Z)^m\to\{0,1\}^a,\qquad
          u\longmapsto\bigl(\MapValue{\ind_{\JointEvent{Z,j}}}{u}\bigr)_{j<a}.
\]
Since each component is Borel measurable,
so is
$\TruthMap{Z}$.
For every
$I\subseteq\{0,\ldots,a-1\}$,
by \eqref{eq:first} we have
\[
 \JointLaw{X}{m}\Bigl(\bigcap_{j\in I}\JointEvent{X,j}\Bigr)
 =\JointLaw{Y}{m}\Bigl(\bigcap_{j\in I}\JointEvent{Y,j}\Bigr).
\]
Here if
$I=\EmptySet$
we put
$\bigcap_{j\in I}\JointEvent{Z,j}=\KK(Z)^m$.
We next allow some conditions to be negated.
Take
$j<a$
and put
$C=\JointEvent{Z,j}$.
Choose disjoint subsets
$I_+,I_-$
of
$\{0,\ldots,a-1\}\setminus\{j\}$.
The event that all conditions indexed by
$I_+$
hold and all those indexed by
$I_-$
fail is
\[
 D=\left(\bigcap_{i\in I_+}\JointEvent{Z,i}\right)
    \cap\left(\bigcap_{i\in I_-}\JointEvent{Z,i}^{\mathrm c}\right).
\]
Then
\[
 \JointLaw{Z}{m}(D\cap C^{\mathrm c})
   =\JointLaw{Z}{m}(D)-\JointLaw{Z}{m}(D\cap C).
\]
Each event on the right involves one fewer negation than the event on the left.
Thus by induction on the number of negations,
for every
$v\in\{0,1\}^a$
we have
\[
 \JointLaw{X}{m}\bigl(\InverseImage{(\TruthMap{X})}(\{v\})\bigr)
 =\JointLaw{Y}{m}\bigl(\InverseImage{(\TruthMap{Y})}(\{v\})\bigr).
\]
Denote this common law by
$\TruthLaw=(\TruthMap{X})\Pushforward\JointLaw{X}{m}=(\TruthMap{Y})\Pushforward\JointLaw{Y}{m}$
and put
\[
 \GoodEvent{X}=\NetEvent{X}{m}\cap\{\Coord{X}{0}\in\ExtendedHypBall{P}{\varepsilon}{d}\},\qquad
 \GoodEvent{Y}=\NetEvent{Y}{m}\cap\{\Coord{Y}{0}\in\supp\FirstLaw{Y}\}.
\]
Take a countable base
$\mathscr B_{\mathrm{op}}$
of open sets in
$\KK(Y)$.
By the definition of support we have
\[
 \KK(Y)\setminus\supp\FirstLaw{Y}
 =\bigcup\{\mathscr V\in\mathscr B_{\mathrm{op}}\mid\FirstLaw{Y}(\mathscr V)=0\},
\]
so that
$\FirstLaw{Y}(\supp\FirstLaw{Y})=1$.
Hence
\[
 \JointLaw{X}{m}(\GoodEvent{X})>\alpha-\alpha/3,\qquad
 \JointLaw{Y}{m}(\GoodEvent{Y})>1-\alpha/3.
\]
The set
$\DirectImage{(\TruthMap{Z})}(\GoodEvent{Z})$
is measurable since it is a subset of the finite set
$\{0,1\}^a$.
By the definition of the pushforward we have
\[
 \TruthLaw(\DirectImage{(\TruthMap{Z})}(\GoodEvent{Z}))
 =\JointLaw{Z}{m}\bigl(\InverseImage{\TruthMap{Z}}(\DirectImage{(\TruthMap{Z})}(\GoodEvent{Z}))\bigr)
 \ge\JointLaw{Z}{m}(\GoodEvent{Z}).
\]
Hence
\[
 \TruthLaw(\DirectImage{(\TruthMap{X})}(\GoodEvent{X}))+\TruthLaw(\DirectImage{(\TruthMap{Y})}(\GoodEvent{Y}))
 >1+\alpha/3>1.
\]
Since
$\TruthLaw$
is a probability measure,
we can choose
\[
 v\in\DirectImage{(\TruthMap{X})}(\GoodEvent{X})\cap\DirectImage{(\TruthMap{Y})}(\GoodEvent{Y}).
\]
For this
$v$,
choose
$(A_i)_{i<m}\in\GoodEvent{X}$
and
$(B_i)_{i<m}\in\GoodEvent{Y}$
such that
$\MapValue[\big]{\TruthMap{X}}{(A_i)_{i<m}}=\MapValue[\big]{\TruthMap{Y}}{(B_i)_{i<m}}=v$.
These tuples satisfy all three conditions.
\end{proof}

\begin{theorem}\label{lem:law}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces.
Let
$L\subseteq(0,\infty)$
be countable and assume that this set and the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy conditions~\eqref{cond:below} and \eqref{cond:radii}.
Put
$\MaxRadius=\max L$.
Let
$\PrescribedPairs\subseteq\CompactHyperspace(X)\times\CompactHyperspace(Y)$.
For
$Z=X,Y$,
take
$\FirstLaw{Z},\TailLaw{Z}\in\ProbabilityMeasures(\KK(Z))$.
Assume that
$\TailLaw{X},\TailLaw{Y}$
have full support.
For every positive integer
$m$,
put
$\JointLaw{Z}{m}=\FirstLaw{Z}\otimes\TailLaw{Z}^{\otimes(m-1)}$.
Assume that for every positive integer
$m$
and every pair
$(\JointEvent{X},\JointEvent{Y})$
of events obtained as in Lemma~\ref{lem:nets} the equality \eqref{eq:first} holds.
Then for each
$P\in\supp\FirstLaw{X}$
there exists
$T\in\Js(L)$
such that
$\PrescribedPairs\subseteq\SubspacePairs{T}$
and
$\MapValue{\ExtendedMap{T}}{P}\in\supp\FirstLaw{Y}$.
Here
$\ExtendedMap{T}$
denotes the extension of
$T$
defined in Proposition~\ref{prop:extended-law}.
\end{theorem}
\begin{proof}
Take
$P\in\supp\FirstLaw{X}$.
Choose an increasing sequence
$\{\FiniteRadii_j\}_{j\in\Nzero}$
of finite subsets of
$L$
such that
$\bigcup_{j\in\Nzero} \FiniteRadii_j=L$.
Equip
$\KK(X)\times\KK(Y)$
with the metric
$\ExtendedHausdorff{d}\boxt\ExtendedHausdorff{e}$.
For each
$j\in\Nzero$,
put
$\LawMesh{j}=\TestRadius{j}/3$.
Since
$\PrescribedPairs$
is a subset of the compact metric space
$\MetricSpace{\CompactHyperspace(X)\times\CompactHyperspace(Y)}{\HausdorffDistance{d}\boxt\HausdorffDistance{e}}$,
it is totally bounded.
Thus we can choose a finite
$\LawMesh{j}$-net
$\PrescribedPairs_j\subseteq\PrescribedPairs$.
If
$\PrescribedPairs=\EmptySet$,
take
$\PrescribedPairs_j=\EmptySet$.

For each
$j\in\Nzero$
apply Lemma~\ref{lem:nets} with
$\varepsilon=\LawMesh{j}$,
$n=j$,
$\FiniteRadii=\FiniteRadii_j$,
and
$\PrescribedPairs_{\mathrm{fin}}=\PrescribedPairs_j$
to choose an integer
$m_j\ge2$
and two tuples
$(A_{j,i})_{i<m_j}$
and
$(B_{j,i})_{i<m_j}$
satisfying the three conditions.
For each
$j$,
put
\[
 \NetRelation_j=\{(A_{j,i},B_{j,i})\mid i<m_j\}
 \in\CompactHyperspace(\KK(X)\times\KK(Y)).
\]
By Blaschke's theorem (Theorem~\ref{cit:hyp}),
there exist a subsequence and
$\NetRelation\in\CompactHyperspace(\KK(X)\times\KK(Y))$
such that along this subsequence we have
\[
 \HausdorffDistance{\ExtendedHausdorff{d}\boxt\ExtendedHausdorff{e}}(\NetRelation_j,\NetRelation)\to0.
\]
In what follows,
we restrict
$j$
to the indices of this subsequence.
By condition~\eqref{it:net-cover} of Lemma~\ref{lem:nets},
the images of
$\NetRelation_j$
under the two coordinate projections are
$\LawMesh{j}$-nets in
$\KK(X)$
and
$\KK(Y)$,
respectively.
Thus
\[
 \begin{aligned}
 \HausdorffDistance{\ExtendedHausdorff{d}}
  (\ProjectionImage{\KK(X)}{\NetRelation_j},\KK(X))&\le\LawMesh{j},\\
 \HausdorffDistance{\ExtendedHausdorff{e}}
  (\ProjectionImage{\KK(Y)}{\NetRelation_j},\KK(Y))&\le\LawMesh{j}.
 \end{aligned}
\]
Since
$\LawMesh{j}\to0$,
both distances on the left tend to zero.
For every
$r\in L$
there exists
$j_0\in\Nzero$
such that for every
$j\ge j_0$
we have
$r\in\FiniteRadii_j$.
For all such
$j$
and all
$i,a<m_j$,
condition~\eqref{it:net-tests} of Lemma~\ref{lem:nets} implies
\[
 \ExtendedHausdorff{d}(A_{j,i},A_{j,a})<r
 \iff \ExtendedHausdorff{e}(B_{j,i},B_{j,a})<r.
\]
Therefore the hypotheses of Lemma~\ref{lem:graph} hold with
$\gamma_j=0$.
Thus
$\NetRelation$
is the graph of a homeomorphism
$\ExtendedMap{T}\colon\KK(X)\to\KK(Y)$,
and
$\ExtendedMap{T}$
preserves open balls of all radii in
$L$.

Since
$\LawMesh{j}<\MaxRadius$,
the open ball centered at
$\EmptySet$
with radius
$\LawMesh{j}$
is
$\{\EmptySet\}$.
Thus
$\EmptySet$
occurs in the net on the left.
The conditions on the empty set agree,
so
$(\EmptySet,\EmptySet)\in\NetRelation_j$.
Applying \eqref{eq:graph-limit} to the constant sequence
$(\EmptySet,\EmptySet)$,
we obtain
$\MapValue{\ExtendedMap{T}}{\EmptySet}=\EmptySet$.
Since
$\ExtendedMap{T}$
is a bijection,
we have
$\DirectImage{\ExtendedMap{T}}(\CompactHyperspace(X))=\CompactHyperspace(Y)$.
Define a map
$T\colon\CompactHyperspace(X)\to\CompactHyperspace(Y)$
by setting
$\MapValue{T}{A}=\MapValue{\ExtendedMap{T}}{A}$
for every
$A\in\CompactHyperspace(X)$.
Then
$T\in\Js(L)$.

By condition~\eqref{it:net-first} of Lemma~\ref{lem:nets} we have
$\ExtendedHausdorff{d}(A_{j,0},P)<\LawMesh{j}$.
Applying \eqref{eq:graph-limit} of Lemma~\ref{lem:graph} to
$(A_{j,0},B_{j,0})\in\NetRelation_j$,
we obtain
$B_{j,0}\to \MapValue{\ExtendedMap{T}}{P}$.
Since each
$B_{j,0}$
belongs to the closed set
$\supp\FirstLaw{Y}$,
we have
$\MapValue{\ExtendedMap{T}}{P}\in\supp\FirstLaw{Y}$.

Take
$(U,V)\in\PrescribedPairs$
and
$A\in\CompactHyperspace(U)$.
For each
$j$
choose
$(U_j,V_j)\in\PrescribedPairs_j$
and
$i=i_j<m_j$
such that
\[
 (\HausdorffDistance{d}\boxt\HausdorffDistance{e})((U,V),(U_j,V_j))<\LawMesh{j},\qquad
 \ExtendedHausdorff{d}(A,A_{j,i})<\LawMesh{j}.
\]
Since
$A$
is nonempty and
$\LawMesh{j}<\MaxRadius$,
the set
$A_{j,i}$
is nonempty.
The conditions on the empty set agree,
so
$B_{j,i}$
is also nonempty.
For every
$a\in A_{j,i}$
we have
$d(a,U_j)\le d(a,A)+\HausdorffDistance{d}(U,U_j)<2\LawMesh{j}<\TestRadius{j}$.
The containment conditions for
$(U_j,V_j)\in\PrescribedPairs_j$
with radius
$\TestRadius{j}$
have the same truth value.
Thus
\[
 A_{j,i}\subseteq\setopen{U_j}{\TestRadius{j}}{d},\qquad
 B_{j,i}\subseteq\setopen{V_j}{\TestRadius{j}}{e}\subseteq\setopen{V}{\TestRadius{j}+\LawMesh{j}}{e}.
\]
Although
$i=i_j$
varies with
$j$,
we have
$(A_{j,i},B_{j,i})\in\NetRelation_j$
and
$A_{j,i}\to A$.
Hence by \eqref{eq:graph-limit} we obtain
$B_{j,i}\to \MapValue{T}{A}$.
For each
$b\in \MapValue{T}{A}$
it follows that
\[
 e(b,V)\le\HausdorffDistance{e}(\MapValue{T}{A},B_{j,i})+\TestRadius{j}+\LawMesh{j}\longrightarrow0.
\]
Since
$V$
is closed,
we have
$\MapValue{T}{A}\subseteq V$.

Conversely,
let
$B\in\CompactHyperspace(V)$.
For each
$j$
we now choose an index
$i=i_j$
such that
$\ExtendedHausdorff{e}(B,B_{j,i})<\LawMesh{j}$.
Both
$B_{j,i}$
and
$A_{j,i}$
are nonempty.
For every
$b\in B_{j,i}$
we have
\[
 e(b,V_j)\le e(b,B)+\HausdorffDistance{e}(V,V_j)<2\LawMesh{j}<\TestRadius{j}.
\]
Since the containment conditions agree,
we have
$A_{j,i}\subseteq\setopen{U_j}{\TestRadius{j}}{d}$.
By \eqref{eq:inverse-graph-limit} the convergence
$B_{j,i}\to B$
implies
$A_{j,i}\to\MapValue{T^{-1}}{B}$.
Thus for every
$a\in\MapValue{T^{-1}}{B}$
we have
\[
 d(a,U)\le\HausdorffDistance{d}(\MapValue{T^{-1}}{B},A_{j,i})+\TestRadius{j}+\LawMesh{j}\to0.
\]
Since
$U$
is closed,
we have
$\MapValue{T^{-1}}{B}\subseteq U$.
This proves
$\DirectImage{T}(\CompactHyperspace(U))=\CompactHyperspace(V)$.
\end{proof}

\subsection{Preservation of open balls containing singletons}
For the rest of this section,
fix
$J\in\Js(L)$
and write
$\PairImage{X}=\PairImage{X}(J,\MaxRadius)$
and
$\PairImage{Y}=\PairImage{Y}(J,\MaxRadius)$.

Let
$r\in L$.
The condition
$x\in\PairImage{X}(J,r)$
means that the open ball
$\HypBall{\SingletonImage{J}{x}}{r}{e}$
contains a singleton.
We prove that in this case for every
$y\in\SingletonImage{J}{x}$
this ball equals
$\CompactHyperspace(\yoopenball{y}{r}{e})$
(Proposition~\ref{prop:row}).
We use the case
$r=\MaxRadius$
to cover the images of both projections in Lemma~\ref{lem:cover} and the case
$r<\MaxRadius$
to replace a map in Proposition~\ref{prop:inclusion}.

\begin{lemma}\label{lem:preimage}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces.
Let
$L\subseteq(0,\infty)$
be countable and assume that this set and the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy conditions~\eqref{cond:below} and \eqref{cond:radii}.
Let
$J\in\Js(L)$,
$r\in L$,
$x\in X$,
and
$y\in Y$.
If
$x\in \PairImage{X}(J,r)$
and
$y\in \SingletonImage{J}{x}$,
then
\[
              \setopen{\SingletonImage{J^{-1}}{y}}{r}{d}\subseteq\yoopenball{x}{r}{d}.
\]
\end{lemma}
\begin{proof}
For the sake of contradiction,
suppose that there exists
$w\in X$
such that
$d(w,\SingletonImage{J^{-1}}{y})<r\le d(x,w)$.
Since
$x\in\PairImage{X}(J,r)$,
we can take
$v\in Y$
such that
$\HausdorffDistance{e}(\SingletonImage{J}{x},\{v\})<r$.
By condition~\eqref{cond:below} we have
\begin{equation}\label{eq:gap}
 d(w,\SingletonImage{J^{-1}}{y})\vee\HausdorffDistance{e}(\SingletonImage{J}{x},\{v\})<s<r\le d(x,w)
\end{equation}
for some
$s\in L$.
By condition~\eqref{cond:radii} choose
$n$
such that
$\delta=\TestRadius{n}<d(x,w)-s$
and put
\[
 \CommonFamily=\HypBall{\SingletonImage{J}{x}}{s}{e}\cap\CompactHyperspace(\yoopenball{y}{s}{e}).
\]
By \eqref{eq:gap} and
$y\in\SingletonImage{J}{x}$
we have
$\{v\}\in\CommonFamily$.
By Lemma~\ref{lem:separation} we can take a
$\delta$-separated set
$\SeparatedFamily\subseteq\CommonFamily$
of cardinality
$\SepNum{\delta}{\CommonFamily}$.
We construct a
$\delta$-separated set of the same cardinality as
$\SeparatedFamily$
using only members of
$\CommonFamily$
at distance at least
$\delta$
from
$\{v\}$.
Adjoining
$\{v\}$
to this set will contradict the definition of the separation number.

To this end,
define two maps
$\InsertMap,\AdjoinMap\colon\CommonFamily\to\CompactHyperspace(Y)$
by setting,
for each
$C\in\CommonFamily$,
\[
 \MapValue{\InsertMap}{C}=\MapValue[\big]{J}{\MapValue{J^{-1}}{C}\cup\{w\}},\qquad \MapValue{\AdjoinMap}{C}=\MapValue{\InsertMap}{C}\cup\{v\}.
\]
Take any
$C\in\CommonFamily$.
We first prove that adjoining
$v$
to
$\MapValue{\InsertMap}{C}$
yields
$\MapValue{\AdjoinMap}{C}\in\CommonFamily$.
Since
$C\subseteq\yoopenball{y}{s}{e}$,
Proposition~\ref{prop:reach} and \eqref{eq:tests} imply
$\HausdorffDistance{d}(\MapValue{J^{-1}}{C},\SingletonImage{J^{-1}}{y})<s$.
By \eqref{eq:gap} we also have
$d(w,\SingletonImage{J^{-1}}{y})<s$.
Thus by \eqref{eq:reach} we obtain
\[
 \begin{aligned}
 \MapValue{J^{-1}}{C}\cup\{w\}
   &\subseteq\setopen{\SingletonImage{J^{-1}}{y}}{s}{d},\\
 \SingletonImage{J^{-1}}{y}
   &\subseteq\setopen{\MapValue{J^{-1}}{C}}{s}{d}
    \subseteq\setopen{\MapValue{J^{-1}}{C}\cup\{w\}}{s}{d}.
 \end{aligned}
\]
Applying \eqref{eq:reach} again,
we obtain
\[
 \HausdorffDistance{d}(\MapValue{J^{-1}}{C}\cup\{w\},\SingletonImage{J^{-1}}{y})<s.
\]
Since
$J$
preserves open balls of radius
$s$,
we have
$\HausdorffDistance{e}(\MapValue{\InsertMap}{C},\{y\})<s$,
that is,
$\MapValue{\InsertMap}{C}\subseteq\yoopenball{y}{s}{e}$.
Since
$e(v,y)<s$,
the set
$\MapValue{\AdjoinMap}{C}$
is also contained in this ball.
Moreover,
\[
 \MapValue{\AdjoinMap}{C}\subseteq\yoopenball{y}{s}{e}\subseteq\setopen{\SingletonImage{J}{x}}{s}{e},\qquad
 \SingletonImage{J}{x}\subseteq\yoopenball{v}{s}{e}\subseteq\setopen{\MapValue{\AdjoinMap}{C}}{s}{e}.
\]
Thus by \eqref{eq:reach} we have
$\MapValue{\AdjoinMap}{C}\in\CommonFamily$.

Next we use the fact that we adjoined
$w$
to
$\MapValue{J^{-1}}{C}$
to prove that
$e(v,\MapValue{\InsertMap}{C})\ge\delta$.
Since
$C,\MapValue{\AdjoinMap}{C}\in\CommonFamily$,
it follows from \eqref{eq:tests} with radius
$s$
that
$\MapValue{J^{-1}}{C}$
and
$\MapValue[\big]{J^{-1}}{\MapValue{\AdjoinMap}{C}}$
both belong to
$\HypBall{\{x\}}{s}{d}$.
By Proposition~\ref{prop:reach},
both sets are contained in
$\yoopenball{x}{s}{d}$.
Each point
$u$
of this open ball satisfies
$d(w,u)\ge d(x,w)-d(x,u)>d(x,w)-s>\delta$.
Since
$w\in \MapValue[\big]{J^{-1}}{\MapValue{\InsertMap}{C}}$,
we have
$\HausdorffDistance{d}(\MapValue[\big]{J^{-1}}{\MapValue{\InsertMap}{C}},\MapValue[\big]{J^{-1}}{\MapValue{\AdjoinMap}{C}})\ge\delta$.
Now
$J$
preserves open balls of radius
$\delta=\TestRadius{n}\in L$,
so
\[
 e(v,\MapValue{\InsertMap}{C})=\HausdorffDistance{e}(\MapValue{\InsertMap}{C},\MapValue{\AdjoinMap}{C})\ge\delta.
\]
The set
$\MapValue{\InsertMap}{C}$
is nonempty and all its points are at distance at least
$\delta$
from
$v$.
Thus
$\HausdorffDistance{e}(\MapValue{\AdjoinMap}{C},\{v\})\ge\delta$.

Finally,
for
$C,B\in\CommonFamily$,
we apply \eqref{eq:adjoin} to
$\MapValue{J^{-1}}{C},\MapValue{J^{-1}}{B}$
and
$\{w\}$
and use \eqref{eq:tests} on both sides to obtain
\[
 \HausdorffDistance{e}(C,B)<\delta\iff
 \HausdorffDistance{e}(\MapValue{\InsertMap}{C},\MapValue{\InsertMap}{B})<\delta.
\]
Applying \eqref{eq:adjoin} to
$\MapValue{\InsertMap}{C},\MapValue{\InsertMap}{B}$
and
$\{v\}$,
we further obtain
\[
 \HausdorffDistance{e}(\MapValue{\InsertMap}{C},\MapValue{\InsertMap}{B})<\delta\iff
 \HausdorffDistance{e}(\MapValue{\AdjoinMap}{C},\MapValue{\AdjoinMap}{B})<\delta.
\]
Thus
$\DirectImage{\AdjoinMap}(\SeparatedFamily)$
is a
$\delta$-separated set of the same cardinality as
$\SeparatedFamily$.
Since for each
$C\in\SeparatedFamily$
we have
$\HausdorffDistance{e}(\MapValue{\AdjoinMap}{C},\{v\})\ge\delta$,
the set
$\DirectImage{\AdjoinMap}(\SeparatedFamily)\cup\{\{v\}\}$
is a
$\delta$-separated subset of
$\CommonFamily$
of cardinality
$\SepNum{\delta}{\CommonFamily}+1$.
This contradicts the definition of the separation number.
\end{proof}

\begin{proposition}\label{prop:row}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces.
Let
$L\subseteq(0,\infty)$
be countable and assume that this set and the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy conditions~\eqref{cond:below} and \eqref{cond:radii}.
Let
$\MaxRadius=\max L$,
$J\in\Js(L)$,
and
$r\in L$.
If
$x\in\PairImage{X}(J,r)$,
then for every
$y\in \SingletonImage{J}{x}$
we have
\begin{align}
 \DirectImage{J}(\CompactHyperspace(\yoopenball{x}{r}{d}))
   &=\HypBall{\SingletonImage{J}{x}}{r}{e},\label{eq:row}\\
 \HypBall{\SingletonImage{J}{x}}{r}{e}
   &=\CompactHyperspace(\yoopenball{y}{r}{e}),\label{eq:row-ball}\\
 \yoopenball{x}{r}{d}&\subseteq\PairImage{X}(J,r),\label{eq:inside}\\
 \yoopenball{y}{r}{e}&\subseteq\PairImage{Y}(J,r).\label{eq:inside-y}
\end{align}
Interchanging
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$,
we obtain the same conclusions for
$J^{-1}$.
Thus
$\PairImage{X}(J,r)$
and
$\PairImage{Y}(J,r)$
are open.
In particular,
if
$r=\MaxRadius$,
then for every
$x\in X\setminus\PairImage{X}(J,\MaxRadius)$
we have
$\yoopenball{x}{\MaxRadius}{d}\cap\PairImage{X}(J,\MaxRadius)=\EmptySet$.
\end{proposition}
\begin{proof}
Let
$x\in\PairImage{X}(J,r)$.
By Proposition~\ref{prop:reach} and \eqref{eq:tests} we have
\[
 \DirectImage{J}\bigl(\CompactHyperspace(\yoopenball{x}{r}{d})\bigr)
 =\DirectImage{J}\bigl(\HypBall{\{x\}}{r}{d}\bigr)
 =\HypBall{\SingletonImage{J}{x}}{r}{e}.
\]
This proves \eqref{eq:row}.
We next prove \eqref{eq:row-ball}.
Take
$y\in \SingletonImage{J}{x}$
and
$D\in\CompactHyperspace(\yoopenball{y}{r}{e})$.
By Proposition~\ref{prop:reach} we have
$\HausdorffDistance{e}(D,\{y\})<r$.
Thus by \eqref{eq:tests} we have
\[
      \HausdorffDistance{d}(\MapValue{J^{-1}}{D},\SingletonImage{J^{-1}}{y})<r.
\]
Hence \eqref{eq:reach} and Lemma~\ref{lem:preimage} imply
\[
      \MapValue{J^{-1}}{D}\subseteq\setopen{\SingletonImage{J^{-1}}{y}}{r}{d}\subseteq\yoopenball{x}{r}{d}.
\]
It follows from \eqref{eq:row} that
$\CompactHyperspace(\yoopenball{y}{r}{e})\subseteq\HypBall{\SingletonImage{J}{x}}{r}{e}$.

To prove the reverse inclusion,
let
$C\in\HypBall{\SingletonImage{J}{x}}{r}{e}$
and
$z\in C$.
Choose
$u\in \SingletonImage{J}{x}$
such that
$z\in \yoopenball{u}{r}{e}$.
Applying the inclusion already proved with
$u$
in place of
$y$,
we obtain
$\{z\}\in\CompactHyperspace(\yoopenball{u}{r}{e})\subseteq\HypBall{\SingletonImage{J}{x}}{r}{e}$.
Thus for every
$y\in \SingletonImage{J}{x}$
we have
$e(z,y)<r$.
Hence
$C\in\CompactHyperspace(\yoopenball{y}{r}{e})$.

Now if
$z\in\yoopenball{x}{r}{d}$,
then \eqref{eq:row} and \eqref{eq:row-ball} imply
$\SingletonImage{J}{z}\subseteq\yoopenball{y}{r}{e}$,
so
$(z,y)\in\PairRel{r}{J}$.
If
$w\in\yoopenball{y}{r}{e}$,
then
$\{w\}\in\CompactHyperspace(\yoopenball{y}{r}{e})$,
so \eqref{eq:row-ball} implies
$(x,w)\in\PairRel{r}{J}$.
This proves \eqref{eq:inside} and \eqref{eq:inside-y}.

For all
$z\in X$
and
$w\in Y$,
applying \eqref{eq:tests} to
$\{z\}$
and
$\SingletonImage{J^{-1}}{w}$,
we obtain
\[
 (z,w)\in\PairRel{r}{J}\iff(w,z)\in\PairRel{r}{J^{-1}}.
\]
Thus if
$w\in\PairImage{Y}(J,r)$,
then
$w$
belongs to the image of the first projection of
$\PairRel{r}{J^{-1}}$.
For all
$z\in\PairImage{X}(J,r)$
and
$w\in\PairImage{Y}(J,r)$,
applying \eqref{eq:inside} to
$J$
and
$J^{-1}$,
respectively,
we obtain
\[
 \yoopenball{z}{r}{d}\subseteq\PairImage{X}(J,r),\qquad
 \yoopenball{w}{r}{e}\subseteq\PairImage{Y}(J,r).
\]
Hence the images of both projections are open.
Let
$r=\MaxRadius$
and take
$x\in X\setminus\PairImage{X}$.
For every
$z\in\PairImage{X}$
we have
$x\notin\yoopenball{z}{\MaxRadius}{d}$
and hence
$d(x,z)\ge\MaxRadius$.
Thus
$\yoopenball{x}{\MaxRadius}{d}\cap\PairImage{X}=\EmptySet$.
\end{proof}

Next take a homeomorphism
$T$
satisfying
$\SubspacePairs{J}\subseteq\SubspacePairs{T}$.
Using the description of open balls in Proposition~\ref{prop:row} at radii less than
$\MaxRadius$,
we deduce
$\PairRel{\MaxRadius}{J}\subseteq\PairRel{\MaxRadius}{T}$.
When we use this inclusion in Section~\ref{sec:limit},
the map
$T$
need not preserve open balls of radius
$\MaxRadius$.

\begin{proposition}\label{prop:inclusion}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces.
Let
$L\subseteq(0,\infty)$
be countable and assume that this set and the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy conditions~\eqref{cond:below} and \eqref{cond:radii}.
Let
$\MaxRadius=\max L$
and
$J\in\Js(L)$,
and let
$T\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}$
be a homeomorphism.
If
$\SubspacePairs{J}\subseteq\SubspacePairs{T}$,
then for all
$x\in X$
and
$v\in Y$
we have
\[
       \HausdorffDistance{e}(\SingletonImage{J}{x},\{v\})<\MaxRadius\quad\Longrightarrow\quad
       \HausdorffDistance{e}(\SingletonImage{T}{x},\{v\})<\MaxRadius.
\]
In particular,
$\PairImage{X}(J,\MaxRadius)\subseteq \PairImage{X}(T,\MaxRadius)$
and
$\PairImage{Y}(J,\MaxRadius)\subseteq \PairImage{Y}(T,\MaxRadius)$.
\end{proposition}
\begin{proof}
Assume that
$\HausdorffDistance{e}(\SingletonImage{J}{x},\{v\})<\MaxRadius$.
By condition~\eqref{cond:below} we can take
$s\in L$
such that
$\HausdorffDistance{e}(\SingletonImage{J}{x},\{v\})<s<\MaxRadius$.
Then
$v\in\PairImage{Y}(J,s)$,
and by \eqref{eq:tests} we have
$\HausdorffDistance{d}(\{x\},\SingletonImage{J^{-1}}{v})<s$.
Take
$q\in\SingletonImage{J^{-1}}{v}$.
Applying Proposition~\ref{prop:row} with
$r=s$
to
$J^{-1}$,
we obtain
\[
             \DirectImage{J}(\CompactHyperspace(\yoopenball{q}{s}{d}))=\CompactHyperspace(\yoopenball{v}{s}{e}).
\]
Since
$J$
is a homeomorphism,
taking closures on both sides and applying \eqref{eq:marktop} yields
\[
 \DirectImage{J}\bigl(\CompactHyperspace(\cl_X\yoopenball{q}{s}{d})\bigr)
 =\CompactHyperspace(\cl_Y\yoopenball{v}{s}{e}).
\]
Thus
\[
       (\cl_X\yoopenball{q}{s}{d},\cl_Y\yoopenball{v}{s}{e})\in\SubspacePairs{J}\subseteq\SubspacePairs{T}.
\]
Since
$x\in\yoopenball{q}{s}{d}$,
we have
$\SingletonImage{T}{x}\subseteq\cl_Y\yoopenball{v}{s}{e}$.
Hence
\[
 \HausdorffDistance{e}(\SingletonImage{T}{x},\{v\})
    =\max_{w\in\SingletonImage{T}{x}}e(w,v)\le s<\MaxRadius.
\]
This proves
$\PairRel{\MaxRadius}{J}\subseteq\PairRel{\MaxRadius}{T}$.
Projecting both sides,
we obtain the conclusion.
\end{proof}

\subsection{Covering the images of both projections and choosing a homeomorphism}
We consider pairs
$(U,V)$
of open sets whose subhyperspaces
$J$
matches,
subject to
$U\subseteq\PairImage{X}$
and
$V\subseteq\PairImage{Y}$.
To apply Proposition~\ref{prop:ratio} on both sides,
we choose a finite sequence
$\{(U_i,V_i)\}_{i<k}$
of such pairs with the following property.
For every such pair
$(U,V)$,
there is an index
$i<k$
such that
$U\subseteq U_i$
and
$V\subseteq V_i$
(Lemma~\ref{lem:cover}).
We then prove \eqref{eq:first} after conditioning the zeroth coordinate to avoid
$\PairImage{X}$
and
$\PairImage{Y}$,
respectively,
and apply Theorem~\ref{lem:law} to choose a homeomorphism for each
$x\in X\setminus\PairImage{X}$.

Let
$U\subseteq X$
and
$V\subseteq Y$
be open sets and consider the three conditions
\begin{align}
 U&\subseteq\PairImage{X},\label{eq:open-x}\\
 V&\subseteq\PairImage{Y},\label{eq:open-y}\\
 \DirectImage{J}(\CompactHyperspace(U))&=\CompactHyperspace(V).\label{eq:open}
\end{align}
Letting
$U,V$
range over the open subsets of
$X,Y$,
respectively,
put
\[
 \OpenPairs=\{(U,V)\mid U\subseteq\PairImage{X},\ V\subseteq\PairImage{Y},\
 \DirectImage{J}(\CompactHyperspace(U))=\CompactHyperspace(V)\}.
\]
We impose no compactness or nonemptiness assumption on
$U,V$.
Write the images of the two projections as
\[
 \begin{aligned}
 \OpenFamily_X&=\{U\mid (U,V)\in\OpenPairs\text{ for some }V\},\\
 \OpenFamily_Y&=\{V\mid (U,V)\in\OpenPairs\text{ for some }U\}.
 \end{aligned}
\]

\begin{lemma}\label{lem:cover}
In the notation of Proposition~\ref{prop:row},
let
$\MaxRadius=\max L$
and
$J\in\Js(L)$
and put
$\PairImage{X}=\PairImage{X}(J,\MaxRadius)$
and
$\PairImage{Y}=\PairImage{Y}(J,\MaxRadius)$.
Let
$\OpenPairs$
be the family of pairs of open sets satisfying \eqref{eq:open-x}--\eqref{eq:open}.
The images
$\OpenFamily_X$
and
$\OpenFamily_Y$
of its two projections cover
$\PairImage{X}$
and
$\PairImage{Y}$,
respectively,
and are closed under taking open
$\MaxRadius$-neighborhoods.
Moreover,
there exist a positive integer
$k$
and a finite sequence
$\{(U_i,V_i)\}_{i<k}$
of members of
$\OpenPairs$
such that for every
$(U,V)\in\OpenPairs$
there exists an index
$i<k$
such that
\[
 U\subseteq U_i,\qquad V\subseteq V_i.
\]
In particular,
\eqref{eq:cover} holds on both sides,
and we have
$\PairImage{X}=\bigcup_{i<k}U_i$
and
$\PairImage{Y}=\bigcup_{i<k}V_i$.
\end{lemma}
\begin{proof}
For every
$x\in\PairImage{X}$
and
$y\in\SingletonImage{J}{x}$,
applying Proposition~\ref{prop:row} with
$r=\MaxRadius$,
we obtain
\[
    (\yoopenball{x}{\MaxRadius}{d},\yoopenball{y}{\MaxRadius}{e})\in\OpenPairs.
\]
Thus
$\OpenFamily_X$
covers
$\PairImage{X}$.
For
$w\in\PairImage{Y}$
and
$z\in\SingletonImage{J^{-1}}{w}$,
applying the same argument to
$J^{-1}$,
we obtain
\[
 (\yoopenball{z}{\MaxRadius}{d},\yoopenball{w}{\MaxRadius}{e})\in\OpenPairs.
\]
Thus
$\OpenFamily_Y$
covers
$\PairImage{Y}$.

Take
$(U,V)\in\OpenPairs$.
By \eqref{eq:open-x} and \eqref{eq:open-y},
each point of
$U$
belongs to
$\PairImage{X}$
and each point of
$V$
belongs to
$\PairImage{Y}$.
Taking the union of the open balls of radius
$\MaxRadius$
centered at these points on each side,
we obtain from Proposition~\ref{prop:row} that
\[
 \setopen{U}{\MaxRadius}{d}\subseteq\PairImage{X},\qquad
 \setopen{V}{\MaxRadius}{e}\subseteq\PairImage{Y}.
\]
Moreover,
\eqref{eq:open} and Proposition~\ref{prop:neighborhood} imply
\[
 \DirectImage{J}(\CompactHyperspace(\setopen{U}{\MaxRadius}{d}))=\CompactHyperspace(\setopen{V}{\MaxRadius}{e}).
\]
Thus
$(\setopen{U}{\MaxRadius}{d},\setopen{V}{\MaxRadius}{e})\in\OpenPairs$.

If
$\OpenFamily_X=\{\EmptySet\}$,
then \eqref{eq:open} implies
$\OpenFamily_Y=\{\EmptySet\}$,
so take
$k=1$
and
$(U_0,V_0)=(\EmptySet,\EmptySet)$.
Otherwise,
since
$\Kmetric{X}{d}$
is compact by Blaschke's theorem (Theorem~\ref{cit:hyp}),
the family
\[
       \{\cl_X U\mid U\in\OpenFamily_X,\ U\ne\EmptySet\}
\]
is totally bounded.
Thus we can choose a positive integer
$k$
and a sequence
$\{P_i\}_{i<k}$
of nonempty members of
$\OpenFamily_X$
such that
$\{\cl_X P_i\mid i<k\}$
is an
$\MaxRadius$-net in this family.
For each
$i<k$,
choose
$Q_i$
such that
$(P_i,Q_i)\in\OpenPairs$
and put
\[
             U_i=\setopen{P_i}{\MaxRadius}{d},\qquad V_i=\setopen{Q_i}{\MaxRadius}{e}.
\]
By the preceding argument,
for every
$i<k$
we have
$(U_i,V_i)\in\OpenPairs$.

Take any
$(U,V)\in\OpenPairs$
with
$U\ne\EmptySet$.
For some
$i<k$
we have
$\HausdorffDistance{d}(\cl_X U,\cl_X P_i)<\MaxRadius$.
For every
$x\in U$
we have
$d(x,P_i)=d(x,\cl_X P_i)<\MaxRadius$.
Hence
$U\subseteq U_i$,
so
\[
    \CompactHyperspace(V)=\DirectImage{J}(\CompactHyperspace(U))\subseteq \DirectImage{J}(\CompactHyperspace(U_i))=\CompactHyperspace(V_i).
\]
For every
$y\in V$
we have
$\{y\}\in\CompactHyperspace(V_i)$,
and thus
$V\subseteq V_i$.
If
$U=\EmptySet$,
then
$V=\EmptySet$
and both inclusions hold for
$i=0$.
Since the two families cover
$\PairImage{X},\PairImage{Y}$,
respectively,
the equalities for the unions follow as well.
\end{proof}

\begin{proposition}\label{prop:outside}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces.
Take
$L$
and a sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfying conditions~\eqref{cond:below} and \eqref{cond:radii} and assume that
$L$
has a largest element.
Let
$\MaxRadius=\max L$
and
$J\in\Js(L)$
and put
$\PairImage{X}=\PairImage{X}(J,\MaxRadius)$
and
$\PairImage{Y}=\PairImage{Y}(J,\MaxRadius)$.
Then for every
$x\in X\setminus \PairImage{X}$
there exists
$T\in\Js(L)$
such that
\[
   \SubspacePairs{J}\subseteq\SubspacePairs{T},\qquad
                     \SingletonImage{T}{x}\cap \PairImage{Y}=\EmptySet.
\]
\end{proposition}
\begin{proof}
Put
$\PrescribedPairs=\SubspacePairs{J}$
and take the finite sequence
$\{(U_i,V_i)\}_{i<k}$
of Lemma~\ref{lem:cover}.
Take any positive integer
$m$
and any pair of events
$\JointEvent{X},\JointEvent{Y}$
occurring in \eqref{eq:first}.
For the extension
$\ExtendedMap{J}$,
define the product map
$\ProductMap{\ExtendedMap{J}}{m}$
by
\[
 \ProductMap{\ExtendedMap{J}}{m}\colon\KK(X)^m\to\KK(Y)^m,\qquad
       (B_i)_{i<m}\mapsto(\MapValue{\ExtendedMap{J}}{B_i})_{i<m}.
\]
By Proposition~\ref{prop:extended-law} we have
$\ExtendedMap{J}\Pushforward\HypLaw{X}=\HypLaw{Y}$,
and hence
$(\ProductMap{\ExtendedMap{J}}{m})\Pushforward\PP{X}{m}=\PP{Y}{m}$.
The distance conditions are preserved by \eqref{eq:extended-tests} and the conditions on the empty set by
$\MapValue{\ExtendedMap{J}}{\EmptySet}=\EmptySet$.
For every
$(U,V)\in\SubspacePairs{J}$
and every
$n\in\Nzero$,
apply \eqref{eq:stable} with
$r=\TestRadius{n}$.
Since the extension fixes
$\EmptySet$,
the following equivalence holds for every
$A\in\KK(X)$
\[
 A\subseteq\setopen{U}{\TestRadius{n}}{d}\iff \MapValue{\ExtendedMap{J}}{A}\subseteq\setopen{V}{\TestRadius{n}}{e}.
\]
Thus
$\DirectImage{(\ProductMap{\ExtendedMap{J}}{m})}(\JointEvent{X})=\JointEvent{Y}$.

For each
$I\subseteq\{0,\ldots,k-1\}$,
put
\[
 \OpenIntersection{U}{I}=\bigcap_{i\in I}U_i,\qquad
 \OpenIntersection{V}{I}=\bigcap_{i\in I}V_i,
\]
with
$\OpenIntersection{U}{\EmptySet}=X$
and
$\OpenIntersection{V}{\EmptySet}=Y$.
By \eqref{eq:open},
for each
$A\in\CompactHyperspace(X)$
and each
$i<k$
the conditions
$A\subseteq U_i$
and
$\MapValue{J}{A}\subseteq V_i$
are equivalent.
The extension
$\ExtendedMap{J}$
fixes the empty set.
Applying the equivalence for all
$i\in I$,
we obtain for every
$A\in\KK(X)$
\[
 A\subseteq\OpenIntersection{U}{I}\iff \MapValue{\ExtendedMap{J}}{A}\subseteq\OpenIntersection{V}{I}.
\]
Use \eqref{eq:contain-prob} and \eqref{eq:intersection-product} with
$\JointEvent{X}$
and
$\{U_i\}_{i<k}$
to define
$\JointContainment{\JointEvent{X}},\IntersectionProduct{\JointEvent{X}}$,
and with
$\JointEvent{Y}$
and
$\{V_i\}_{i<k}$
to define
$\JointContainment{\JointEvent{Y}},\IntersectionProduct{\JointEvent{Y}}$.
Since
$\ExtendedMap{J}$
is a bijection fixing the empty set,
$A=\EmptySet$
and
$\MapValue{\ExtendedMap{J}}{A}=\EmptySet$
are equivalent.
Applying these equivalences to the zeroth coordinate,
we obtain
\[
 \begin{aligned}
 \DirectImage{(\ProductMap{\ExtendedMap{J}}{m})}
 \bigl(\JointEvent{X}\cap\{\Coord{X}{0}\subseteq\OpenIntersection{U}{I}\}\bigr)
 &=\JointEvent{Y}\cap\{\Coord{Y}{0}\subseteq\OpenIntersection{V}{I}\},\\
 \DirectImage{(\ProductMap{\ExtendedMap{J}}{m})}
 \bigl(\JointEvent{X}\cap\{\Coord{X}{0}=\EmptySet\}\bigr)
 &=\JointEvent{Y}\cap\{\Coord{Y}{0}=\EmptySet\}.
 \end{aligned}
\]
Since
$(\ProductMap{\ExtendedMap{J}}{m})\Pushforward\PP{X}{m}=\PP{Y}{m}$,
comparing the probabilities of the respective events yields
\begin{align}
 \JointContainment{\JointEvent{X}}(\OpenIntersection{U}{I})&=\JointContainment{\JointEvent{Y}}(\OpenIntersection{V}{I}),\label{eq:intersection-law}\\
 \JointContainment{\JointEvent{X}}(\EmptySet)&=\JointContainment{\JointEvent{Y}}(\EmptySet).\label{eq:empty-law}
\end{align}
Take
$I=\EmptySet$
in \eqref{eq:intersection-law}.
Since
$\Coord{X}{0}\subseteq X$
and
$\Coord{Y}{0}\subseteq Y$
always hold,
we obtain
$\PP{X}{m}(\JointEvent{X})=\PP{Y}{m}(\JointEvent{Y})$.
The equality \eqref{eq:empty-law} concerns the joint probabilities obtained by requiring in addition that the zeroth coordinate be empty.

Applying \eqref{eq:intersection-law} to each factor in \eqref{eq:intersection-product},
we obtain
\[
 \IntersectionProduct{\JointEvent{X}}(X)
 =\prod_I\JointContainment{\JointEvent{X}}(\OpenIntersection{U}{I})^{(-1)^{\Card(I)}}
 =\prod_I\JointContainment{\JointEvent{Y}}(\OpenIntersection{V}{I})^{(-1)^{\Card(I)}}
 =\IntersectionProduct{\JointEvent{Y}}(Y).
\]
Here the products range over all
$I\subseteq\{0,\ldots,k-1\}$.

For
$Z=X,Y$,
put
\[
 \AvoidanceFamily{Z}=\{A\in\KK(Z)\mid A\cap \PairImage{Z}=\EmptySet\}.
\]
Since
$\PairImage{Z}$
is open,
\eqref{eq:marktop} implies that
$\AvoidanceFamily{Z}=\KK(Z\setminus \PairImage{Z})$
is closed.
By Lemma~\ref{lem:cover},
for each
$(U,V)\in\OpenPairs$
we can choose an index
$i<k$
such that
$U\subseteq U_i$
and
$V\subseteq V_i$.
Hence \eqref{eq:cover} holds on both sides.
The family
$\OpenFamily_X$
with the sequence
$\{U_i\}_{i<k}$
and the family
$\OpenFamily_Y$
with the sequence
$\{V_i\}_{i<k}$
thus satisfy the hypotheses of Proposition~\ref{prop:ratio}.
Applying \eqref{eq:avoid} for
$Z=X,Y$,
we obtain
\[
 \PP{Z}{m}(\JointEvent{Z},\ \Coord{Z}{0}\in\AvoidanceFamily{Z})
 =\JointContainment{\JointEvent{Z}}(\EmptySet)\IntersectionProduct{\JointEvent{Z}}(Z).
\]
Combining this equality with \eqref{eq:empty-law} and
$\IntersectionProduct{\JointEvent{X}}(X)=\IntersectionProduct{\JointEvent{Y}}(Y)$,
we obtain
\begin{equation}\label{eq:one}
 \PP{X}{m}(\JointEvent{X},\ \Coord{X}{0}\in\AvoidanceFamily{X})=\PP{Y}{m}(\JointEvent{Y},\ \Coord{Y}{0}\in\AvoidanceFamily{Y}).
\end{equation}

In particular,
taking
$m=1$
and imposing no conditions,
so that
$\JointEvent{Z}=\KK(Z)$,
we obtain
$\HypLaw{X}(\AvoidanceFamily{X})=\HypLaw{Y}(\AvoidanceFamily{Y})$.
This value is at least
$\HypLaw{X}(\{\EmptySet\})$
and is therefore positive.
Put
\[
 \TailLaw{Z}=\HypLaw{Z},\qquad \FirstLaw{Z}=\frac{\RestrictedMeasure{\HypLaw{Z}}{\AvoidanceFamily{Z}}}{\HypLaw{Z}(\AvoidanceFamily{Z})}.
\]
Take any positive integer
$m$
and for each
$i<m$
take a Borel set
$\HypFamily_i\subseteq\KK(Z)$.
Then
\[
 \begin{aligned}
 \JointLaw{Z}{m}\Bigl(\prod_{i<m}\HypFamily_i\Bigr)
 &=\frac{\HypLaw{Z}(\HypFamily_0\cap\AvoidanceFamily{Z})}
         {\HypLaw{Z}(\AvoidanceFamily{Z})}
     \prod_{0<i<m}\HypLaw{Z}(\HypFamily_i)\\
 &=\frac{\PP{Z}{m}\bigl(\prod_{i<m}\HypFamily_i,\,
                  \Coord{Z}{0}\in\AvoidanceFamily{Z}\bigr)}
         {\HypLaw{Z}(\AvoidanceFamily{Z})}.
 \end{aligned}
\]
Here for
$m=1$
we take the empty product to be
$1$.
As in the proof of Lemma~\ref{lem:split},
the products of Borel sets generate the Borel
$\sigma$-algebra of
$\KK(Z)^m$.
Since the family of such products is closed under finite intersections,
uniqueness of probability measures implies that for every Borel set
$\mathscr D\subseteq\KK(Z)^m$
we have
\[
 \JointLaw{Z}{m}(\mathscr D)
 =\frac{\PP{Z}{m}\bigl(\mathscr D\cap\{\Coord{Z}{0}\in\AvoidanceFamily{Z}\}\bigr)}
 {\HypLaw{Z}(\AvoidanceFamily{Z})}.
\]
Take
$\mathscr D=\JointEvent{Z}$.
For
$Z=X,Y$,
the numerators are equal by \eqref{eq:one} and the denominators have the same positive value.
Thus \eqref{eq:first} holds for the product measures obtained by conditioning only the zeroth coordinate on
$\AvoidanceFamily{Z}$.

Let
$x\notin\PairImage{X}$.
By Proposition~\ref{prop:row} we have
$\yoopenball{x}{\MaxRadius}{d}\cap\PairImage{X}=\EmptySet$.
Since the distance from
$\{x\}$
to
$\EmptySet$
exceeds
$\MaxRadius$,
Proposition~\ref{prop:reach} implies
$\ExtendedHypBall{\{x\}}{\MaxRadius}{d}\subseteq\AvoidanceFamily{X}$.
Thus for each
$0<s<\MaxRadius$,
by the full support of
$\HypLaw{X}$
we obtain
\[
 \FirstLaw{X}(\ExtendedHypBall{\{x\}}{s}{d})
 =\frac{\HypLaw{X}(\ExtendedHypBall{\{x\}}{s}{d})}{\HypLaw{X}(\AvoidanceFamily{X})}>0.
\]
Hence
$\{x\}\in\supp\FirstLaw{X}$.
Since
$\AvoidanceFamily{Y}$
is closed and
$\FirstLaw{Y}(\AvoidanceFamily{Y})=1$,
we have
$\supp\FirstLaw{Y}\subseteq\AvoidanceFamily{Y}$.
Applying Theorem~\ref{lem:law} to
$P=\{x\}$,
we obtain
$T\in\Js(L)$
such that
$\PrescribedPairs\subseteq\SubspacePairs{T}$
and
$\SingletonImage{T}{x}\in\AvoidanceFamily{Y}$.
\end{proof}
\section{Comparison of separation numbers and surjectivity of both projections}\label{sec:growth}
Let
$\MaxRadius=\max L$
and
$J\in\Js(L)$
and assume that
$\SubspacePairs{J}$
is a maximal element of
$\{\SubspacePairs{T}\mid T\in\Js(L)\}$.
In this section we prove by contradiction that both projections of
$\PairRel{\MaxRadius}{J}$
are surjective (Theorem~\ref{thm:good}).
For the sake of contradiction,
suppose that one projection fails to be surjective.
In the topological sum
\[
 \OutsidePoints=(X\setminus\PairImage{X}(J,\MaxRadius))\sqcup(Y\setminus\PairImage{Y}(J,\MaxRadius))
\]
we choose a nonempty compact set
$\MaximalPoints$
with the following property.
For each
$p\in\MaximalPoints$
we can apply Proposition~\ref{prop:outside} to
$J$
or
$J^{-1}$
to choose a homeomorphism
$\PointMap{p}$
from the hyperspace on the side containing
$p$
onto the other hyperspace such that
$\PointImage{p}=\SingletonImage{\PointMap{p}}{p}\subseteq\MaximalPoints$.

Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space and let
$0<b<\MaxRadius$
and
$n\in\Nzero$.
For each
$A\in\CompactHyperspace(Z)$,
put
\[
 \BallClosure{b}(A)=\cl_{\CompactHyperspace(Z)}\HypBall{A}{b}{h},\qquad
 \PackingNumber{b}{n}(A)=\SepNum{\TestRadius{n}}{\BallClosure{b}(A)}.
\]
These equalities define
$\BallClosure{b}$
and
$\PackingNumber{b}{n}$.
For each
$z\in Z$,
write
$\BaseBallClosure{b}(z)=\cl_Z\yoopenball{z}{b}{h}$.
Since we regard
$X$
and
$Y$
as disjoint in Section~\ref{sec:intro},
we compute
$\PackingNumber{b}{n}(A)$
using
$\HausdorffDistance{d}$
when
$A\subseteq X$
and
$\HausdorffDistance{e}$
when
$A\subseteq Y$.

We choose a radius
$b\in L\cap(0,\MaxRadius)$
and an index
$n\in\Nzero$
common to all points of
$\MaximalPoints$
and prove that for each
$p\in\MaximalPoints$
there exists
$u\in\PointImage{p}$
such that
\[
 \PackingNumber{b}{n}(\{p\})=\PackingNumber{b}{n}(\PointImage{p})
 \ge \PackingNumber{b}{n}(\{u\})+1.
\]
We use Proposition~\ref{prop:weight} for the equality and Proposition~\ref{prop:uniform} for the inequality.
Since
$u\in\MaximalPoints$,
this contradicts the fact that the function
$p\mapsto\PackingNumber{b}{n}(\{p\})$
takes positive integer values and hence attains its minimum on
$\MaximalPoints$.

\subsection{Separation numbers of closures of open balls and the case of finite sets}
We first prove that for
$b\in L\cap(0,\MaxRadius)$
the quantity
$\PackingNumber{b}{n}$
is preserved by every member of
$\Js(L)$.
We then find conditions on a finite set
$A$
under which there exists
$y\in A$
such that for all sufficiently large
$n$
we have
$\PackingNumber{b}{n}(A)>\PackingNumber{b}{n}(\{y\})$.

\begin{proposition}\label{prop:weight}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces.
Let
$L\subseteq(0,\infty)$
be countable and assume that this set and the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy conditions~\eqref{cond:below} and \eqref{cond:radii}.
Let
$\MaxRadius=\max L$,
$b\in L\cap(0,\MaxRadius)$,
and
$J\in\Js(L)$.
Then for every
$A\in\CompactHyperspace(X)$
and every
$n\in\Nzero$
we have
\[
 \PackingNumber{b}{n}(\MapValue{J}{A})=\PackingNumber{b}{n}(A).
\]
In particular,
if
$A=\{x\}$,
then the right-hand side is the
$\TestRadius{n}$-separation number of
$\CompactHyperspace(\BaseBallClosure{b}(x))$.
\end{proposition}
\begin{proof}
Applying \eqref{eq:tests} at radius
$b$
and using the fact that
$J$
is a homeomorphism,
we obtain
\[
 \DirectImage{J}(\BallClosure{b}(A))
 =\cl_{\CompactHyperspace(Y)}\DirectImage{J}(\HypBall{A}{b}{d})
 =\BallClosure{b}(\MapValue{J}{A}).
\]
Since
$\TestRadius{n}\in L$,
for all
$B,C\in\BallClosure{b}(A)$
we have by \eqref{eq:tests}
\[
 \HausdorffDistance{d}(B,C)\ge\TestRadius{n}
 \iff\HausdorffDistance{e}(\MapValue{J}{B},\MapValue{J}{C})\ge\TestRadius{n}.
\]
Thus both
$J$
and
$J^{-1}$
take every
$\TestRadius{n}$-separated set to an
$\TestRadius{n}$-separated set of the same cardinality.
Hence the two separation numbers are equal.

We compute the right-hand side for a singleton.
Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space and let
$z\in Z$.
For every
$0<b<\MaxRadius$
we have
\begin{equation}\label{eq:ball-closure}
 \BallClosure{b}(\{z\})=\CompactHyperspace(\BaseBallClosure{b}(z)).
\end{equation}
Indeed,
by Proposition~\ref{prop:reach} we have
$\HypBall{\{z\}}{b}{h}=\CompactHyperspace(\yoopenball{z}{b}{h})$.
Take closures on both sides and apply \eqref{eq:marktop}.
Applying \eqref{eq:ball-closure} to
$\MetricSpace{X}{d}$
and
$x$
proves the assertion.
\end{proof}

To compare separation numbers for a finite set
$A$,
we choose
$y\in A$
and map an
$\TestRadius{n}$-separated subset of
$\BallClosure{b}(\{y\})$
into
$\BallClosure{b}(A)$
by adjoining the same finite set to each of its members.
We then add one more member to the resulting separated set.
For this construction we use the following two conditions on
$A\in\CompactHyperspace(Z)$
\begin{align}
 \inf_{w\in Z}\HausdorffDistance{h}(A,\{w\})&\ge \MaxRadius,\label{eq:nosingle}\\
 \HypBall{A}{b}{h}\setminus\{A\}&\ne\EmptySet.\label{eq:nontrivial-ball}
\end{align}

\begin{lemma}\label{lem:finite-growth}
Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space and let
$0<b<\MaxRadius=\max L$.
Let the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy condition~\eqref{cond:radii}.
If a finite set
$A\in\CompactHyperspace(Z)$
satisfies \eqref{eq:nosingle} and \eqref{eq:nontrivial-ball},
then there exist
$y\in A$
and
$n_0\in\Nzero$
such that for every
$n\ge n_0$
we have
$\PackingNumber{b}{n}(A)\ge \PackingNumber{b}{n}(\{y\})+1$.
\end{lemma}
\begin{proof}
By \eqref{eq:nontrivial-ball} we can take distinct elements
$C,D$
of
$\HypBall{A}{b}{h}$.
Interchanging them if necessary,
take
$v\in D\setminus C$.
By \eqref{eq:nosingle} we have
$\max_{z\in A}h(v,z)=\HausdorffDistance{h}(A,\{v\})\ge \MaxRadius$,
so we can choose
$a\in A$
such that
$h(v,a)\ge \MaxRadius$.
The family
\[
 \{\BaseBallClosure{b}(z)\mid z\in A,\ \BaseBallClosure{b}(z)\subseteq \BaseBallClosure{b}(a)\}
\]
is finite and contains
$\BaseBallClosure{b}(a)$.
Thus we can take a minimal element
$\BaseBallClosure{b}(y)$
of this family with respect to inclusion.

Take any
$z\in A$
such that
$\BaseBallClosure{b}(z)\ne\BaseBallClosure{b}(y)$.
If
$\yoopenball{z}{b}{h}\subseteq\BaseBallClosure{b}(y)$,
taking closures yields
$\BaseBallClosure{b}(z)\subseteq\BaseBallClosure{b}(y)\subseteq\BaseBallClosure{b}(a)$,
contrary to minimality.
Thus for each such
$z$
we can take
$v_z\in\yoopenball{z}{b}{h}\setminus\BaseBallClosure{b}(y)$.
Put
\[
          V=\{v\}\cup\{v_z\mid z\in A,\ \BaseBallClosure{b}(z)\ne \BaseBallClosure{b}(y)\}.
\]
Since
$b<\MaxRadius$,
we have
$v\notin \BaseBallClosure{b}(a)$,
so that
$V\cap \BaseBallClosure{b}(y)=\EmptySet$.

For each
$z\in A$
satisfying
$\BaseBallClosure{b}(z)=\BaseBallClosure{b}(y)$,
the set
$\yoopenball{z}{b}{h}$
is open and dense in
$\BaseBallClosure{b}(y)$
in the relative topology.
Thus
\[
 O=\bigcap_{\substack{z\in A\\\BaseBallClosure{b}(z)=\BaseBallClosure{b}(y)}}
          \yoopenball{z}{b}{h}
\]
is a finite intersection of dense open sets,
and
$\cl_Z O=\BaseBallClosure{b}(y)$.
Take
$B\in\CompactHyperspace(O)$.
For each
$z\in A$,
the ball
$\yoopenball{z}{b}{h}$
contains
$B$
if its closure equals
$\BaseBallClosure{b}(y)$
and contains
$v_z$
otherwise.
Thus
$A\subseteq\setopen{B\cup V}{b}{h}$.
Since
$y\in A$,
we have
$B\subseteq O\subseteq\yoopenball{y}{b}{h}\subseteq\setopen{A}{b}{h}$.
Moreover,
$v\in D\subseteq\setopen{A}{b}{h}$,
and each
$v_z$
belongs to
$\yoopenball{z}{b}{h}$.
Hence
$V\subseteq\setopen{A}{b}{h}$.
By \eqref{eq:reach} we have
$B\cup V\in\HypBall{A}{b}{h}$.

Define a map
$\CompactHyperspace(Z)\to\CompactHyperspace(Z)$
by
$B\mapsto B\cup V$.
For all
$B,F\in\CompactHyperspace(Z)$
we have
$\HausdorffDistance{h}(B\cup V,F\cup V)\le\HausdorffDistance{h}(B,F)$,
so this map is continuous.
By \eqref{eq:marktop} and \eqref{eq:ball-closure} we have
\[
 \cl_{\CompactHyperspace(Z)}\CompactHyperspace(O)
 =\CompactHyperspace(\cl_Z O)
 =\CompactHyperspace(\BaseBallClosure{b}(y))=\BallClosure{b}(\{y\}).
\]
Thus
\[
             B\in\BallClosure{b}(\{y\})\quad\Longrightarrow\quad B\cup V\in\BallClosure{b}(A).
\]

Since
$V$
is finite and disjoint from
$\BaseBallClosure{b}(y)$
and since
$v\notin C$,
there exists
$n_0\in\Nzero$
such that for every
$n\ge n_0$
we have
\[
 \TestRadius{n}<\min\{h(v,C),\min_{p\in V}h(p,\BaseBallClosure{b}(y))\}.
\]
Take any
$n\ge n_0$.
In
$\BallClosure{b}(\{y\})$
take an
$\TestRadius{n}$-separated set
$\SeparatedFamily$
of cardinality
$\PackingNumber{b}{n}(\{y\})$.
By \eqref{eq:adjoin} and the inequality
$\HausdorffDistance{h}(B\cup V,C)\ge h(v,C)$,
the set
$\{B\cup V\mid B\in\SeparatedFamily\}\cup\{C\}$
is an
$\TestRadius{n}$-separated subset of
$\BallClosure{b}(A)$
of cardinality
$\Card(\SeparatedFamily)+1$.
\end{proof}

\subsection{A uniform comparison for compact sets}
In Lemma~\ref{lem:finite-growth} the inequality holds for all
$n\ge n_0$,
where
$n_0$
may depend on the finite set
$A$.
Here we fix
$b$
and choose a common threshold
$n_0$
for all compact sets
$A$
satisfying \eqref{eq:nosingle} and \eqref{eq:nontrivial-ball} (Proposition~\ref{prop:uniform}).
We first treat the case in which a neighborhood of some point of
$A$
contains an
$\TestRadius{n}$-separated set of sufficiently large cardinality.
Using a finite open cover of
$Z$,
we reduce the remaining possibilities for
$A$
to finitely many finite sets,
to which Lemma~\ref{lem:finite-growth} applies.

\begin{lemma}\label{lem:double}
Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space and let
$0<b<\MaxRadius=\max L$.
Let the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy condition~\eqref{cond:radii}.
Put
$\LocalRadius{b}=\min\{b/8,(\MaxRadius-b)/2\}$.
There exists a positive integer
$\PointCount{b}$
depending only on
$\MetricSpace{Z}{h}$
and
$b$
with the following property.
Let
$A\in\CompactHyperspace(Z)$,
$u,a\in A$,
and
$n\in\Nzero$.
Assume that
\[
 h(u,a)\ge\MaxRadius,\qquad \TestRadius{n}<\LocalRadius{b}
\]
and that
$\yoopenball{u}{\LocalRadius{b}}{h}$
contains an
$\TestRadius{n}$-separated set of cardinality
$\PointCount{b}$.
Then
\[
                 \PackingNumber{b}{n}(A)\ge 2 \PackingNumber{b}{n}(\{a\}).
\]
\end{lemma}
\begin{proof}
Fix a finite
$b/8$-net
$W$
in
$Z$
and put
$\PointCount{b}=2^{\Card(W)+1}$.
Take
$A,u,a,n$
as in the hypotheses of the lemma.
In the open ball
$\yoopenball{u}{\LocalRadius{b}}{h}$
choose
$\PointCount{b}$
points
$v_0,\ldots,v_{\PointCount{b}-1}$
such that for all distinct
$j,k<\PointCount{b}$
we have
$h(v_j,v_k)\ge\TestRadius{n}$.
By Lemma~\ref{lem:separation} and \eqref{eq:ball-closure},
in
$\CompactHyperspace(\BaseBallClosure{b}(a))$
we can take an
$\TestRadius{n}$-separated set
$\SeparatedFamily$
of cardinality
$\PackingNumber{b}{n}(\{a\})$.
Define a map
$\Xi$
from
$\SeparatedFamily$
to the power set of
$W$
by setting,
for every
$B\in\SeparatedFamily$,
\[
 \SelectedNet{B}=\{p\in W\mid h(p,A)<b/8,\ h(p,B\cup\{u\})\ge b/4\}.
\]
Since
$\SelectedNet{B}$
has at most
$2^{\Card(W)}$
possible values,
there exists
$\CommonNet\subseteq W$
such that
\[
 \CommonSubfamily=\{B\in\SeparatedFamily\mid \SelectedNet{B}=\CommonNet\},\qquad
 \Card(\CommonSubfamily)\ge 2^{-\Card(W)}\Card(\SeparatedFamily).
\]
By our choice of
$\PointCount{b}=2^{\Card(W)+1}$,
we have
\[
 \PointCount{b}\Card(\CommonSubfamily)
 \ge \PointCount{b}\,2^{-\Card(W)}\Card(\SeparatedFamily)=2\Card(\SeparatedFamily).
\]
Thus it suffices to assign to each pair
$(B,j)$
with
$B\in\CommonSubfamily$
and
$j<\PointCount{b}$
an element of
$\BallClosure{b}(A)$
so that the elements assigned to two distinct pairs are at distance at least
$\TestRadius{n}$.

For each
$j<\PointCount{b}$,
put
$V_j=\CommonNet\cup\{v_j\}$.
Define a map
$\CommonSubfamily\times\{0,\ldots,\PointCount{b}-1\}\to\CompactHyperspace(Z)$
by
$(B,j)\mapsto B\cup V_j$.
Take any
$B\in\CommonSubfamily$
and
$j<\PointCount{b}$.
We prove that
$B\cup V_j\in\BallClosure{b}(A)$.
Since
$B\subseteq\BaseBallClosure{b}(a)$,
$a,u\in A$,
$\CommonNet=\SelectedNet{B}$,
and
$h(u,v_j)<\LocalRadius{b}$,
we have
$B\cup V_j\subseteq \BaseBallClosure{b}(a)\cup\setopen{A}{b}{h}\subseteq\cl_Z\setopen{A}{b}{h}$.
For each
$z\in A$
choose
$p\in W$
such that
$h(z,p)<b/8$.
If
$p\in \CommonNet$,
then
$h(z,B\cup V_j)<b/8$.
If
$p\notin \CommonNet$,
then
$h(p,A)\le h(p,z)<b/8$.
Since
$p\notin \SelectedNet{B}$,
this implies
$h(p,B\cup\{u\})<b/4$.
Thus
\[
     h(z,B\cup V_j)\le h(z,p)+h(p,B\cup\{u\})+h(u,v_j)
                      < b/8+b/4+\LocalRadius{b}<b.
\]
In both cases
$h(z,B\cup V_j)<b$,
and by compactness of
$A$
we have
$\max_{z\in A}h(z,B\cup V_j)<b$.
Since
$B\cup V_j\subseteq\cl_Z\setopen{A}{b}{h}$,
by \eqref{eq:marktop} we can choose a sequence
$\{B_i\}_{i\in\Nzero}$
in
$\CompactHyperspace(\setopen{A}{b}{h})$
converging to
$B\cup V_j$.
By the preceding strict inequality and the estimate
\[
 \max_{z\in A}h(z,B_i)\le
    \max_{z\in A}h(z,B\cup V_j)+\HausdorffDistance{h}(B\cup V_j,B_i)
\]
we have
$\max_{z\in A}h(z,B_i)<b$
for all sufficiently large
$i$.
By \eqref{eq:reach} we obtain
$B_i\in\HypBall{A}{b}{h}$
and hence
$B\cup V_j\in\BallClosure{b}(A)$.

Next fix
$j$
and vary
$B$.
If
$p\in\BaseBallClosure{b}(a)$,
then
$h(a,p)\le b$.
Thus by
$h(u,a)\ge\MaxRadius$,
$h(v_j,u)<\LocalRadius{b}$,
and the triangle inequality,
for each
$j<\PointCount{b}$
we have
\[
            h(v_j,\BaseBallClosure{b}(a))\ge \MaxRadius-b-\LocalRadius{b}\ge\LocalRadius{b}>\TestRadius{n}.
\]
For every
$j<\PointCount{b}$,
$B\in\CommonSubfamily$,
and
$p\in \CommonNet=\SelectedNet{B}$
we have
\[
             h(p,B)\ge b/4,\qquad h(p,v_j)\ge b/4-\LocalRadius{b}\ge\LocalRadius{b}.
\]
Since
$B\subseteq\BaseBallClosure{b}(a)$,
we also have
$h(v_j,B)\ge\LocalRadius{b}$.
Thus for every
$j<\PointCount{b}$
and every
$v\in V_j$
we have
$h(v,B)\ge \TestRadius{n}$.
By \eqref{eq:adjoin} the family
$\{B\cup V_j\mid B\in\CommonSubfamily\}$
is an
$\TestRadius{n}$-separated set of cardinality
$\Card(\CommonSubfamily)$.

Finally,
let
$j,k<\PointCount{b}$
with
$j\ne k$
and take
$B,C\in\CommonSubfamily$.
The distance from
$v_j$
to every point of
$C$
and every point of
$\CommonNet$
is at least
$\LocalRadius{b}$,
so
$h(v_j,C\cup\CommonNet)\ge\LocalRadius{b}$.
By assumption
$h(v_j,v_k)\ge \TestRadius{n}$.
Thus
\[
  \HausdorffDistance{h}(B\cup V_j,C\cup V_k)\ge h(v_j,C\cup V_k)\ge \TestRadius{n}.
\]
Hence
\[
 \PackingNumber{b}{n}(A)\ge \PointCount{b}\Card(\CommonSubfamily)\ge 2\Card(\SeparatedFamily)=2\PackingNumber{b}{n}(\{a\}).
\]
\end{proof}

\begin{proposition}\label{prop:uniform}
Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space and let
$0<b<\MaxRadius=\max L$.
Let
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy condition~\eqref{cond:radii}.
There exists
$n_0\in\Nzero$
with the following property.
For every
$n\ge n_0$
and every
$A\in\CompactHyperspace(Z)$
satisfying \eqref{eq:nosingle} and \eqref{eq:nontrivial-ball},
there exists
$y\in A$
such that
\[
              \PackingNumber{b}{n}(A)\ge \PackingNumber{b}{n}(\{y\})+1.
\]
\end{proposition}
\begin{proof}
Take
$\LocalRadius{b},\PointCount{b}$
as in Lemma~\ref{lem:double}.
Choose a finite cover
$\FineCover$
of
$Z$
by nonempty open sets of diameter less than
$\LocalRadius{b}$.
Put
\[
                  \SmallCoverUnion{\PointCount{b}}=\bigcup\{V\in\FineCover\mid \Card(V)<\PointCount{b}\}.
\]
This set is finite since it is a finite union of finite sets.
For each
$V\in\FineCover$
with
$\Card(V)\ge \PointCount{b}$,
choose
$W_V\subseteq V$
such that
$\Card(W_V)=\PointCount{b}$.
If
$\Card(V)<\PointCount{b}$,
put
$W_V=\EmptySet$.
Set
\[
 \delta=\min\bigl(\{\LocalRadius{b}\}\cup
  \{h(v,w)\mid V\in\FineCover,\ v,w\in W_V,\ v\ne w\}\bigr).
\]
Then
$\delta>0$.
If no
$V$
contains
$\PointCount{b}$
distinct points,
we have
$\delta=\LocalRadius{b}$.
Since
$\TestRadius{n}\to0$,
we can choose
$n_0\in\Nzero$
such that for every
$n\ge n_0$
we have
$\TestRadius{n}<\delta$.
Only finitely many subsets of
$\SmallCoverUnion{\PointCount{b}}$
satisfy \eqref{eq:nosingle} and \eqref{eq:nontrivial-ball}.
Increasing
$n_0$
if necessary,
we may assume that the inequality in Lemma~\ref{lem:finite-growth} holds for all of them whenever
$n\ge n_0$.

We treat the remaining case.
Let
$n\ge n_0$
and take
$A\in\CompactHyperspace(Z)$
satisfying the hypotheses but not contained in
$\SmallCoverUnion{\PointCount{b}}$.
Take
$u\in A\setminus \SmallCoverUnion{\PointCount{b}}$.
Since
$A$
is compact,
setting
$w=u$
in \eqref{eq:nosingle} yields
\[
 \max_{z\in A}h(u,z)=\HausdorffDistance{h}(A,\{u\})\ge\MaxRadius.
\]
Thus we can choose
$a\in A$
such that
$h(u,a)\ge\MaxRadius$.
Each
$V\in\FineCover$
containing
$u$
satisfies
$\Card(V)\ge \PointCount{b}$
and
$V\subseteq\yoopenball{u}{\LocalRadius{b}}{h}$.
For any such
$V$,
the distance between any two distinct points of
$W_V$
is at least
$\delta$.
Hence by Lemmas~\ref{lem:double} and \ref{lem:separation} we obtain
\[
       \PackingNumber{b}{n}(A)\ge2\PackingNumber{b}{n}(\{a\})\ge\PackingNumber{b}{n}(\{a\})+1.
\]
\end{proof}

\subsection{Open balls centered at images of singletons}
Let
$T\in\Js(L)$
and
$x\in X$
and put
$D=\SingletonImage{T}{x}$.
To find
$b\in L\cap(0,\MaxRadius)$
such that
$D$
satisfies \eqref{eq:nontrivial-ball},
it suffices to find
$z\in X$
such that
$0<d(x,z)<\MaxRadius$.
Indeed,
by condition~\eqref{cond:below} we can choose
$b\in L$
such that
$d(x,z)<b<\MaxRadius$.
Then \eqref{eq:tests} and the injectivity of
$T$
imply
$\SingletonImage{T}{z}\in\HypBall{D}{b}{e}\setminus\{D\}$.

We first examine open balls consisting of a single point.
Next let
$y\in D$
and
$D\ne\{y\}$.
Assume that
$\SubspacePairs{T}$
is a maximal element of
$\{\SubspacePairs{J}\mid J\in\Js(L)\}$
and that for each member
$(U,V)$
of
$\SubspacePairs{T}$
the conditions
$x\in U$
and
$y\in V$
are equivalent.
We fix the zeroth coordinates at
$\{x\}$
and
$\{y\}$,
respectively,
and apply Theorem~\ref{lem:law} to prove the existence of such a point
$z$
(Proposition~\ref{prop:anchor}).

\begin{lemma}\label{lem:isolated}
Let
$\MetricSpace{Z}{h}$
be a nonempty compact metric space and let
$\MaxRadius>0$
and
$D\in\CompactHyperspace(Z)$.
If
$\HypBall{D}{\MaxRadius}{h}=\{D\}$,
then for every
$y\in D$
we have
$\yoopenball{y}{\MaxRadius}{h}=\{y\}$.
\end{lemma}
\begin{proof}
Take a finite
$\MaxRadius$-net
$W\subseteq D$
in
$D$.
Since \eqref{eq:reach} implies
$W\in\HypBall{D}{\MaxRadius}{h}$,
the set
$D=W$
is finite.
Take
$y\in D$
and
$v\in\yoopenball{y}{\MaxRadius}{h}$.
Since
$D\cup\{v\}\in\HypBall{D}{\MaxRadius}{h}$,
we have
$v\in D$.
If
$v\ne y$,
then
$D\setminus\{y\}$
is a nonempty finite set and
\[
 \HausdorffDistance{h}(D\setminus\{y\},D)
      =h(y,D\setminus\{y\})\le h(y,v)<\MaxRadius.
\]
This contradicts the hypothesis.
Hence
$v=y$.
\end{proof}

\begin{proposition}\label{prop:anchor}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces.
Let
$L\subseteq(0,\infty)$
be countable and assume that this set and the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy conditions~\eqref{cond:below} and \eqref{cond:radii}.
Let
$\MaxRadius=\max L$,
$T\in\Js(L)$,
$x\in X$,
$D=\SingletonImage{T}{x}$,
and
$y\in D$.
Assume that
$\SubspacePairs{T}$
is a maximal element of
$\{\SubspacePairs{J}\mid J\in\Js(L)\}$
and that for every
$(U,V)\in\SubspacePairs{T}$
we have
$x\in U\iff y\in V$.
If
$D\ne\{y\}$,
then there exists
$z\in X$
such that
$0<d(x,z)<\MaxRadius$.
\end{proposition}
\begin{proof}
Assume that
$D\ne\{y\}$.
For the sake of contradiction,
suppose that
$\yoopenball{x}{\MaxRadius}{d}=\{x\}$.
By Proposition~\ref{prop:reach} and \eqref{eq:tests} we have
\[
       \HypBall{D}{\MaxRadius}{e}=\DirectImage{T}(\CompactHyperspace(\yoopenball{x}{\MaxRadius}{d}))=\{D\}.
\]
By Lemma~\ref{lem:isolated} we have
$\yoopenball{y}{\MaxRadius}{e}=\{y\}$,
and Proposition~\ref{prop:reach} implies
$\HypBall{\{y\}}{\MaxRadius}{e}=\{\{y\}\}$.

Put
$\ResidualFamily=\KK(Y)\setminus\{D,\{y\}\}$
and define
\[
 \TailLaw{Y}=\frac{\RestrictedMeasure{\HypLaw{Y}}{\ResidualFamily}+\DiracProbability_D+\DiracProbability_{\{y\}}}{\HypLaw{Y}(\ResidualFamily)+2}.
\]
Since
$D\ne\{y\}$,
we obtain
\[
 \TailLaw{Y}(\{D\})=\TailLaw{Y}(\{\{y\}\})
 =\frac{1}{\HypLaw{Y}(\ResidualFamily)+2}>0.
\]
Since
$\HypLaw{Y}$
assigns positive mass to every nonempty open set missing these two points,
$\TailLaw{Y}$
has full support.
Put
$\TailLaw{X}=(\ExtendedMap{T}^{-1})\Pushforward\TailLaw{Y}$,
$\FirstLaw{X}=\DiracProbability_{\{x\}}$,
and
$\FirstLaw{Y}=\DiracProbability_{\{y\}}$.
Since
$\ExtendedMap{T}^{-1}$
is a homeomorphism,
$\TailLaw{X}$
also has full support.
Put
$\PrescribedPairs=\SubspacePairs{T}$.
We verify \eqref{eq:first},
the hypothesis of Theorem~\ref{lem:law}.

Take any positive integer
$m$
and any pair
$(\JointEvent{X},\JointEvent{Y})$
of events in \eqref{eq:first}.
For each
$B\in\{D,\{y\}\}$,
on
$\KK(Y)^m$
define a probability measure
$\FixedFirstLaw{Y}{m}{B}$
by
\[
 \FixedFirstLaw{Y}{m}{B}=
 \begin{cases}
  \DiracProbability_B & (m=1),\\
  \DiracProbability_B\otimes\TailLaw{Y}^{\otimes(m-1)} & (m\ge2)
 \end{cases}.
\]
The extension
$\ExtendedMap{T}$
of
$T$
preserves the distance conditions by \eqref{eq:extended-tests}.
It also preserves the conditions on the empty set since it is a bijection fixing
$\EmptySet$.
For every
$n\in\Nzero$
and every
$(U,V)\in\SubspacePairs{T}$,
applying \eqref{eq:stable} with
$r=\TestRadius{n}$
shows that the containment conditions are preserved as well.
Thus
\[
 \DirectImage{(\ProductMap{\ExtendedMap{T}}{m})}(\JointEvent{X})=\JointEvent{Y}.
\]
Since
$\ExtendedMap{T}\Pushforward\FirstLaw{X}=\DiracProbability_D$
and
$\ExtendedMap{T}\Pushforward\TailLaw{X}=\TailLaw{Y}$,
by the definition of product measures we have
\[
 (\ProductMap{\ExtendedMap{T}}{m})\Pushforward\JointLaw{X}{m}=\FixedFirstLaw{Y}{m}{D}.
\]
Hence
\[
 \JointLaw{X}{m}(\JointEvent{X})=\FixedFirstLaw{Y}{m}{D}(\JointEvent{Y}).
\]
Since
$\JointLaw{Y}{m}=\FixedFirstLaw{Y}{m}{\{y\}}$,
it remains to prove that replacing
$D$
by
$\{y\}$
in the zeroth coordinate leaves the probability of
$\JointEvent{Y}$
unchanged.

Take any
$B\in\{D,\{y\}\}$
and consider the conditions involving only the zeroth coordinate when
$\Coord{Y}{0}=B$.
Then
$B$
is nonempty and
$\HypBall{B}{\MaxRadius}{e}=\{B\}$.
For every
$(U,V)\in\SubspacePairs{T}$
and every
$n\in\Nzero$,
by \eqref{eq:hyp-neighborhood} we have
\[
 B\subseteq\setopen{V}{\TestRadius{n}}{e}
 \iff B\in\setopen{\CompactHyperspace(V)}{\TestRadius{n}}{\HausdorffDistance{e}}.
\]
Since
$\TestRadius{n}\le\MaxRadius$,
the only element at distance less than
$\TestRadius{n}$
from
$B$
is
$B$
itself.
Thus the right-hand side is equivalent to
$B\in\CompactHyperspace(V)$,
that is,
$B\subseteq V$.
Since
$D=\SingletonImage{T}{x}$
and
$T$
induces a bijection from
$\CompactHyperspace(U)$
onto
$\CompactHyperspace(V)$,
we have
\[
 D\subseteq V\iff x\in U.
\]
Also,
$\{y\}\subseteq V$
is equivalent to
$y\in V$.
By assumption the conditions
$x\in U$
and
$y\in V$
are equivalent.
Applying the preceding equivalence for
$B=D$
and
$B=\{y\}$
yields
\[
 D\subseteq\setopen{V}{\TestRadius{n}}{e}
 \iff \{y\}\subseteq\setopen{V}{\TestRadius{n}}{e}.
\]
Both choices of
$B$
are nonempty and
$\ExtendedHausdorff{e}(B,B)=0$.
Thus the remaining conditions involving only the zeroth coordinate also have the same truth values.

For every positive integer
$m$
and every
$\JointEvent{Y}$
occurring in \eqref{eq:first},
we claim that
\[
 \FixedFirstLaw{Y}{m}{D}(\JointEvent{Y})
 =\FixedFirstLaw{Y}{m}{\{y\}}(\JointEvent{Y}).
\]
We argue by induction on
$m$.
The case
$m=1$
follows from the preceding argument.
Let
$m\ge2$
and assume the equality for all events of this form on
$m-1$
coordinates.

First assume that no distance condition relates the zeroth coordinate to any other coordinate.
Put
\[
 \begin{aligned}
 \mathscr V&=\{C\in\KK(Y)\mid (C,\EmptySet,\ldots,\EmptySet)\in\JointEvent{Y}\},\\
 \mathscr W&=\{(C_1,\ldots,C_{m-1})\in\KK(Y)^{m-1}\mid
     (\EmptySet,C_1,\ldots,C_{m-1})\in\JointEvent{Y}\}.
 \end{aligned}
\]
Each condition involves either the zeroth coordinate alone or only the remaining coordinates.
The tuple with all coordinates empty satisfies every condition.
Thus
$\mathscr V$
is the set of elements satisfying all conditions on the zeroth coordinate alone,
and
$\mathscr W$
is the set of tuples satisfying all conditions on the remaining coordinates.
Hence
\[
 \JointEvent{Y}=\mathscr V\times\mathscr W,\qquad
 \FixedFirstLaw{Y}{m}{B}(\JointEvent{Y})
 =\MapValue{\ind_{\mathscr V}}{B}\,\TailLaw{Y}^{\otimes(m-1)}(\mathscr W).
\]
Since
$\MapValue{\ind_{\mathscr V}}{D}=\MapValue{\ind_{\mathscr V}}{\{y\}}$,
the desired equality follows.

Next assume that a distance condition relates the zeroth coordinate to another coordinate.
In the notation of Subsection~\ref{sub:paired-events} write
$\JointEvent{Y}=\bigcap_{j<q}\JointEvent{Y,j}$.
Choose
$0<i<m$,
$r\in L$,
and an index
$j_0<q$
such that
\[
 \JointEvent{Y,j_0}=\{\ExtendedHausdorff{e}(\Coord{Y}{0},\Coord{Y}{i})<r\}.
\]
Removing only the condition with index
$j_0$,
put
\[
 \mathscr C=\bigcap_{\substack{j<q\\ j\ne j_0}}\JointEvent{Y,j}.
\]
If
$q=1$,
put
$\mathscr C=\KK(Y)^m$.
Recall that the open ball of radius
$\MaxRadius$
centered at
$B$
in
$\CompactHyperspace(Y)$
consists of its center alone.
Since
$r\le\MaxRadius$
and the distance from
$B$
to the empty set exceeds
$\MaxRadius$,
we have
\[
 \ExtendedHypBall{B}{r}{e}=\{B\}.
\]

Let
$u=(A_a)_{a<m-1}\in\KK(Y)^{m-1}$
and
$C\in\KK(Y)$.
We insert
$C$
at coordinate
$i$.
More precisely,
we define the tuple
$\InsertedTuple{u}{C}\in\KK(Y)^m$
by setting,
for each
$a<m$,
\[
 (\InsertedTuple{u}{C})_a=
 \begin{cases}
 A_a & (0\le a<i),\\
 C & (a=i),\\
 A_{a-1} & (i<a<m)
 \end{cases}.
\]
Fix
$u$
with
$A_0=B$
and define a function
$g_u\colon\KK(Y)\to\{0,1\}$
by
$\MapValue{g_u}{C}=\MapValue{\ind_{\mathscr C}}{\InsertedTuple{u}{C}}$.
Since
$C\mapsto \InsertedTuple{u}{C}$
is continuous and
$\mathscr C$
is a Borel set,
$g_u$
is Borel measurable.
By
$\ExtendedHypBall{B}{r}{e}=\{B\}$,
we obtain
\[
  \int_{\KK(Y)}\ind_{\{\ExtendedHausdorff{e}(B,C)<r\}}\MapValue{g_u}{C}\dd\TailLaw{Y}(C)
          =\TailLaw{Y}(\{B\})\MapValue{g_u}{B}.
\]
Put
\[
 \JointEvent{Y}^{(i)}
 =\{u=(A_a)_{a<m-1}\in\KK(Y)^{m-1}\mid \InsertedTuple{u}{A_0}\in\JointEvent{Y}\}.
\]
In each condition defining
$\JointEvent{Y}$
we replace coordinate
$i$
by the zeroth coordinate.
We then delete coordinate
$i$
and renumber the remaining coordinates in order.
This yields the event just defined.
A distance condition comparing a coordinate with itself can be dropped because the radius is positive.
When
$A_0=B$
we have
$\MapValue{g_u}{B}=\MapValue{\ind_{\JointEvent{Y}^{(i)}}}{u}$.
Under
$\FixedFirstLaw{Y}{m-1}{B}$
the equality
$A_0=B$
holds with probability
$1$.
Thus for the product measure
$\FixedFirstLaw{Y}{m}{B}$,
integrating first in coordinate
$i$
yields
\[
 \begin{aligned}
 \FixedFirstLaw{Y}{m}{B}(\JointEvent{Y})
 &=\int_{\KK(Y)^{m-1}}\TailLaw{Y}(\{B\})\MapValue{\ind_{\JointEvent{Y}^{(i)}}}{u}
      \dd\FixedFirstLaw{Y}{m-1}{B}(u)\\
 &=\TailLaw{Y}(\{B\})\FixedFirstLaw{Y}{m-1}{B}(\JointEvent{Y}^{(i)}).
 \end{aligned}
\]
Even when several distance conditions involve the same pair of coordinates,
the factor
$\TailLaw{Y}(\{B\})$
occurs only once.
The event
$\JointEvent{Y}^{(i)}$
is again defined by conditions of the same form and does not depend on the choice of
$B$.
Since
$\TailLaw{Y}(\{D\})=\TailLaw{Y}(\{\{y\}\})$,
the induction hypothesis implies the desired equality.

This proves \eqref{eq:first}.
Since
$\supp\FirstLaw{X}=\{\{x\}\}$
and
$\supp\FirstLaw{Y}=\{\{y\}\}$,
applying Theorem~\ref{lem:law} with
$P=\{x\}$
yields
$\widetilde T\in\Js(L)$
such that
$\SubspacePairs{T}\subseteq\SubspacePairs{\widetilde T}$
and
$\SingletonImage{\widetilde T}{x}=\{y\}$.
Since
$\SingletonImage{T}{x}=D\ne\{y\}$,
we have
$(\{x\},\{y\})\in\SubspacePairs{\widetilde T}\setminus\SubspacePairs{T}$,
contrary to maximality.
\end{proof}

\subsection{Surjectivity of both projections}
For each point
$p$
of the topological sum
$\OutsidePoints$
at the beginning of this section,
put
$\Incidence(p)=\{(U,V)\in\SubspacePairs{J}\mid p\in U\sqcup V\}$.
Choose a maximal element
$\MaxIncidence$
of
$\{\Incidence(p)\mid p\in\OutsidePoints\}$
and put
$\MaximalPoints=\{p\in\OutsidePoints\mid\Incidence(p)=\MaxIncidence\}$.
For
$x\in\MaximalPoints\cap X$,
the map
$\PointMap{x}$
obtained in Proposition~\ref{prop:outside} satisfies
$\SubspacePairs{\PointMap{x}}=\SubspacePairs{J}$
by maximality of
$\SubspacePairs{J}$.
Applying Proposition~\ref{prop:inclusion} to
$\PointMap{x},J$
in this order,
we verify \eqref{eq:nosingle} for
$\PointImage{x}$.
We use Proposition~\ref{prop:anchor} to prove \eqref{eq:nontrivial-ball}.
Arguing in the same way on the
$Y$
side,
we use the compactness of
$\MaximalPoints$
to choose a common
$b$
and apply Proposition~\ref{prop:uniform}.

\begin{theorem}\label{thm:good}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces.
Let
$L\subseteq(0,\infty)$
be countable and assume that this set and the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy conditions~\eqref{cond:below} and \eqref{cond:radii}.
Let
$\MaxRadius=\max L$
and
$J\in\Js(L)$.
If
$\SubspacePairs{J}$
is a maximal element of
$\{\SubspacePairs{T}\mid T\in\Js(L)\}$,
then
$\PairRel{\MaxRadius}{J}=\{(x,y)\in X\times Y\mid \HausdorffDistance{e}(\SingletonImage{J}{x},\{y\})<\MaxRadius\}$
is a correspondence between
$X$
and
$Y$.
\end{theorem}
\begin{proof}
Put
$\PairImage{X}=\PairImage{X}(J,\MaxRadius)$
and
$\PairImage{Y}=\PairImage{Y}(J,\MaxRadius)$.
We prove that
$\PairImage{X}=X$
and
$\PairImage{Y}=Y$.
For the sake of contradiction,
suppose that the topological sum
\[
                 \OutsidePoints=(X\setminus \PairImage{X})\sqcup(Y\setminus \PairImage{Y})
\]
is nonempty.
Since
$\PairImage{X},\PairImage{Y}$
are open,
$\OutsidePoints$
is compact.
For each
$p\in\OutsidePoints$,
define a subfamily
$\Incidence(p)$
of
$\SubspacePairs{J}$
by
\[
 \Incidence(p)=\{(U,V)\in\SubspacePairs{J}\mid p\in U\sqcup V\}.
\]
For every
$(U,V)\in\SubspacePairs{J}$,
the set
\[
 \{p\in \OutsidePoints\mid (U,V)\in\Incidence(p)\}=\OutsidePoints\cap(U\sqcup V)
\]
is closed in
$\OutsidePoints$.
Since
$\OutsidePoints$
is nonempty and compact,
we can apply Lemma~\ref{lem:maximal} with
$B=\OutsidePoints$
to take a maximal element
$\MaxIncidence$
of
$\{\Incidence(p)\mid p\in \OutsidePoints\}$
and choose
$p_0\in\OutsidePoints$
such that
$\Incidence(p_0)=\MaxIncidence$.
Put
\[
 \MaximalPoints=\{p\in \OutsidePoints\mid\Incidence(p)=\MaxIncidence\}
   =\bigcap_{(U,V)\in\MaxIncidence}\bigl(\OutsidePoints\cap(U\sqcup V)\bigr).
\]
The second equality holds because
$\MaxIncidence\subseteq\Incidence(p)$
implies
$\MaxIncidence=\Incidence(p)$
by maximality.
We have
$(X,Y)\in\MaxIncidence$,
and the right-hand side is an intersection of closed sets containing
$p_0$.
Hence
$\MaximalPoints$
is nonempty and compact.

Let
$x\in \MaximalPoints\cap X$.
By Proposition~\ref{prop:outside} we can choose
$\PointMap{x}\in\Js(L)$
such that
\[
 \SubspacePairs{J}\subseteq\SubspacePairs{\PointMap{x}},\qquad
 \SingletonImage{\PointMap{x}}{x}\subseteq Y\setminus\PairImage{Y}.
\]
Put
$\PointImage{x}=\SingletonImage{\PointMap{x}}{x}$.
By maximality of
$\SubspacePairs{J}$
we have
$\SubspacePairs{\PointMap{x}}=\SubspacePairs{J}$.
Take any
$y\in \PointImage{x}$.
If
$(U,V)\in\Incidence(x)$,
then
$x\in U$.
Since
$\DirectImage{\PointMap{x}}(\CompactHyperspace(U))=\CompactHyperspace(V)$,
we have
$\PointImage{x}\subseteq V$.
Thus
\[
       \MaxIncidence=\Incidence(x)\subseteq\Incidence(y).
\]
By maximality of
$\MaxIncidence$
we have
$\Incidence(y)=\MaxIncidence$.
Hence
$y\in \MaximalPoints$,
and for every
$(U,V)\in\SubspacePairs{\PointMap{x}}$
we have
$x\in U\iff y\in V$.
Since
$y\in\PointImage{x}$
was arbitrary,
$\PointImage{x}\subseteq\MaximalPoints\cap Y$.

Moreover,
applying Proposition~\ref{prop:inclusion} to
$\PointMap{x},J$
in this order,
we obtain
$\PairImage{X}(\PointMap{x},\MaxRadius)\subseteq\PairImage{X}$.
Since
$x\notin\PairImage{X}$,
for every
$v\in Y$
we have
\[
 \HausdorffDistance{e}(\PointImage{x},\{v\})\ge \MaxRadius.
\]
In particular,
for the point
$y\in \PointImage{x}$
chosen above we have
$\PointImage{x}\ne\{y\}$.
Applying Proposition~\ref{prop:anchor} to
$\PointMap{x},x,y$,
we can take
$z\in X$
such that
$0<d(x,z)<\MaxRadius$.

Next interchange
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
and use
$J^{-1}$.
By \eqref{eq:tests} we have
\[
 \PairRel{\MaxRadius}{J^{-1}}
 =\{(y,x)\mid (x,y)\in\PairRel{\MaxRadius}{J}\},
\]
so
$\OutsidePoints$
remains unchanged.
Taking inverses is a bijection between the two families of maps.
Swapping the coordinates of each pair preserves inclusion between families of pairs.
Applying this operation to
$\SubspacePairs{J}$,
we see that
$\SubspacePairs{J^{-1}}$
is also maximal.
For each
$p\in\OutsidePoints$
the corresponding family becomes
$\{(V,U)\mid(U,V)\in\Incidence(p)\}$.
Taking
$\{(V,U)\mid(U,V)\in\MaxIncidence\}$
as the maximal element leaves
$\MaximalPoints$
unchanged.
Thus for each
$y\in\MaximalPoints\cap Y$
we can choose a homeomorphism
$\PointMap{y}\colon\Kmetric{Y}{e}\to\Kmetric{X}{d}$
preserving open balls of all radii in
$L$
such that
$\PointImage{y}=\SingletonImage{\PointMap{y}}{y}\subseteq\MaximalPoints\cap X$.
Then for every
$v\in X$
we have
\[
 \HausdorffDistance{d}(\PointImage{y},\{v\})\ge \MaxRadius.
\]
Moreover,
for each
$y\in\MaximalPoints\cap Y$
there exists
$w\in Y$
such that
$0<e(y,w)<\MaxRadius$.

For
$b\in L$
with
$b<\MaxRadius$,
put
\[
 \begin{aligned}
 \NeighborSet{X}{b}&=\bigcup_{z\in X}(\yoopenball{z}{b}{d}\setminus\{z\}),\\
 \NeighborSet{Y}{b}&=\bigcup_{w\in Y}(\yoopenball{w}{b}{e}\setminus\{w\}).
 \end{aligned}
\]
If
$0<d(x,z)<\MaxRadius$,
then by condition~\eqref{cond:below} we can choose
$b\in L$
such that
$d(x,z)<b<\MaxRadius$.
The same holds for
$Y$.
Hence the pointwise inequalities proved above imply
\[
                \MaximalPoints\subseteq\bigcup_{b\in L,\ b<\MaxRadius}(\NeighborSet{X}{b}\sqcup \NeighborSet{Y}{b}).
\]
Since each
$\NeighborSet{X}{b}\sqcup\NeighborSet{Y}{b}$
is open and
$\MaximalPoints$
is nonempty and compact,
there exists a nonempty finite set
$F\subseteq L\cap(0,\MaxRadius)$
such that
\[
 \MaximalPoints\subseteq\bigcup_{t\in F}
    (\NeighborSet{X}{t}\sqcup\NeighborSet{Y}{t})
 =\NeighborSet{X}{b}\sqcup\NeighborSet{Y}{b},
\]
where
$b=\max F$.
The equality follows from monotonicity of the open balls in the radius.

For each
$x\in\MaximalPoints\cap X$
choose
$z$
such that
$0<d(x,z)<b$.
Then \eqref{eq:tests} and the injectivity of
$\PointMap{x}$
imply
\[
 \SingletonImage{\PointMap{x}}{z}\in\HypBall{\PointImage{x}}{b}{e}\setminus\{\PointImage{x}\}.
\]
Similarly,
for every
$y\in \MaximalPoints\cap Y$
there exists
$w\in Y$
such that
$0<\HausdorffDistance{d}(\PointImage{y},\SingletonImage{\PointMap{y}}{w})<b$.
Hence all
$\PointImage{p}$
satisfy \eqref{eq:nosingle} and \eqref{eq:nontrivial-ball} for the same
$b$.

For this
$b$,
apply Proposition~\ref{prop:uniform} to
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
and denote the resulting indices
$n_0$
by
$n_X,n_Y$,
respectively.
Put
$n=n_X\vee n_Y$.
By Lemma~\ref{lem:separation} the quantity
$\PackingNumber{b}{n}(\{p\})$
is a positive integer,
so we can choose
$p\in\MaximalPoints$
such that
\[
 \PackingNumber{b}{n}(\{p\})
 =\min_{q\in\MaximalPoints}\PackingNumber{b}{n}(\{q\}).
\]
If
$p\in X$,
then
$\PointImage{p}\in\CompactHyperspace(Y)$
and
$n\ge n_Y$.
If
$p\in Y$,
then
$\PointImage{p}\in\CompactHyperspace(X)$
and
$n\ge n_X$.
Thus in either case we can apply Proposition~\ref{prop:uniform} to
$\PointImage{p}$.
Combining the resulting inequality with the equality obtained by applying Proposition~\ref{prop:weight} to
$\PointMap{p}$,
we find
$u\in \PointImage{p}\subseteq \MaximalPoints$
such that
\[
 \PackingNumber{b}{n}(\{p\})=\PackingNumber{b}{n}(\PointImage{p})\ge\PackingNumber{b}{n}(\{u\})+1,
\]
contrary to minimality.
\end{proof}
\section{Proof of Theorem~\ref*{thm:main}}\label{sec:limit}
Theorem~\ref{thm:good} yields a correspondence for the largest element of the set
$L$
of radii.
In this section we take finitely many positive rational radii and compare distances at every one of them on a single correspondence.
As we take the radii in decreasing order,
the set of radii for which we require preservation of open balls decreases,
enlarging the family of available homeomorphisms.
We replace the homeomorphism while preserving the pairs of subhyperspaces already matched,
and prove that the upper bounds on distances obtained earlier still hold.

\subsection{Upper bounds on distances under a change of homeomorphism}
Take
$L$
and
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfying conditions~\eqref{cond:below} and \eqref{cond:radii} of Section~\ref{sec:homeo}.
Assume that
$L$
has a largest element and put
$\MaxRadius=\max L$.
Let
$J\in\Js(L)$
and assume that
$\PairRel{\MaxRadius}{J}$
is a correspondence.
We replace
$J$
by a homeomorphism
$T$
and prove that if
$d(x,z)<\MaxRadius$,
then the distance from any point of
$\SingletonImage{T}{x}$
to any point of
$\SingletonImage{T}{z}$
is also less than
$\MaxRadius$.
For
$T$
we require only
$\SubspacePairs{J}\subseteq\SubspacePairs{T}$.
We apply Proposition~\ref{prop:inclusion} twice.

\begin{proposition}\label{prop:transfer}
Let
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
be nonempty compact metric spaces.
Let
$L\subseteq(0,\infty)$
be countable and assume that this set and the sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfy conditions~\eqref{cond:below} and \eqref{cond:radii}.
Let
$\MaxRadius=\max L$
and
$J\in\Js(L)$,
and let
$T\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}$
be a homeomorphism.
If
$\PairRel{\MaxRadius}{J}$
is a correspondence and
$\SubspacePairs{J}\subseteq\SubspacePairs{T}$,
then for all
$x,z\in X$,
$y\in \SingletonImage{T}{x}$,
and
$w\in \SingletonImage{T}{z}$
we have
\[
       d(x,z)<\MaxRadius\quad\Longrightarrow\quad e(y,w)<\MaxRadius.
\]
\end{proposition}
\begin{proof}
Assume that
$d(x,z)<\MaxRadius$.
Since the first projection of
$\PairRel{\MaxRadius}{J}$
is surjective,
we have
$z\in \PairImage{X}(J,\MaxRadius)$.
Take
$v\in\SingletonImage{J}{z}$.
Since
$x\in\yoopenball{z}{\MaxRadius}{d}$,
by \eqref{eq:row} and \eqref{eq:row-ball} of Proposition~\ref{prop:row} we have
\[
 \SingletonImage{J}{x}\in
 \DirectImage{J}(\CompactHyperspace(\yoopenball{z}{\MaxRadius}{d}))
 =\CompactHyperspace(\yoopenball{v}{\MaxRadius}{e}).
\]
Thus by Proposition~\ref{prop:reach} we have
$\HausdorffDistance{e}(\SingletonImage{J}{x},\{v\})<\MaxRadius$.
By Proposition~\ref{prop:inclusion} we obtain
$\SingletonImage{T}{x}\subseteq\yoopenball{v}{\MaxRadius}{e}$.
Since
$v$
was arbitrary,
\[
  \SingletonImage{T}{x}\subseteq
  \bigcap_{v\in\SingletonImage{J}{z}}\yoopenball{v}{\MaxRadius}{e}.
\]
Hence if
$y\in\SingletonImage{T}{x}$,
then
$\SingletonImage{J}{z}\subseteq\yoopenball{y}{\MaxRadius}{e}$.
By Proposition~\ref{prop:reach} we have
$\HausdorffDistance{e}(\SingletonImage{J}{z},\{y\})<\MaxRadius$.
Applying Proposition~\ref{prop:inclusion} this time to
$z,y$,
we obtain
\[
 \HausdorffDistance{e}(\SingletonImage{T}{z},\{y\})<\MaxRadius.
\]
Thus for every
$w\in\SingletonImage{T}{z}$
we have
$e(y,w)<\MaxRadius$.
\end{proof}

\subsection{Correspondences for finitely many radii and their limit}
Take an increasing sequence
$\{\RadiusStage{j}\}_{j\in\Nzero}$
of nonempty finite sets such that
$\bigcup_{j\in\Nzero}\RadiusStage{j}=\Q\cap(0,\infty)$,
and for each
$j\in\Nzero$
put
$\LeastRadius{j}=\min\RadiusStage{j}$.
For each finite set,
we repeatedly apply Proposition~\ref{prop:maxim} and Theorem~\ref{thm:good} and take the closure of the correspondence obtained at the last radius
$\LeastRadius{j}$.
On this closure we apply Proposition~\ref{prop:transfer} in both directions to obtain upper bounds on distances for each radius with error
$2\LeastRadius{j}$.
Since
$\LeastRadius{j}\to0$,
Lemma~\ref{lem:graph} yields an isometry.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let
$F\colon\Kmetric{X}{d}\to\Kmetric{Y}{e}$
be an isometry as in the hypothesis.
Enumerate the positive rational numbers as
$\{\RationalRadius{j}\}_{j\in\Nzero}$
and for each
$j\in\Nzero$
put
$\RadiusStage{j}=\{\RationalRadius{0},\ldots,\RationalRadius{j}\}$
and
$\LeastRadius{j}=\min \RadiusStage{j}$.
For each
$\varepsilon>0$
there exists
$i$
such that
$\RationalRadius{i}<\varepsilon$.
If
$j\ge i$,
then
$\LeastRadius{j}\le \RationalRadius{i}$.
Thus
$\LeastRadius{j}\to0$.

Fix
$j\in\Nzero$.
For each
$t\in\RadiusStage{j}$,
put
$\RationalRadii{t}=\Q\cap(0,t]$.
For every
$n\in\Nzero$,
define
\[
 \TestRadius{n}=2^{-n}\LeastRadius{j}.
\]
The set
$\RationalRadii{t}$
is countable and satisfies condition~\eqref{cond:below} by the density of the rational numbers.
Since
$\LeastRadius{j}$
is a positive rational number at most
$t$,
the same sequence
$\{\TestRadius{n}\}_{n\in\Nzero}$
satisfies condition~\eqref{cond:radii} for every
$\RationalRadii{t}$.
Moreover,
if
$s,t\in\RadiusStage{j}$
satisfy
$t\le s$,
then
$\RationalRadii{t}\subseteq \RationalRadii{s}$.

Taking the elements
$t$
of
$\RadiusStage{j}$
in decreasing order,
we start with
$F$
and successively choose
$\StageMap{j}{t}$.
First let
$t=\max \RadiusStage{j}$.
Since
$F$
is an isometry,
$F\in\Js(\RationalRadii{t})$.
By Proposition~\ref{prop:maxim} with
$L=\RationalRadii{t}$
and
$J_0=F$,
we can choose
$\StageMap{j}{t}\in\Js(\RationalRadii{t})$
such that
$\SubspacePairs{\StageMap{j}{t}}$
is a maximal element of
$\{\SubspacePairs{T}\mid T\in\Js(\RationalRadii{t})\}$
with respect to inclusion.

Next let
$s>t$
be consecutive in this order and assume that we have chosen the maps up to and including
$\StageMap{j}{s}$.
Since
$\RationalRadii{t}\subseteq \RationalRadii{s}$,
we have
\[
 \StageMap{j}{s}\in\Js(\RationalRadii{s})\subseteq\Js(\RationalRadii{t}).
\]
Applying Proposition~\ref{prop:maxim} with
$L=\RationalRadii{t}$
and
$J_0=\StageMap{j}{s}$,
we can choose
$\StageMap{j}{t}\in\Js(\RationalRadii{t})$
such that
$\SubspacePairs{\StageMap{j}{s}}\subseteq\SubspacePairs{\StageMap{j}{t}}$
and
$\SubspacePairs{\StageMap{j}{t}}$
is a maximal element of
$\{\SubspacePairs{T}\mid T\in\Js(\RationalRadii{t})\}$
with respect to inclusion.
Thus for each
$t\in\RadiusStage{j}$
we have chosen
$\StageMap{j}{t}$.
By Theorem~\ref{thm:good} with
$L=\RationalRadii{t}$
and
$\MaxRadius=t$,
the set
$\PairRel{t}{\StageMap{j}{t}}$
is a correspondence.

For each
$j\in\Nzero$
use the last map
$\LastMap{j}$
to define
\begin{equation}\label{eq:relation}
 \CompactRelation{j}=\cl_{X\times Y}\PairRel{\LeastRadius{j}}{\LastMap{j}}.
\end{equation}
Since
$\CompactRelation{j}$
is a closed subset of the compact maximum product
$\MetricSpace{X\times Y}{d\boxt e}$,
it is compact.
Since it contains the correspondence
$\PairRel{\LeastRadius{j}}{\LastMap{j}}$,
the set
$\CompactRelation{j}$
is itself a correspondence.

Take
$j\in\Nzero$
and let
$(x,y),(z,w)\in\CompactRelation{j}$.
Define a real-valued function
$\StageDistance{j}\colon X\times Y\to\R$
by setting,
for all
$(u,v)\in X\times Y$,
\[
   \MapValue{\StageDistance{j}}{u,v}= \HausdorffDistance{e}(\SingletonImage{\LastMap{j}}{u},\{v\}).
\]
The maps
$u\mapsto\{u\}$
and
$v\mapsto\{v\}$
are isometric embeddings of
$\MetricSpace{X}{d}$
and
$\MetricSpace{Y}{e}$
into their respective hyperspaces.
Since
$\LastMap{j}$
is continuous,
so is
$\StageDistance{j}$.
Thus by \eqref{eq:relation} we have
\[
 \CompactRelation{j}
 =\cl_{X\times Y}\InverseImage{\StageDistance{j}}\bigl([0,\LeastRadius{j})\bigr)
 \subseteq\InverseImage{\StageDistance{j}}\bigl([0,\LeastRadius{j}]\bigr).
\]
In particular,
\[
 \HausdorffDistance{e}(\SingletonImage{\LastMap{j}}{x},\{y\})\le\LeastRadius{j},\qquad
 \HausdorffDistance{e}(\SingletonImage{\LastMap{j}}{z},\{w\})\le\LeastRadius{j}.
\]
For each
$s\in \RadiusStage{j}$,
the successive inclusions at consecutive radii imply
$\SubspacePairs{\StageMap{j}{s}}\subseteq\SubspacePairs{\LastMap{j}}$.
We apply Proposition~\ref{prop:transfer} with
$L=\RationalRadii{s}$
and
$\MaxRadius=s$
to
$\StageMap{j}{s},\LastMap{j}$.
Indeed,
$\StageMap{j}{s}\in\Js(\RationalRadii{s})$
and
$\PairRel{s}{\StageMap{j}{s}}$
is a correspondence.
We need not assume that
$\LastMap{j}$
preserves open balls of radius
$s$.
Choose
$u\in \SingletonImage{\LastMap{j}}{x}$
and
$v\in \SingletonImage{\LastMap{j}}{z}$.
If
$d(x,z)<s$,
then
$e(u,v)<s$.
By the definition of the Hausdorff metric and the two inequalities above,
$e(y,u)\le\LeastRadius{j}$
and
$e(w,v)\le\LeastRadius{j}$.
Thus the triangle inequality implies
\begin{equation}\label{eq:bound}
 d(x,z)<s\ \Longrightarrow\
 e(y,w)\le\LeastRadius{j}+e(u,v)+\LeastRadius{j}<s+2\LeastRadius{j}.
\end{equation}

We next prove the reverse estimate.
For each
$s\in\RadiusStage{j}$,
applying \eqref{eq:tests} to
$\StageMap{j}{s}$
at radius
$s$
yields
\[
 \PairRel{s}{\StageMap{j}{s}^{-1}}=\{(v,u)\mid(u,v)\in\PairRel{s}{\StageMap{j}{s}}\},
\]
and the set on the left is also a correspondence.
Interchanging coordinates is a homeomorphism.
Thus setting
$s=\LeastRadius{j}$
and taking closures on both sides yields
\[
  \cl_{Y\times X}\PairRel{\LeastRadius{j}}{\LastMap{j}^{-1}}
    =\{(v,u)\mid (u,v)\in \CompactRelation{j}\}.
\]
Moreover,
for each
$s\in\RadiusStage{j}$,
interchanging the coordinates of every pair on both sides of
$\SubspacePairs{\StageMap{j}{s}}\subseteq\SubspacePairs{\LastMap{j}}$
yields
\[
 \SubspacePairs{\StageMap{j}{s}^{-1}}\subseteq\SubspacePairs{\LastMap{j}^{-1}}.
\]
Since
$(y,x)$
and
$(w,z)$
belong to the closure of
$\PairRel{\LeastRadius{j}}{\LastMap{j}^{-1}}$,
we have
\[
 \HausdorffDistance{d}(\SingletonImage{\LastMap{j}^{-1}}{y},\{x\})\le\LeastRadius{j},\qquad
 \HausdorffDistance{d}(\SingletonImage{\LastMap{j}^{-1}}{w},\{z\})\le\LeastRadius{j}.
\]
For each
$s\in\RadiusStage{j}$
the map
$\StageMap{j}{s}^{-1}$
preserves open balls of all radii in
$\RationalRadii{s}$.
Take
$u\in\SingletonImage{\LastMap{j}^{-1}}{y}$
and
$v\in\SingletonImage{\LastMap{j}^{-1}}{w}$.
We now apply Proposition~\ref{prop:transfer} with
$\MetricSpace{Y}{e}$
as the first space and
$\MetricSpace{X}{d}$
as the second,
using the maps
$\StageMap{j}{s}^{-1}$
and
$\LastMap{j}^{-1}$.
Arguing as in \eqref{eq:bound},
we obtain
\begin{equation}\label{eq:inverse-bound}
 e(y,w)<s\quad\Longrightarrow\quad
 d(x,z)\le\LeastRadius{j}+d(u,v)+\LeastRadius{j}<s+2\LeastRadius{j}.
\end{equation}

Applying Blaschke's theorem (Theorem~\ref{cit:hyp}) to
$\MetricSpace{X\times Y}{d\boxt e}$,
we obtain a subsequence
$\{\CompactRelation{j_k}\}_{k\in\Nzero}$
and
$C\in\CompactHyperspace(X\times Y)$
such that
\[
                \lim_{k\to\infty}\HausdorffDistance{d\boxt e}(\CompactRelation{j_k},C)=0.
\]
Since each
$\CompactRelation{j_k}$
is a correspondence,
$\ProjectionImage{X}{\CompactRelation{j_k}}=X$
and
$\ProjectionImage{Y}{\CompactRelation{j_k}}=Y$.
We now apply Lemma~\ref{lem:graph} to
$\{\CompactRelation{j_k}\}_{k\in\Nzero}$.
Put
$L=\Q\cap(0,\infty)$
and for every
$n\in\Nzero$
define
$\TestRadius{n}=2^{-n}$.
Then conditions~\eqref{cond:below} and \eqref{cond:radii} hold.
For each
$k\in\Nzero$
put
$\gamma_k=2\LeastRadius{j_k}$.
Then
$\gamma_k\to0$.

Fix any
$s\in L$
and choose
$i\in\Nzero$
such that
$s=\RationalRadius{i}$.
Choose
$k_0\in\Nzero$
such that
$j_{k_0}\ge i$.
Then for all
$k\ge k_0$
we have
$s\in\RadiusStage{j_k}$.
Thus for every
$k\ge k_0$
and any two elements of
$\CompactRelation{j_k}$,
the estimate \eqref{eq:bound} implies \eqref{eq:graph-forward} of Lemma~\ref{lem:graph} and the estimate \eqref{eq:inverse-bound} implies \eqref{eq:graph-backward}.
By this lemma,
$C$
is the graph of a homeomorphism
$f\colon\MetricSpace{X}{d}\to\MetricSpace{Y}{e}$,
and for every positive rational number
$s$
and all
$x,z\in X$
we have
\[
                 d(x,z)<s\iff e(\MapValue{f}{x},\MapValue{f}{z})<s.
\]
Since
$L$
is the set of all positive rational numbers,
its density implies
\[
 \begin{aligned}
 d(x,z)&=\inf\{s\in L\mid d(x,z)<s\}\\
       &=\inf\{s\in L\mid e(\MapValue{f}{x},\MapValue{f}{z})<s\}
        =e(\MapValue{f}{x},\MapValue{f}{z}).
 \end{aligned}
\]
Hence
$f$
is an isometry.
\end{proof}

\end{document}